%% file: main.tex
\documentclass[10pt,a4paper]{article}

\usepackage{iftex}
\ifPDFTeX
  \usepackage[utf8]{inputenc}
\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\setlist{itemsep=2pt,topsep=4pt,parsep=0pt}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=NavyBlue,citecolor=ForestGreen,urlcolor=NavyBlue]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{openproblem}[theorem]{Open Problem}
\theoremstyle{remark}
\newtheorem{remark}{Remark}[section]

\newcommand{\SEP}{\mathrm{SEP}}
\newcommand{\MET}{\mathrm{MET}}

\newcommand{\MST}{\mathrm{MST}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\mathbb{P}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\PEE}{P_{\mathrm{EE}}}
\newcommand{\Ghalf}{\Gamma_{\mathrm{half}}}

\title{\bfseries Explicit Rounding for Metric TSP\\
on Subtour Points with a Cut Gap}

\author{James Kurz\thanks{Independent Researcher. Email: \texttt{james.kurz@gmail.com}. ORCID: \href{https://orcid.org/0009-0005-1784-7675}{0009-0005-1784-7675}. DOI: \href{https://doi.org/10.5281/zenodo.25736461}{10.5281/zenodo.25736461}. Licensed under CC BY 4.0.}}

\date{December 29, 2026}

\hypersetup{pdftitle={Explicit Rounding for Metric TSP on Subtour Points with a Cut Gap},pdfauthor={James Kurz},pdfkeywords={metric TSP, subtour elimination polytope, spanning trees, minimum cuts, derandomization}}

\begin{document}
\maketitle

\begin{abstract}
Let $x$ be a rational point of the subtour elimination polytope such that every cut of value more than $2$ has value at least $2 + \delta$, where $\delta > 0$. For every metric $c$, we round $x$ in deterministic polynomial time to a traveling salesperson tour whose cost is at most an explicit factor below $3/2$ times $c \cdot x$. The proofs are direct. They use neither the hierarchical payment theorem of Karlin, Klein, and Oveis Gharan nor any bound on how deeply the minimum cuts nest.

If $x$ has no proper minimum cuts, the factor is $\frac{1777}{1200} < 1.480834$ when $\delta \ge 1$ and $\frac{3}{2} - \frac{11}{500}\cdot\frac{\delta}{2(2+\delta)}$ for every $\delta > 0$, for arbitrary denominators and any number of vertices. The first bound biases a random spanning tree toward a matching. The second combines a projection inequality on vertex stars with a minimum-spanning-tree fallback.

If $x$ has proper minimum cuts, nested to any depth, the factor is $1.49975125$ for $1/3$-integral points, $1.4999911$ for $1/4$-integral points, $\frac{3}{2} - 0.001085\cdot\frac{\delta}{2+\delta}$ when the minimum-cut hierarchy consists of polygons, and $\frac{3}{2} - 1.525 \times 10^{-10}\cdot\frac{\delta}{2+\delta}$ in general. The last bound saves $\frac{1.525 \times 10^{-10}}{k+1}$ on every $1/k$-integral point with $k \ge 2$.

We also prove three limits. A single edge can have both endpoints even with probability tending to $0$, even at points of full support. Replacing a fractional point by a half-integral one can cost a factor of at least $14/13$, so a black-box reduction to half-integral TSP needs a half-integral ratio below $39/28$ to beat $3/2$. Finally, for metric costs, the vertex potentials of a laminar optimal dual are nonnegative when the optimal point has no edge of value $1$; this fails without the triangle inequality. Short Python programs in exact arithmetic check the finite computations.
\end{abstract}


\tableofcontents

\input{sections/sec1_intro}
\input{sections/sec2_preliminaries}
\input{sections/sec3_atoms}
\input{sections/sec4_exact_cuts}
\input{sections/sec5_explicit_rates}
\input{sections/sec6_algorithm}
\input{sections/sec7_limits}

\bibliographystyle{plain}
\bibliography{refs}

\end{document}

%% file: sections/sec1_intro.tex
\section{Introduction}
\label{sec:intro}

In the symmetric metric Traveling Salesperson Problem (TSP), we are given a complete graph $K_n = (V, E)$ ($n \ge 3$) with a symmetric metric edge-cost function $c : E \to \R_{\ge 0}$ and seek a minimum-cost Hamiltonian cycle. The standard linear relaxation minimizes $c \cdot x$ over the subtour elimination polytope $\SEP(n)$ of Dantzig, Fulkerson, and Johnson, which consists of all vectors $x \in [0, 1]^E$ satisfying
\begin{equation}
\label{eq:sep}
x(\delta(v)) = 2 \quad \forall v \in V, \qquad x(\delta(S)) \ge 2 \quad \forall\, \emptyset \ne S \subsetneq V,
\end{equation}
where $\delta(S)$ is the set of edges with exactly one endpoint in $S$. For more than forty years the best upper bound on both the approximation ratio and the integrality gap of $\SEP(n)$ was $3/2$, due to Christofides~\cite{Christofides1976}, Serdyukov~\cite{Serdyukov1978}, and Wolsey~\cite{Wolsey1980}.

Karlin, Klein, and Oveis Gharan broke this barrier for every metric, first with a randomized algorithm~\cite{KKO2021}, then for the integrality gap~\cite{KKO2022Gap}, and then deterministically~\cite{KKO2023Derand}. They round with maximum-entropy spanning trees and charge parity repairs through a hierarchy of near-minimum cuts. The saving is $\varepsilon > 10^{-36}$. Gurvits, Klein, and Leake~\cite{GurvitsKleinLeake2024} raised it to $2.18 \times 10^{-34}$ using capacity bounds for real-stable polynomials, and a preprint of Song~\cite{Song2026} reports $2.786 \times 10^{-18}$ in the same framework. Much larger savings are known for \emph{half-integral} points $x \in \{0, 1/2, 1\}^E$: Karlin, Klein, and Oveis Gharan~\cite{KKO2020HalfIntegral} obtained $1.49993$, Gupta et al.~\cite{GuptaEtAl2022} $1.49842$, Klein and Taziki~\cite{KleinTaziki2025} $1.49776$, and the companion monograph~\cite{Kurz2026HalfInt} a factor below $1.457248$. For half-integral points with no proper minimum cuts and even $n$, Haddadan and Newman~\cite{HaddadanNewman2019} obtained $1.476$ and Klein and Taziki~\cite{KleinTaziki2025} $1.4671$, the latter also for odd $n$ up to an additional $O(1/n)$.

This paper asks what a \emph{cut gap} buys for fractional points with arbitrary denominators. Call $x \in \SEP(n)$ \emph{$\delta$-gapped} ($\delta > 0$) if
\begin{equation}
\label{eq:cut-gap}
x(\delta(S)) > 2 \implies x(\delta(S)) \ge 2 + \delta \qquad (\emptyset \ne S \subsetneq V).
\end{equation}
Every $1/k$-integral point $x \in \SEP(n) \cap \frac{1}{k}\Z^E$ ($k \ge 2$) is $(2/k)$-gapped, because $k x(\delta(S)) = 2k|S| - 2k x(E(S))$ is an even integer. If $x$ has no proper minimum cuts at all, so that $x(\delta(S)) \ge 2 + \delta$ whenever $2 \le |S| \le n - 2$, we call $x$ a \emph{$(2+\delta)$-atom}.

The results of~\cite{KKO2021,KKO2022Gap,KKO2023Derand,GurvitsKleinLeake2024} already beat $3/2$ on all of $\SEP(n)$, so a ratio below $3/2$ is not new here. What is new is the size of the saving on points with a cut gap, and a proof that avoids near-minimum cuts altogether. The largest gains are on atoms, where the ratio is below $1.480834$ once $\delta \ge 1$, and on $1/3$-integral points with minimum cuts nested to any depth, where it is $1.49975125$.

\subsection{Points without proper minimum cuts}

The bounds of~\cite{HaddadanNewman2019,KleinTaziki2025} for well-connected points use half-integrality throughout. Our first two theorems allow arbitrary denominators and both parities of $n$, and the algorithms are deterministic.

\begin{theorem}[Deterministic rounding for $\delta \ge 1$ atoms]
\label{thm:atom-delta1}
Let $x \in \SEP(n)$ ($n \ge 4$) be a rational $(2+\delta)$-atom with $\delta \ge 1$, and let $c : E \to \Q_{\ge 0}$ be a metric on $K_n$. There is a deterministic polynomial-time algorithm that returns a TSP tour of cost at most
\[
\frac{1777}{1200}\, c \cdot x \;<\; 1.480834\, c \cdot x.
\]
\end{theorem}

\begin{theorem}[Deterministic rounding for all positive-slack atoms]
\label{thm:atom-all-delta}
Let $x \in \SEP(n)$ ($n \ge 4$) be a rational $(2+\delta)$-atom with $\delta > 0$, and let $c : E \to \Q_{\ge 0}$ be a metric on $K_n$. There is a deterministic polynomial-time algorithm that returns a TSP tour of cost at most
\[
\left(\frac{3}{2} - \frac{11}{500}\cdot \frac{\delta}{2(2+\delta)}\right) c \cdot x.
\]
For $\delta \ge 1$, \Cref{thm:atom-delta1} strictly improves this bound.
\end{theorem}

Both bounds are relative to the given point $x$, and hence to the optimum tour cost when $x$ minimizes $c \cdot x$ over $\SEP(n)$. (The pair cuts give $x_e \le 1 - \delta/2$, so atoms exist only for $\delta < 2$.)

The proof of \Cref{thm:atom-delta1} aims the random spanning tree at $y = b\bigl(\frac{2}{3}x + \frac{2}{3}\chi_M\bigr)$, where $M$ is a suitably weighted near-perfect matching and $b$ normalizes the total. Raising the marginal of a matched edge $e$ lowers the expected number of tree edges leaving the pair, which forces both endpoints to be even with probability $\PEE(e) \ge 0.115$. The parity correction can then be reduced on $M$. For $\delta < 1$ this target may leave the spanning-tree polytope, and \Cref{thm:atom-all-delta} uses $\frac{n-1}{n}x$ instead. A single edge may then have very poor parity (\Cref{thm:prism-obstruction}), but a projection inequality shows that at most three edges at any vertex do. Averaging over each star gives $\sum_{e \ni u} x_e \PEE(e) \ge 0.045$. This pays off when $c \cdot x$ is close to the sum of the nearest-neighbor distances, and otherwise a minimum spanning tree is already cheap.

\subsection{Minimum cuts at any nesting depth}

When $x$ has proper cuts of value exactly $2$, these cuts can nest to any depth, and they can cross inside polygon components of the minimum-cut cactus~\cite{DinitsKarzanovLomonosov1976,KleinTaziki2025}. The third theorem covers all such points. Its proof uses a product-weight tree law on each piece of the hierarchy, the capacity inequality of~\cite{GurvitsKleinLeake2024}, and Edmonds--Johnson joins. It does not use the near-cut arguments of~\cite{KKO2021,Song2026}.

\begin{theorem}[Arbitrary-depth exact-cut rounding]
\label{thm:exact-cuts}
Let $x \in \SEP(n)$ ($n \ge 3$) be a rational $\delta$-gapped point with $\delta > 0$, and let $c : E \to \Q_{\ge 0}$ be a metric on $K_n$ with $C := c \cdot x$. There is a deterministic polynomial-time algorithm that returns a TSP tour of cost at most
\[
\left(\frac{3}{2} - g \cdot \frac{\delta}{2(2+\delta)}\right) C,
\]
where the coefficient $g$ does not depend on the nesting depth of the minimum cuts and is given by the following cases:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item \emph{Thirds ($1/3$-integral points, $\delta \ge 2/3$):} $g = 0.00199$, yielding a tour of cost at most
    \[
    \left(\frac{3}{2} - 0.00024875\right) C \;=\; 1.49975125\, C.
    \]
    \item \emph{Quarters ($1/4$-integral points, $\delta \ge 1/2$, including half-integral points):} $g = 0.000089$, yielding a tour of cost at most
    \[
    \left(\frac{3}{2} - 0.0000089\right) C \;=\; 1.4999911\, C.
    \]
    For half-integral points, where $\delta \ge 1$, the saving is at least $\frac{0.000089}{6}\, C$.
    \item \emph{Polygon-only hierarchy:} if the exact-cut hierarchy of Section~\ref{sec:hierarchy-rules}, rooted at a vertex of minimum incident $x$-cost, has only polygon nodes, then $g = 0.00217$, yielding cost at most $\bigl(\frac{3}{2} - 0.001085\frac{\delta}{2+\delta}\bigr) C$.
    \item \emph{General $\delta$-gapped points:} for every $\delta > 0$, $g = 3.05 \times 10^{-10}$, yielding a tour of cost at most
    \[
    \left(\frac{3}{2} - 1.525 \times 10^{-10}\cdot \frac{\delta}{2+\delta}\right) C.
    \]
    In particular, every $1/k$-integral point ($k \ge 2$) admits a deterministic polynomial-time tour of cost at most $\bigl(\frac{3}{2} - \frac{1.525 \times 10^{-10}}{k+1}\bigr) C$.
\end{enumerate}
\end{theorem}

The difficulty is to stop parity savings from decaying as they pass up the hierarchy. If a reduction at one level had to be repaid at the next with a constant-factor loss, the saving would shrink geometrically with depth. We avoid this by paying every upward demand locally, inside the node where it arises, from a budget that is fixed in absolute terms. The obstacle to a local budget is a bundle of parallel edges of total mass near $1/2$, which may have almost no even-even probability. Section~\ref{sec:matching-011} shows that bundles with $\PEE(e) < 0.011$ form a matching, so each child keeps more than $0.93$ units of usable mass. Section~\ref{sec:general-depth} then protects all nested cuts at once: each child's boundary is split into two unit groups aligned with the cuts nested below it, and reductions avoid the small set of labels where that alignment fails. The bundles that are bad for one side of a split are shown to come in at most one opposite pair, which can share a single reduction event.

For thirds and quarters (Section~\ref{sec:explicit-rates}) the lattice keeps masses away from the bad range, and the rates are much larger. Section~\ref{sec:algorithm} makes the construction deterministic. The comparison cost is an affine function of polynomially many statistics of the sampled tree, each involving at most eight edge sets, so it suffices to match these statistics on a small support for a rational law within total variation $10^{-10}/n^3$ of the ideal one.

\begin{remark}[How large the savings are]
\label{rem:comparison}
The general saving $1.525 \times 10^{-10}\frac{\delta}{2+\delta}$ in \Cref{thm:exact-cuts}(iv) is tiny. It exceeds the universal constant $2.786 \times 10^{-18}$ reported by Song~\cite{Song2026} when $\delta > 4 \times 10^{-8}$, and the constant $2.18 \times 10^{-34}$ of~\cite{GurvitsKleinLeake2024} when $\delta > 3 \times 10^{-24}$. For smaller gaps the universal bounds are better. On half-integral points the dedicated methods of~\cite{KleinTaziki2025,Kurz2026HalfInt} are far stronger than \Cref{thm:exact-cuts}(ii), whose purpose is to cover all $1/4$-integral points.
\end{remark}

\subsection{Limits of the method}

Section~\ref{sec:limits} proves three results that explain the shape of these proofs.

The first concerns parity on single edges. A uniform positive lower bound on $\PEE(e)$ for edges with $x_e$ near $1/2$ would make the matching bias, the star averages, and the skipped bundles unnecessary. No such bound exists. In the statement, $\mu_z$ is the maximum-entropy spanning-tree law with marginals $z = \frac{n-1}{n}x$ and kernel $K_z$. For an edge $e = uv$ put $D := \delta(\{u, v\})$ and $\alpha_D := \sum_{f \in D} K_z(f, e)^2 / (z_e(1 - z_e))$, and let $\mu_3$ be the third largest eigenvalue on $D$ of the kernel conditioned on $e \notin T$.

\begin{theorem}[Individual-edge parity obstruction]
\label{thm:prism-obstruction}
For every integer $n \ge 6$, there exists a point $x \in \SEP(n)$ (a subdivided triangular prism) with an edge $e = uv$ of weight $x_e = 1/2$ such that:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item under every spanning-tree distribution with marginals $z = \frac{n-1}{n}x$, $\PEE(e) \le \frac{10}{n}$;
    \item under the maximum-entropy law $\mu_z$, $\PEE(e) \le \frac{15}{2n}$, and as $n \to \infty$ we have $\alpha_D \to 0$, $\mu_3 \to 1$, and $\det(I - 2K_z[D]) \to -1$.
\end{enumerate}
Mixing $x$ with an $\epsilon = n^{-3}$ fraction of the uniform complete-graph point produces $(2+\delta_n)$-atoms with strictly positive conductances on all edges of $K_n$ for which $\PEE(e) \to 0$ and $\det(I - 2K_z[D]) \to -1$ as $n \to \infty$.
\end{theorem}

The second concerns reductions to the half-integral case. Since half-integral points round with a factor below $1.457248$~\cite{Kurz2026HalfInt}, one might first replace $x \in \SEP(n)$ by a half-integral point $y \in H_{\mathrm{strict}}(n) := \SEP(n) \cap \{0, 1/2, 1\}^E$. The worst-case loss of this step is the \emph{fractional-to-half-integral domination constant}
\[
\Ghalf \;:=\; \sup_{n \ge 3,\; c \in \MET(n),\; c \cdot x^* > 0} \frac{\min_{y \in H_{\mathrm{strict}}(n)} c \cdot y}{\min_{x \in \SEP(n)} c \cdot x},
\]
where $\MET(n)$ is the set of nonzero symmetric functions on $E$ satisfying the triangle inequality (distances may be zero).

\begin{theorem}[Fractional-to-half-integral domination lower bound]
\label{thm:gamma-half}
For every metric $c \in \MET(n)$, $\min_{y \in H_{\mathrm{strict}}(n)} c \cdot y = \frac{1}{2}\min_{M \in \mathcal{E}_4(n)} c \cdot M$, where $\mathcal{E}_4(n)$ is the set of Eulerian $4$-edge-connected spanning multigraphs on $n$ vertices. Moreover,
\[
\Ghalf \;\ge\; \frac{14}{13} \;\approx\; 1.076923.
\]
For every integer $L \ge 2$, there is an explicit strictly positive shortest-path metric on $8L + 3$ vertices with exact optima
\[
\min_{x \in \SEP} c \cdot x = 13L, \qquad I_3 = 23L - 1, \qquad E_4 = 28L - 2,
\]
where $I_3$ is the minimum cost of a $3$-edge-connected spanning multigraph. At $L = 8$ ($n = 67$), this attains $111/104 > 16/15$.
\end{theorem}

So a black-box reduction from general metric TSP to the half-integral case can beat $3/2$ only with a half-integral ratio strictly below $\frac{3/2}{14/13} = \frac{39}{28} \approx 1.392857$.

The third is a sign property of optimal dual solutions. It holds for metric costs at any depth of the tight cuts.

\begin{proposition}[Global nonnegativity of laminar metric vertex potentials]
\label{prop:metric-potentials}
Let $c \in \MET(n)$, let $x^* \in \arg\min_{x \in \SEP(n)} c \cdot x$ satisfy $\max_{e \in E} x^*_e < 1$, and let $(\pi, y, u = 0)$ be an optimal dual solution whose tight-cut support $\mathcal{L} = \{S : y_S > 0,\; 2 \le |S| \le n - 2\}$ is laminar.
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item $\pi_v \ge 0$ for every vertex $v \in V$.
    \item If $Q$ is a leaf $(2+\delta)$-atom of $x^*$ (defined in Section~\ref{sec:dual-potentials}), then $c_{uv} = \pi_u + \pi_v$ for every $uv \in E(Q) \cap \supp(x^*)$. Conversely, for every nonzero $\pi \in \R_{\ge 0}^Q$ there is a metric for which $x^*$ is LP-optimal and $c_{uv} = \pi_u + \pi_v$ on $E(Q)$.
\end{enumerate}
The triangle inequality cannot be dropped from~(i): without it, $\pi_v < 0$ occurs on $K_4$.
\end{proposition}

\subsection{Summary and organization}

\Cref{tab:overview} compares the bounds with the closest earlier work. Section~\ref{sec:prelim} collects the tools: transfer-current kernels, spectral bounds on parity, capacity bounds for joint counts, and derandomization. Section~\ref{sec:atoms} proves \Cref{thm:atom-delta1,thm:atom-all-delta}. Sections~\ref{sec:exact-cuts}--\ref{sec:algorithm} prove \Cref{thm:exact-cuts}: first the hierarchy and the general repair scheme, then the explicit rates, then the algorithm. Section~\ref{sec:limits} proves the limits and lists open problems and the verification programs.

\begin{table}[ht]
\centering
\caption{Main bounds and the closest earlier results. Tour bounds are factors relative to $c \cdot x$. All algorithms of this paper are deterministic, run in polynomial time, and allow any $n$ and any nesting depth.}
\label{tab:overview}
\footnotesize
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{5.0cm}>{\raggedright\arraybackslash}p{4.9cm}>{\raggedright\arraybackslash}p{4.9cm}@{}}
\toprule
Setting & Closest earlier bound & This paper \\
\midrule
Atoms, $\delta \ge 1$, any denominators & as for all of $\SEP(n)$ & $1777/1200 < 1.480834$ \\
Atoms, $\delta > 0$, any denominators & as for all of $\SEP(n)$ & $\frac{3}{2} - \frac{11}{500}\cdot\frac{\delta}{2(2+\delta)}$ \\
$1/3$-integral points & as for all of $\SEP(n)$ & $1.49975125$ \\
$1/4$-integral points & as for all of $\SEP(n)$ & $1.4999911$ \\
$\delta$-gapped, polygon-only hierarchy & as for all of $\SEP(n)$ & $\frac{3}{2} - 0.001085\cdot\frac{\delta}{2+\delta}$ \\
$\delta$-gapped, general & as for all of $\SEP(n)$ & $\frac{3}{2} - 1.525 \cdot 10^{-10}\cdot\frac{\delta}{2+\delta}$ \\
\midrule
All of $\SEP(n)$ & $\frac{3}{2} - 2.18 \cdot 10^{-34}$~\cite{GurvitsKleinLeake2024}; $\frac{3}{2} - 2.786 \cdot 10^{-18}$ (preprint~\cite{Song2026}) & not addressed \\
Half-integral points & $1.49776$~\cite{KleinTaziki2025}; $1.457248$~\cite{Kurz2026HalfInt} & $1.499986$ (weaker) \\
Half-integral atoms, even $n$ & $1.476$~\cite{HaddadanNewman2019}; $1.4671$~\cite{KleinTaziki2025} & $1.480834$ (weaker) \\
\midrule
$\inf \PEE(e)$ for $x_e = 1/2$ & none known to us & $0$ \\
Domination constant $\Ghalf$ & none known to us & at least $14/13$ \\
\bottomrule
\end{tabular}
\end{table}

%% file: sections/sec2_preliminaries.tex
\section{Max-Entropy Tree Laws, Parity Envelopes, and Derandomization}
\label{sec:prelim}

Throughout the paper, $G = (V, E)$ is the complete graph $K_n$ on $n \ge 3$ vertices with metric cost $c : E \to \Q_{\ge 0}$, $x \in \SEP(n)$ is a rational subtour point, and $C := c \cdot x$. When $C = 0$, every edge of $\supp(x)$ has zero cost and doubling any spanning tree of $\supp(x)$ yields a zero-cost tour, so we assume $C > 0$ throughout. We write $q := (n-1)/n$ and $z := qx$.

\subsection{Spanning trees, \texorpdfstring{$O$}{O}-joins, and transfer-current kernels}
\label{sec:prelim-kernels}

By Edmonds' spanning-tree polytope theorem~\cite{Edmonds1971Matroids}, a nonnegative vector $y \in \R_{\ge 0}^E$ lies in the spanning-tree polytope of $H = (V, \supp(y))$ if and only if $y(E) = n - 1$ and $y(E(S)) \le |S| - 1$ for every nonempty $S \subsetneq V$. For $x \in \SEP(n)$, the constraints~\eqref{eq:sep} give $x(E(S)) = |S| - \frac{1}{2}x(\delta(S)) \le |S| - 1$ for every proper nonempty $S \subset V$. Hence $z = qx$ satisfies $z(E) = n - 1$ and $z(E(S)) \le q(|S| - 1) < |S| - 1$ for all $2 \le |S| < n$, placing $z$ in the relative interior of the spanning-tree polytope of $\supp(x)$.

For any connected spanning multigraph $T$ on $V$, let $O(T) \subseteq V$ denote its even-cardinality set of odd-degree vertices. By the Edmonds--Johnson $O$-join dominant theorem~\cite{EdmondsJohnson1973}, if a nonnegative vector $u \in \R_{\ge 0}^E$ satisfies $u(\delta(S)) \ge 1$ for every $O(T)$-odd cut $S \subset V$ (meaning $|S \cap O(T)|$ is odd, equivalently $|T \cap \delta(S)|$ is odd), then the minimum cost of an $O(T)$-join $J^*(T)$ in $(K_n, c)$ satisfies $c(J^*(T)) \le c \cdot u$. Adding $J^*(T)$ to $T$ produces a connected Eulerian multigraph, which shortcuts by the triangle inequality to a TSP tour of cost at most $c(T) + c(J^*(T))$. In particular, pairing a minimum spanning tree (which costs at most $c \cdot z = qC$) with $u = x/2$ yields the deterministic \emph{baseline tour} of cost at most
\begin{equation}
\label{eq:baseline}
c(\MST) + c(J^*(\MST)) \;\le\; \left(q + \frac{1}{2}\right) C \;=\; \left(\frac{3}{2} - \frac{1}{n}\right) C.
\end{equation}

Now let $w \in \R_{>0}^F$ be positive edge weights (conductances) on a connected multigraph $H = (V, F)$ (parallel labels kept distinct), and let $\mu_w$ be the \emph{product-weight spanning-tree distribution} on $H$ with
\[
\Prb_{T \sim \mu_w}[T] \;=\; \frac{1}{Z(w)} \prod_{e \in T} w_e, \qquad Z(w) \;=\; \sum_{T \text{ spanning tree of } H} \prod_{e \in T} w_e.
\]
Let $B \in \{-1, 0, 1\}^{(n-1) \times |F|}$ be an oriented vertex-edge incidence matrix of $H$ with one row removed, set $M := B W^{1/2}$ where $W = \diag(w)$, and define the symmetric \emph{transfer-current projection matrix}
\[
K \;:=\; M^\top (M M^\top)^{-1} M \;\in\; \R^{|F| \times |F|}.
\]
Clearly $K^2 = K$ and $K^\top = K$. By Cauchy--Binet and unimodularity, $Z(w) = \det(M M^\top)$. Reweighting any subset $A \subseteq F$ by a scalar $t \in \R$ replaces $M M^\top$ by $M(I + (t-1)\Pi_A)M^\top$, where $\Pi_A$ is the coordinate projection onto $A$. The matrix determinant lemma gives the determinantal generating function~\cite{BurtonPemantle1993}:
\begin{equation}
\label{eq:det-gf}
\E_{T \sim \mu_w}\bigl[t^{|T \cap A|}\bigr] \;=\; \det\bigl(I + (t - 1) K[A]\bigr),
\end{equation}
where $K[A]$ is the principal submatrix of $K$ indexed by $A$. The same formula holds for any independent product of projection determinantal processes (including rank-one single-edge draws), with block-diagonal orthogonal projection $K$. We record the core properties of~\eqref{eq:det-gf} used throughout the paper:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item \emph{Bernoulli decomposition and marginals:} For any label set $A \subseteq F$, $|T \cap A|$ has the distribution of a sum of independent Bernoulli variables with parameters equal to the eigenvalues of $K[A]$. In particular, $m_e := \Prb[e \in T] = K_{ee}$ and $\E[|T \cap A|] = \tr(K[A])$.
    \item \emph{Unit cut mode:} If $A = \delta(S)$ is a proper nonempty cut of a connected block, then $|T \cap A| \ge 1$ almost surely, so setting $t = 0$ in~\eqref{eq:det-gf} gives $\det(I - K[A]) = 0$. Hence $K[A]$ has an eigenvalue equal to $1$.
    \item \emph{Exact parity expectation:} Setting $t = -1$ in~\eqref{eq:det-gf} yields
    \[
    F_A \;:=\; \E_{T \sim \mu_w}\bigl[(-1)^{|T \cap A|}\bigr] \;=\; \det\bigl(I - 2 K[A]\bigr) \;=\; \prod_{i=1}^{|A|} \bigl(1 - 2\lambda_i(K[A])\bigr).
    \]
    \item \emph{Even-even endpoint identity:} For any edge (or merged parallel bundle) $e = uv$, let $D := (\delta(u) \cup \delta(v)) \setminus e$. Because $\deg_T(u) + \deg_T(v) \equiv |T \cap D| \pmod 2$, expanding $\frac{1}{4}(1 + (-1)^{\deg_T(u)})(1 + (-1)^{\deg_T(v)})$ gives
    \begin{equation}
    \label{eq:pee-identity}
    4\,\PEE(e) \;:=\; 4\,\Prb\bigl[\deg_T(u)\text{ even and }\deg_T(v)\text{ even}\bigr] \;=\; 1 + F_{\delta(u)} + F_{\delta(v)} + F_D.
    \end{equation}
    \item \emph{Covariances, variance, and rank-one Schur conditioning:} For disjoint subsets $A, B \subseteq F$, define the transfer-current energy $[A, B] := \sum_{i \in A,\, j \in B} K_{ij}^2$. Then $\Cov(|T \cap A|, |T \cap B|) = -[A, B] \le 0$ and $\Var(|T \cap A|) = \tr(K[A] - K[A]^2) = [A, A^c]$. Given a single binary label (or merged parallel bundle) $e$ of marginal $w = K_{ee} \in (0, 1)$, conditioning on absence ($e \notin T$) and presence ($e \in T$) produces determinantal processes on $F \setminus \{e\}$ with projection kernels
    \begin{equation}
    \label{eq:schur-kernels}
    K_{\mathrm{out}} \;=\; K_{-e} + \frac{k k^\top}{1 - w}, \qquad K_{\mathrm{in}} \;=\; K_{-e} - \frac{k k^\top}{w}, \qquad k := K[F \setminus \{e\}, e].
    \end{equation}
    Since $K_{\mathrm{out}} \succeq K_{-e} \succeq K_{\mathrm{in}}$, eigenvalue monotonicity implies that the count $|T \cap A|$ on any subset $A \subseteq F \setminus \{e\}$ is stochastically larger under $e \notin T$ than unconditionally, and stochastically smaller under $e \in T$. The conditional mean shifts on $A$ are $+[e, A]/(1 - w)$ under absence and $-[e, A]/w$ under presence (summing over all remaining labels to $w$ and $1 - w$, respectively). Since $t \mapsto t(1 - t)$ is $1$-Lipschitz on $[0, 1]$, conditioning changes $\Var(|T \cap A|)$ by at most the corresponding absolute shift in mean.
\end{enumerate}

When $y$ lies in the relative interior of the spanning-tree polytope of $H$, maximizing Shannon entropy over spanning-tree laws with marginals $y$ produces a unique product-weight law $\mu_w$ with strictly positive weights $w_e > 0$ (by strict concavity of entropy and Lagrange duality). Our algorithmic proofs do not require an exact entropy oracle; they work with rational weights computed in deterministic polynomial time.

\subsection{Common spectral parity envelopes}
\label{sec:parity-envelopes}

The next lemma bounds $\PEE(e)$ from below using only the residual traces of $K[\delta(u)]$, $K[\delta(v)]$, and $K[D]$.

\begin{lemma}[Spectral parity envelope]
\label{lem:parity-envelope}
Let $\mu_w$ be a product-weight spanning-tree law with marginals $m$ and kernel $K$. Fix an edge $e = uv$ and set $D := \delta(\{u, v\})$ and $S := m(D) - 1$. Suppose that
\[
m(\delta(u)) - 1 \in [h, 1), \qquad m(\delta(v)) - 1 \in [h, 1), \qquad S \in [h, s] \text{ with } S < 3.
\]
Strip one unit eigenvalue from each of $K[\delta(u)]$, $K[\delta(v)]$, and $K[D]$, and call the remaining eigenvalues \emph{residual}. Then:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item If $F_{\delta(u)} < 0$, then $-F_{\delta(u)} \le e^{-2h}$ (and symmetrically for $v$).
    \item If $F_D < 0$, then the number $k$ of residual eigenvalues of $K[D]$ strictly exceeding $1/2$ is even and lies in $\{0, 2, 4\}$.
    \begin{itemize}[leftmargin=1.5em]
        \item For $k = 0$: $-F_D \le e^{-2h}$.
        \item For $k = 4$: necessarily $s > 2$ and $-F_D \le \bigl(\frac{s - 2}{2}\bigr)^4$.
        \item For $k = 2$: letting $R \ge 0$ denote the sum of all residual eigenvalues of $K[D]$ after its two largest (equivalently, the sum of eigenvalues of $K[D]$ beyond its top three), we have
        \begin{equation}
        \label{eq:two-mode-bound}
        -F_D \;\le\; \min\bigl(1,\, (s - 1 - R)_+^2\bigr)\, e^{-2R},
        \end{equation}
        and for each endpoint $w \in \{u, v\}$,
        \begin{equation}
        \label{eq:star-penalty}
        -F_{\delta(w)} \;\le\; B_h(R) \;:=\; \left(1 - \frac{2}{3}(h - R)_+\right)^3 e^{-2 \min(h, R)}.
        \end{equation}
    \end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
Since $K[\delta(u)]$ has a unit eigenvalue, $F_{\delta(u)} = -\prod_{i \ge 2}(1 - 2\lambda_i)$ where $\sum_{i \ge 2}\lambda_i = m(\delta(u)) - 1 \in [h, 1)$. Because this residual trace is strictly less than $1$, at most one residual eigenvalue can exceed $1/2$. Thus $F_{\delta(u)} < 0$ occurs only when every residual eigenvalue satisfies $\lambda_i < 1/2$. Using $1 - 2\lambda \le e^{-2\lambda}$ gives $-F_{\delta(u)} = \prod_{i \ge 2}(1 - 2\lambda_i) \le e^{-2(m(\delta(u)) - 1)} \le e^{-2h}$, proving~(i).

For $K[D]$, the unit mode contributes $-1$ to $F_D$, so $F_D < 0$ requires an even number $k$ of residual eigenvalues strictly above $1/2$. Since the residual trace $S$ is strictly less than $3$, we cannot have $k \ge 6$, leaving $k \in \{0, 2, 4\}$.
\begin{itemize}[leftmargin=1.5em]
    \item If $k = 0$, every residual eigenvalue is below $1/2$, so $-F_D \le e^{-2S} \le e^{-2h}$.
    \item If $k = 4$, let $\lambda_2, \lambda_3, \lambda_4, \lambda_5 \in (1/2, 1]$ be the four large residual eigenvalues. Their sum is at most $S \le s$, so AM--GM gives
    \[
    -F_D \;\le\; \prod_{j=2}^5 (2\lambda_j - 1) \;\le\; \left(\frac{2\sum_{j=2}^5 \lambda_j - 4}{4}\right)^4 \;\le\; \left(\frac{s - 2}{2}\right)^4.
    \]
    \item If $k = 2$, let $\lambda_2, \lambda_3 \in (1/2, 1]$ be the two large residual eigenvalues and $R = S - \lambda_2 - \lambda_3 \ge 0$ be the remaining trace. Then $\lambda_2 + \lambda_3 = S - R \le s - R$, so AM--GM gives $(2\lambda_2 - 1)(2\lambda_3 - 1) \le (\lambda_2 + \lambda_3 - 1)^2 \le (s - 1 - R)_+^2$, and the product is also at most $1$. The remaining eigenvalues are below $1/2$ and contribute at most $e^{-2R}$, establishing~\eqref{eq:two-mode-bound}.

    For~\eqref{eq:star-penalty}, fix $w = u$. Adding the row and column for $e$ to $K[D]$ yields $K[D \cup \{e\}]$, of which $K[\delta(u)]$ is a principal submatrix. By Cauchy interlacing, the sum of all eigenvalues of $K[D \cup \{e\}]$ beyond its top four is at most the sum of all eigenvalues of $K[D]$ beyond its top three, namely $R$. Restricting to the principal submatrix $K[\delta(u)]$ can only decrease tail eigenvalue sums (by Ky Fan's variational principle, the sum of the top four eigenvalues decreases by at most the decrease in trace), so the sum of eigenvalues of $K[\delta(u)]$ beyond its top four is at most $R$. After stripping the unit mode of $K[\delta(u)]$, the first three residual eigenvalues (padded with zeros if needed) therefore have sum $a \ge (m(\delta(u)) - 1 - R)_+ \ge (h - R)_+$. If $F_{\delta(u)} \ge 0$,~\eqref{eq:star-penalty} is trivial because $B_h(R) > 0$. If $F_{\delta(u)} < 0$, all residual eigenvalues lie in $[0, 1/2)$, so AM--GM on the first three and $1 - 2\lambda \le e^{-2\lambda}$ on the rest yield
    \[
    -F_{\delta(u)} \;\le\; \left(1 - \frac{2a}{3}\right)^3 e^{-2(h - a)}.
    \]
    Differentiating $g(a) := \bigl(1 - \frac{2a}{3}\bigr)^3 e^{-2(h-a)}$ gives $g'(a) = -\frac{4a}{3}\bigl(1 - \frac{2a}{3}\bigr)^2 e^{-2(h-a)} \le 0$ for $0 \le a \le 3/2$, so $g$ is nonincreasing there; this range suffices because three eigenvalues below $1/2$ sum to less than $3/2$. Substituting $a \ge (h - R)_+$ gives $-F_{\delta(u)} \le B_h(R)$, which is nondecreasing for $R \in [0, h]$ and constant for $R \ge h$. \qedhere
\end{itemize}
\end{proof}

\begin{proposition}[Certified scalar parity bounds]
\label{prop:certified-parity}
Under the hypotheses of \Cref{lem:parity-envelope}, suppose in addition that $-F_D \le \mathrm{cap}$ holds. Then for each row of \Cref{tab:parity-cases}, $\PEE(e)$ exceeds the listed lower bound.
\end{proposition}

\begin{table}[t]
\centering
\caption{Certified scalar lower bounds on $\PEE(e)$ from \Cref{lem:parity-envelope}.}
\label{tab:parity-cases}
\small
\begin{tabular}{@{}lrrrlr@{}}
\toprule
Case & $h$ & $s$ & Cap on $-F_D$ & Partition endpoints for $R$ & $\PEE(e) \ge$ \\
\midrule
Matched & $0.960$ & $1.667$ & $1$ & $0,\; 0.004,\; 0.025,\; 0.14$ & $0.115$ \\
Ordinary good & $0.992$ & $3.001$ & $0.65$ & $0,\; 0.225,\; 0.26,\; 0.36$ & $0.050$ \\
Ordinary large & $0.992$ & $1.901$ & $1$ & $0,\; 0.08$ & $0.020$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
For every $t \ge 0$, the truncated Taylor reciprocal $E(t) := \bigl(\sum_{j=0}^{11} t^j / j!\bigr)^{-1}$ is a rational upper bound on $e^{-t}$ because all omitted terms of $e^t$ are nonnegative. (The verifier for Sections~\ref{sec:exact-cuts}--\ref{sec:algorithm} keeps two more terms; any truncation gives a valid bound.) For $k \in \{0, 4\}$ (or $F_D \ge 0$), \Cref{lem:parity-envelope}(i)--(ii) gives
\[
4\,\PEE(e) \;\ge\; 1 - 2 E(2h) - \max\Bigl(E(2h),\; \ind_{s > 2}\bigl(\tfrac{s-2}{2}\bigr)^4\Bigr).
\]
For $k = 2$, partition $[0, \infty)$ at the listed endpoints (including $[r_{\mathrm{last}}, h]$ and $[h, \infty)$, where $B_h(R) = e^{-2h}$ is constant). Because the right-hand side of~\eqref{eq:two-mode-bound} is nonincreasing in $R$ and $B_h(R)$ is nondecreasing in $R$, on every interval $[a, b]$ with $b \le h$ we have
\[
4\,\PEE(e) \;\ge\; 1 - \min\Bigl(\mathrm{cap},\; \min(1, (s - 1 - a)_+)^2 E(2a)\Bigr) - 2\left(1 - \frac{2}{3}(h - b)\right)^3 E(2b),
\]
and the ray $[r_{\mathrm{last}}, \infty)$ is covered by $[r_{\mathrm{last}}, h]$. Exact rational evaluation in \texttt{verifiers/verify\_atoms.py} confirms every interval and floor strictly.
\end{proof}

\subsection{Stable count estimates and prefix capacity factorization}
\label{sec:stable-capacity}

Sections~\ref{sec:exact-cuts} and~\ref{sec:explicit-rates} need lower bounds on joint count probabilities, for example the probability of hitting each of two sides of a child boundary once, hitting another boundary once, and avoiding a set of forbidden labels. Because the joint generating polynomial of counts on disjoint label sets $F_1, \dots, F_r$ under a product of determinantal spanning-tree (and rank-one) laws is $\det\bigl(I + \sum_{i=1}^r (z_i - 1) K[F_i]\bigr)$ (or a positive tilt or conditioning thereof), it is real stable with nonnegative coefficients and satisfies $p(\mathbf{1}) = 1$.

We invoke the real-stable coefficient inequality of Gurvits, Klein, and Leake~\cite[Theorem~4.1 and Corollary~5.13]{GurvitsKleinLeake2024}: if $p(z_1, \dots, z_j)$ is a real-stable polynomial with nonnegative coefficients, then the coefficient of $z_1 \cdots z_j$ satisfies
\begin{equation}
\label{eq:gkl-capacity}
[z_1 \cdots z_j]\, p(z) \;\ge\; e^{-j} \inf_{z_1, \dots, z_j > 0} \frac{p(z_1, \dots, z_j)}{z_1 \cdots z_j}.
\end{equation}
Any coordinate targeted at zero can simply be set to $0$ (which preserves real stability and nonnegative coefficients), and stripping a compulsory factor $z_i$ (when a count is at least $1$ almost surely) preserves real stability and normalization.

The following factorization bounds the capacity on the right-hand side of~\eqref{eq:gkl-capacity} by single-prefix moments of the original (untilted) law.

\begin{lemma}[Prefix capacity factorization]
\label{lem:prefix-capacity}
Let $(X_1, \dots, X_j)$ be integer-valued counts on disjoint label sets under a law obtained from an independent product of determinantal spanning-tree or rank-one blocks (possibly after conditioning on fixed labels, stripping compulsory constants, and restoring an independently selected label from a single block), with joint generating polynomial $p(z_1, \dots, z_j) = \E[\prod_{i=1}^j z_i^{X_i}]$, and optionally an additional disjoint nonnegative count $X_0$ targeted at $0$ (set $z_0 = 0$). For any $z \in (0, \infty)^j$:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item Order the indices with $z_i > 1$ in decreasing order of $z_i$, forming nested prefixes $P_1 \subset P_2 \subset \dots \subset P_l$, and order the indices with $z_i \le 1$ in increasing order of $z_i$, forming nested prefixes $Q_1 \subset Q_2 \subset \dots \subset Q_{j-l}$. When $X_0$ is present it is placed first on the negative list, so that every $Q_b$ also contains the index $0$. Then
    \begin{equation}
    \label{eq:prefix-factor}
    \frac{\E\bigl[\ind_{X_0 = 0} \prod_{i=1}^j z_i^{X_i}\bigr]}{\prod_{i=1}^j z_i}
    \;\ge\; \Prb(X_0 = 0)\; \prod_{a=1}^{l} \E\bigl[r_a^{X(P_a) - |P_a|}\bigr]\; \prod_{b=1}^{j-l} \E\bigl[s_b^{X(Q_b) - |Q_b|}\bigr],
    \end{equation}
    where $X(S) := \sum_{i \in S} X_i$ and $|S|$ counts only the indices of $S$ in $\{1, \dots, j\}$ (the target of $X_0$ is $0$), the positive step ratios $r_a \ge 1$ satisfy $\prod_{a: i \in P_a} r_a = z_i$ for $z_i > 1$, and the negative step ratios $s_b \in (0, 1]$ satisfy $\prod_{b: i \in Q_b} s_b = z_i$ for $z_i \le 1$.
    \item For any single prefix $S$ of size $|S|$ with count $X = X(S)$ and ratio $r \ge 1$:
    \begin{itemize}[leftmargin=1.5em]
        \item if $|S| - \E[X] \le 1 - b$ with $b \in [0, 1]$, then $\E[r^{X - |S|}] \ge 1 + (\E[X] - |S|)(1 - 1/r) \ge b$;
        \item if $\E[(X - |S| + 1)_+] \ge c > 0$ and $\E[X] \ge |S| - 1 - \eta$ with $\eta \in [0, 1)$, then $\E[r^{X - |S|}] \ge \min\bigl(\frac{1 - \eta}{2}, c\bigr)$ for all $r \ge 1$.
    \end{itemize}
    Symmetrically, for $s \in (0, 1]$: if $\E[X] - |S| \le 1 - b$, then $\E[s^{X - |S|}] \ge b$; and if $\E[(|S| + 1 - X)_+] \ge c > 0$ and $\E[X] \le |S| + 1 + \eta$, then $\E[s^{X - |S|}] \ge \min\bigl(\frac{1 - \eta}{2}, c\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), write $\theta_a := \log r_a \ge 0$ for the positive prefixes $P_a$, $\eta_b := -\log s_b \ge 0$ for the negative prefixes $Q_b$, and $\eta_0 \to +\infty$ for the zero-targeted count $X_0$ (taking the limit $\eta_0 \to \infty$ at the end). Consider the log-generating function
\[
\Psi(\theta, \eta) \;:=\; \log \E\!\left[\exp\!\left(-\eta_0 X_0 + \sum_{a=1}^l \theta_a (X(P_a) - |P_a|) - \sum_{b=1}^{j-l} \eta_b (X(Q_b) - |Q_b|)\right)\right].
\]
Positive reweighting preserves the product-determinantal structure (and hence negative correlation between disjoint label sets, as well as fixed total tree size within each block). For any two distinct tilt parameters under the tilted measure $\mu_{\theta, \eta}$:
\begin{itemize}[leftmargin=1.5em]
    \item Within the positive list ($a < a'$, so $P_a \subset P_{a'}$),
    \[
    \frac{\partial^2 \Psi}{\partial \theta_a \partial \theta_{a'}} \;=\; \Cov_{\theta, \eta}\bigl(X(P_a), X(P_{a'})\bigr) \;=\; -\Cov_{\theta, \eta}\bigl(X(P_a), X(P_{a'}^c)\bigr) \;\ge\; 0,
    \]
    because the total count on every block is deterministic (fixed tree size or fixed single restored label) and $P_a$ is disjoint from $P_{a'}^c$.
    \item Within the negative list (including $X_0$ as the innermost prefix), both signs are negative and the prefixes are nested, so $\frac{\partial^2 \Psi}{\partial \eta_b \partial \eta_{b'}} = \Cov_{\theta, \eta}(X(Q_b), X(Q_{b'})) \ge 0$ by the same argument.
    \item Between the positive and negative lists, $P_a$ and $Q_b$ are disjoint and carry opposite signs, so $\frac{\partial^2 \Psi}{\partial \theta_a \partial \eta_b} = -\Cov_{\theta, \eta}(X(P_a), X(Q_b)) \ge 0$.
\end{itemize}
Because every mixed partial derivative of $\Psi$ with respect to distinct nonnegative coordinates is nonnegative everywhere on the positive orthant, integrating each coordinate from $0$ along the axes yields $\Psi(\theta, \eta) \ge \sum_a \Psi(\theta_a e_a) + \sum_b \Psi(\eta_b e_b) + \Psi(\eta_0 e_0)$, since $\Psi(0, 0) = 0$. Exponentiating and letting $\eta_0 \to \infty$ establishes~\eqref{eq:prefix-factor}.

For~(ii), let $r \ge 1$ and $k := X - |S| \in \Z$. Since $k \mapsto r^k$ is convex on $\R$, the secant line through $k = -1$ and $k = 0$ lies everywhere below $r^k$ on $\Z$:
\[
r^k \;\ge\; 1 + k\left(1 - \frac{1}{r}\right) \qquad \forall k \in \Z.
\]
Taking expectations gives $\E[r^{X - |S|}] \ge 1 + (\E[X] - |S|)(1 - 1/r)$. If $|S| - \E[X] \le 1 - b$, then since $1 - 1/r \in [0, 1)$, this is at least $1 - (1 - b) = b$. For the sharper bound, put $Z := X - (|S| - 1) = k + 1$. When $r \in [1, 2]$, the same secant line gives $\E[r^k] \ge 1 + (\E[Z] - 1)(1 - 1/r) \ge 1 - \frac{1 + \eta}{2} = \frac{1 - \eta}{2}$, because $\E[Z] \ge -\eta$ and $1 - 1/r \le 1/2$. When $r \ge 2$, every integer $Z \in \Z$ satisfies $r^{Z - 1} \ge Z_+$ (check $Z \le 0$ trivially, $Z = 1$ gives $1 \ge 1$, and $Z \ge 2$ gives $2^{Z-1} \ge Z$), so $\E[r^k] = \E[r^{Z - 1}] \ge \E[Z_+] \ge c$. The bounds for $s \in (0, 1]$ follow identically by replacing $r = 1/s \ge 1$ and $k = |S| - X$.
\end{proof}

In particular, if every prefix $S$ of size $i$ has absolute mean deviation $|\E[X(S)] - i| \le 1 - b_i$, then \Cref{lem:prefix-capacity} and~\eqref{eq:gkl-capacity} immediately give
\begin{equation}
\label{eq:simple-capacity}
\Prb(X_1 = \dots = X_j = 1) \;\ge\; e^{-j} \min_{0 \le l \le j} \left(\prod_{i=1}^l b_i\right)\left(\prod_{i=1}^{j-l} b_i\right).
\end{equation}

\subsection{Metric edge bound and rational derandomization}
\label{sec:derand}

The last two tools control the error made by using rational weights and remove the randomness. They suffice for atoms (Section~\ref{sec:atoms}). The laws of Section~\ref{sec:exact-cuts} have several independent blocks and need the extension in Section~\ref{sec:algorithm}.

\begin{lemma}[Metric edge bound]
\label{lem:metric-edge-bound}
For every $x \in \SEP(n)$ and metric $c : E \to \R_{\ge 0}$, every edge $uv \in E$ satisfies $c_{uv} \le C / 2$.
\end{lemma}

\begin{proof}
For $t \in [0, c_{uv})$, let $S_t := \{w \in V : c_{uw} \le t\}$. Then $u \in S_t$ and $v \notin S_t$, so $x(\delta(S_t)) \ge 2$. By the triangle inequality, any edge $ab \in \delta(S_t)$ has $|c_{ua} - c_{ub}| \le c_{ab}$ and crosses $t$ on an interval of length at most $c_{ab}$. Integrating over $t \in [0, c_{uv})$ gives $2 c_{uv} \le \int_0^{c_{uv}} x(\delta(S_t))\, dt \le \sum_{e \in E} c_e x_e = C$.
\end{proof}

\begin{theorem}[Deterministic rational approximation and single-block derandomization]
\label{thm:rational-approx}
Let $y \in \Q_{\ge 0}^E$ lie in the spanning-tree polytope of $H = (V, F)$ with $m = |F|$ edges, and let $\tau := 10^{-6} / (mn)$.
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item A deterministic polynomial-time algorithm computes positive rational weights $w \in \Q_{>0}^F$ of polynomially bounded bit length whose product-weight spanning-tree marginals $p = p(w)$ satisfy $\|y - p\|_\infty \le \tau$ (hence $\|y - p\|_1 \le 10^{-6}/n$).
    \item Given rational $w \in \Q_{>0}^F$, a metric $c \in \Q_{\ge 0}^E$, and any fractional $O(T)$-join vector $u(T) \in \Q_{\ge 0}^E$ whose coordinates are affine combinations of indicators of parity events $(-1)^{|T \cap A_j|}$ on polynomially many fixed edge sets $A_j \subseteq F$, a deterministic polynomial-time algorithm constructs a spanning tree $T$ of $H$ satisfying
    \[
    c(T) + c(J^*(T)) \;\le\; \E_{T' \sim \mu_w}\bigl[c(T') + c \cdot u(T')\bigr].
    \]
\end{enumerate}
\end{theorem}

\begin{proof}
For~(i), initialize $w_e = 1$ for all $e \in F$. At each iteration, compute $Z(w) = \det(B W B^\top)$ and all marginals $p_e(w) = w_e \det(B_{-e} W_{-e} B_{-e}^\top) / Z(w)$ by exact rational Bareiss determinants (where contraction deletes one row and column). If $\|y - p\|_\infty \le \tau$, stop. Otherwise, for each $e \in F$, let $v_e$ be $y_e - p_e$ rounded toward zero to an integer multiple of $\tau / 2$, and update $w_e \leftarrow w_e (1 + v_e / 4)$. Then $|v_e| \le 1$, so $1 + v_e / 4 \in [3/4, 5/4]$, and at least one coordinate has $|v_e| \ge \tau / 2$.

Consider $\Phi(w) := \log Z(w) - \sum_{e \in F} y_e \log w_e$. Since $y = \sum_T \lambda_T \chi_T$ is a convex combination of spanning trees, weighted AM--GM gives
\[
Z(w) \;\ge\; \max_T \prod_{e \in T} w_e \;\ge\; \prod_T \left(\prod_{e \in T} w_e\right)^{\lambda_T} \;=\; \prod_{e \in F} w_e^{y_e},
\]
so $\Phi(w) \ge 0$ for all $w \in \R_{>0}^F$. Initially $\Phi(\mathbf{1}) = \log(\text{\# trees}) \le m \log 2$. In one step, setting $W' = W(I + \frac{1}{4}\diag(v))$, congruence of $M(I + \frac{1}{4}\diag(v))M^\top$ with a positive-definite perturbation whose eigenvalues $t_j$ satisfy $\log t_j \le t_j - 1$ gives
\[
\log Z(w') - \log Z(w) \;\le\; \tr\bigl((M M^\top)^{-1} M \tfrac{1}{4}\diag(v) M^\top\bigr) \;=\; \frac{1}{4} \sum_{e \in F} p_e v_e.
\]
Using $\log(1 + s) \ge s - s^2$ for $|s| \le 1/4$ on $s = v_e / 4$, we obtain
\begin{align*}
\Phi(w') - \Phi(w)
&\;\le\; \frac{1}{4} \sum_{e \in F} (p_e - y_e) v_e + \frac{1}{16} \sum_{e \in F} y_e v_e^2 \\
&\;\le\; -\frac{1}{4} \sum_{e \in F} v_e^2 + \frac{1}{16} \sum_{e \in F} v_e^2 \;=\; -\frac{3}{16} \sum_{e \in F} v_e^2 \;\le\; -\frac{3\tau^2}{64},
\end{align*}
using $(y_e - p_e) v_e \ge v_e^2$ and $y_e \le 1$. Thus the loop terminates in at most $\lceil \frac{64 m \log 2}{3\tau^2} \rceil = O(m^3 n^2)$ iterations. Each multiplier has denominator at most $8 / \tau = 8 \cdot 10^6 m n$, so every weight $w_e$ has bit length $O(m^3 n^2 \log(mn))$, and exact rational arithmetic runs in polynomial time.

For~(ii), we derandomize $\mu_w$ by conditional expectations, fixing edges of $F$ one by one. With contracted edges $I$ and deleted edges $O$, the conditional distribution of $T' \setminus I$ is the product-weight spanning-tree distribution on $H' = (H / I) \setminus O$ (keeping parallel edges distinct). For any parity set $A_j \subseteq F$ with fixed sign $\sigma_j := (-1)^{|A_j \cap I|}$, the conditional expectation of $(-1)^{|T' \cap A_j|}$ is
\[
\sigma_j \cdot \frac{\det\bigl(B_{H'} W_{H'}^{(A_j)} B_{H'}^\top\bigr)}{\det\bigl(B_{H'} W_{H'} B_{H'}^\top\bigr)},
\]
where $W_{H'}^{(A_j)}$ negates the weights of surviving edges in $A_j \setminus (I \cup O)$. Choosing the branch of smaller exact rational conditional expectation of $c(T') + c \cdot u(T')$ at each step yields a spanning tree $T$ with $c(T) + c \cdot u(T) \le \E[c(T') + c \cdot u(T')]$, and Edmonds' matching algorithm~\cite{Edmonds1965,EdmondsJohnson1973} computes $J^*(T)$ with $c(J^*(T)) \le c \cdot u(T)$.
\end{proof}

%% file: sections/sec3_atoms.tex
\section{Atoms: \texorpdfstring{$1777/1200$}{1777/1200} for \texorpdfstring{$\delta \ge 1$}{delta >= 1} and the Linear-in-\texorpdfstring{$\delta$}{delta} Bound}
\label{sec:atoms}

This section proves \Cref{thm:atom-delta1,thm:atom-all-delta}. Throughout, $x \in \SEP(n)$ ($n \ge 4$) is a rational $(2+\delta)$-atom with $\delta > 0$, $c : E \to \Q_{\ge 0}$ is a metric on $K_n$ with $C = c \cdot x > 0$, and $d_i := \min_{k \ne i} c_{ik}$ denotes the cost of a cheapest edge at vertex $i \in V$. For every edge $e = uv$, the pair cut $x(\delta(\{u, v\})) = 4 - 2x_e \ge 2 + \delta$ gives
\begin{equation}
\label{eq:pair-cap}
x_e \;\le\; 1 - \frac{\delta}{2}.
\end{equation}
Since some $x_e$ is positive, every atom has $\delta < 2$, so the case $\delta \ge 1$ below means $1 \le \delta < 2$. Summing $\sum_{e \ni i} c_e x_e \ge 2 d_i$ over all $i \in V$ gives
\begin{equation}
\label{eq:d0-bound}
D_0 \;:=\; \sum_{i \in V} d_i \;\le\; \frac{1}{2} \sum_{i \in V} \sum_{e \ni i} c_e x_e \;=\; C.
\end{equation}

\subsection{Cut value at least three: Proof of \texorpdfstring{\Cref{thm:atom-delta1}}{Theorem 1.1}}
\label{sec:delta1}

Assume $\delta \ge 1$, so $x(\delta(S)) \ge 3$ for every $S \subset V$ with $2 \le |S| \le n - 2$.

If $n \le 50$, return the baseline tour~\eqref{eq:baseline}. Its cost is at most $(3/2 - 1/n)C \le (3/2 - 1/50)C = 1.48\, C < \frac{1777}{1200} C$, because $1/50 = 24/1200 > 23/1200 = 0.115/6$.

Assume henceforth that $n > 50$. Set $j := n \bmod 2 \in \{0, 1\}$, $a := 1 - j/n$, and $b := (n-1)/(n - j/3)$. Define the matching coefficient $\alpha_M := \frac{2b}{3} + \frac{1 - 0.115}{3}$. We choose a matching $M$ on $V$ covering all but $j$ vertices (leaving one vertex $\hat v$ exposed when $j = 1$, and none when $j = 0$) minimizing
\[
\alpha_M\, c(M) + \frac{j}{3}\, d_{\hat v}.
\]
This minimization reduces to a minimum-weight perfect matching problem solvable in deterministic polynomial time by Edmonds' algorithm~\cite{Edmonds1965}: for $j = 0$ we optimize $\alpha_M c_e$ on $K_n$; for $j = 1$ we add a dummy vertex $v_0$ connected to each $i \in V$ by an edge of weight $d_i / 3$.

\begin{lemma}[Fractional matching bound]
\label{lem:matching-bound}
The optimal matching $M$ satisfies
\[
\alpha_M\, c(M) + \frac{j}{3}\, d_{\hat v} \;\le\; \frac{a}{2}\alpha_M\, C + \frac{j}{3n}\, C.
\]
\end{lemma}

\begin{proof}
Define a fractional vector $x'$ by putting $a x_e / 2$ on every edge $e \in E$, and (when $j = 1$) putting $1/n$ on every dummy edge $(v_0, i)$. At every $i \in V$, the fractional degree is $a \cdot 2/2 + j/n = 1$, and when $j = 1$ the dummy vertex $v_0$ has degree $n \cdot (1/n) = 1$. For every odd subset $S$ of the vertex set: if $j = 0$, then $x'(\delta(S)) = \frac{1}{2}x(\delta(S)) \ge 1$; if $j = 1$, choose the shore $S$ avoiding $v_0$ (of odd size $k \ge 1$), so $x'(\delta(S)) = \frac{a}{2}x(\delta(S)) + \frac{k}{n}$, which equals $1$ when $S = V$ and is at least $a + \frac{k}{n} \ge 1$ otherwise. By Edmonds' perfect matching polytope theorem~\cite{Edmonds1965}, the minimum integral objective is at most the objective of $x'$, namely $\frac{a}{2}\alpha_M C + \frac{j}{3n} D_0$. Applying~\eqref{eq:d0-bound} completes the proof.
\end{proof}

Now define the spanning-tree target vector
\[
y \;:=\; b\left(\frac{2}{3}\,x + \frac{2}{3}\,\chi_M\right),
\]
where $\chi_M \in \{0, 1\}^E$ is the incidence vector of $M$.

\begin{lemma}[Tree feasibility and matched-edge parity]
\label{lem:matched-tree}
The vector $y$ lies in the spanning-tree polytope of $\supp(y)$. Let $\mu_w$ be a product-weight spanning-tree distribution on $\supp(y)$ whose marginals $m$ satisfy $\|m - y\|_1 \le 10^{-6}/n$. Then every matched edge $e \in M$ satisfies $\PEE(e) \ge 0.115$.
\end{lemma}

\begin{proof}
The total mass of $y$ is $b\bigl(\frac{2}{3}n + \frac{2}{3}\cdot\frac{n-j}{2}\bigr) = b(n - j/3) = n - 1$. For any $S \subset V$ with $2 \le |S| \le n - 2$, the cut assumption $x(\delta(S)) \ge 3$ gives $x(E(S)) = |S| - \frac{1}{2}x(\delta(S)) \le |S| - 3/2$, while $\chi_M(E(S)) \le |S|/2$. Hence
\[
y(E(S)) \;\le\; b\left(\frac{2}{3}\left(|S| - \frac{3}{2}\right) + \frac{1}{3}|S|\right) \;=\; b(|S| - 1) \;<\; |S| - 1.
\]
For $|S| = n - 1$ (complement of a single vertex $v$), $y(\delta(v)) \ge \frac{4b}{3} \ge \frac{4}{3}\cdot\frac{50}{51} > 1$, so $y(E(S)) = (n-1) - y(\delta(v)) < |S| - 1$. Thus $y$ lies in the spanning-tree polytope.

Now fix $e = uv \in M$. Both endpoints are covered by $M$, so $y(\delta(u)) = y(\delta(v)) = b\bigl(\frac{4}{3} + \frac{2}{3}\bigr) = 2b$. By~\eqref{eq:pair-cap} with $\delta \ge 1$ we have $x_e \le 1/2$, and therefore $\frac{2b}{3} \le y_e \le b$. Because $n > 50$, we have $b \ge 50/51$ and $1 - b = \frac{1 - j/3}{n - j/3} \ge \frac{2}{3n} > \frac{10^{-6}}{n}$. Consequently, the residual star traces satisfy
\[
m(\delta(u)) - 1 \;\in\; \left[2b - 1 - \frac{10^{-6}}{n},\; 2b - 1 + \frac{10^{-6}}{n}\right] \;\subset\; [0.960,\, 1),
\]
and identically for $v$. For $D = \delta(\{u, v\})$, the residual trace $S = m(D) - 1 = m(\delta(u)) + m(\delta(v)) - 2m_e - 1$ satisfies
\[
0.960 \;<\; 2b - 1 - \frac{10^{-6}}{n} \;\le\; S \;\le\; \frac{8b}{3} - 1 + \frac{10^{-6}}{n} \;<\; \frac{5}{3} + 10^{-6} \;<\; 1.667.
\]
The hypotheses of the Matched row in \Cref{prop:certified-parity} are satisfied, giving $\PEE(e) \ge 0.115$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:atom-delta1}]
For $n > 50$, compute $M$ and apply \Cref{thm:rational-approx}(i) to construct rational weights $w$ on $\supp(y)$ with $\|m - y\|_1 \le 10^{-6}/n$. Given a spanning tree $T$, define the fractional vector
\[
u(T) \;:=\; \frac{1}{3} x \;+\; \frac{1}{3} \sum_{e = uv \in M} \ind\bigl[\deg_T(u)\text{ odd or }\deg_T(v)\text{ odd}\bigr]\, \chi_e \;+\; \frac{j}{3}\,\chi_{\hat e},
\]
where $\hat e$ is a cheapest edge at the exposed vertex $\hat v$ when $j = 1$. We verify that $u(T)$ is $O(T)$-join feasible for every $T$:
\begin{itemize}[leftmargin=2em]
    \item Every nontrivial cut $S$ ($2 \le |S| \le n - 2$) has $u(T)(\delta(S)) \ge \frac{1}{3} x(\delta(S)) \ge 1$.
    \item Every odd singleton $\{v\}$ has $\frac{1}{3}x(\delta(v)) = \frac{2}{3}$ plus $\frac{1}{3}$ from its incident edge in $M$ (if $v \ne \hat v$) or from $\hat e$ (if $v = \hat v$), giving $u(T)(\delta(v)) \ge 1$.
\end{itemize}
Because $\ind[\deg_T(u)\text{ odd or }\deg_T(v)\text{ odd}] = 1 - \ind[\deg_T(u)\text{ even and }\deg_T(v)\text{ even}]$ is an affine combination of parity characters via~\eqref{eq:pee-identity}, \Cref{thm:rational-approx}(ii) deterministically constructs a spanning tree $T$ and minimum $O(T)$-join $J^*(T)$ with total cost at most $\E_{T' \sim \mu_w}[c(T') + c \cdot u(T')]$.

By \Cref{lem:metric-edge-bound}, $\|m - y\|_1 \le 10^{-6}/n$ increases expected tree cost by at most $\frac{10^{-6}}{2n} C < \frac{10^{-6}}{n} C$. Using \Cref{lem:matched-tree} and \Cref{lem:matching-bound}, we obtain
\begin{align*}
\E\bigl[c(T') + c \cdot u(T')\bigr]
&\;\le\; \frac{2b}{3} C + \frac{2b}{3} c(M) + \frac{10^{-6}}{n} C + \frac{1}{3} C + \frac{1 - 0.115}{3} c(M) + \frac{j}{3} d_{\hat v} \\
&\;=\; \left(\frac{2b}{3} + \frac{1}{3} + \frac{10^{-6}}{n}\right) C + \alpha_M c(M) + \frac{j}{3} d_{\hat v} \\
&\;\le\; \left(\frac{2b}{3} + \frac{1}{3} + \frac{a}{2}\alpha_M + \frac{j}{3n} + \frac{10^{-6}}{n}\right) C.
\end{align*}
Observe the exact identity $\frac{2b}{3} + \frac{ab}{3} = \frac{b(2+a)}{3} = \frac{n-1}{n - j/3}\cdot \frac{3 - j/n}{3} = \frac{n-1}{n} = q$. Thus the coefficient of $C$ equals
\[
q + \frac{1}{3} + \frac{1 - 0.115}{6} a + \frac{j}{3n} + \frac{10^{-6}}{n}
\;=\; \left(1 - \frac{1 - j/3 - 10^{-6}}{n}\right) + \frac{1}{3} + \frac{1 - 0.115}{6} a.
\]
Since $1 - j/3 - 10^{-6} > 0$ and $a \le 1$, this coefficient is strictly smaller than
\[
1 + \frac{1}{3} + \frac{1 - 0.115}{6} \;=\; \frac{3}{2} - \frac{0.115}{6} \;=\; \frac{1777}{1200} \;<\; 1.480834.
\]
Shortcutting the Eulerian multigraph $T \cup J^*(T)$ yields the claimed tour.
\end{proof}

\subsection{Local projection variance and star-sum parity for \texorpdfstring{$0 < \delta < 1$}{0 < delta < 1}}
\label{sec:variance}

Assume now that $0 < \delta < 1$, and set $r := \frac{\delta}{2(2+\delta)} \in (0, 1/6)$. If $n \le 250$, the baseline tour~\eqref{eq:baseline} costs at most $(3/2 - 1/250)C$, which already beats $(3/2 - \frac{11}{500} r)C$ because $1/250 > \frac{11}{500} \cdot \frac{1}{6} > \frac{11}{500} r$.

Assume henceforth that $n > 250$. Apply \Cref{thm:rational-approx}(i) to target $z = qx$ on $\supp(x)$ to obtain rational weights $w$ with marginals $m$ satisfying $\|m - z\|_1 \le 10^{-6}/n$. Write $p_e := m_e$, and for each edge $e = uv \in \supp(x)$ set $D_e := \delta(\{u, v\})$ and $V_e := \tr(K[D_e] - K[D_e]^2)$. Since $n > 250$, $q \ge 250/251$, so for every $v \in V$ the residual star trace satisfies $m(\delta(v)) - 1 \in [2q - 1 - 10^{-6}/n, 2q - 1 + 10^{-6}/n] \subset [0.992, 1)$, and for every edge $e$ the pair residual trace $S_e = m(D_e) - 1$ satisfies $0.992 \le S_e \le 4q - 1 + 10^{-6}/n < 3 < 3.001$. When $x_e \ge 0.55$, we also have $S_e \le q(4 - 1.1) - 1 + 10^{-6}/n < 1.901$. Hence:
\begin{itemize}[leftmargin=2em]
    \item Every edge with $-F_{D_e} \le 0.65$ satisfies $\PEE(e) \ge 0.050$ (Ordinary good row of \Cref{prop:certified-parity}).
    \item Every edge with $x_e \ge 0.55$ satisfies $\PEE(e) \ge 0.020$ (Ordinary large row of \Cref{prop:certified-parity}).
\end{itemize}

Call an edge $e$ \emph{bad} if $-F_{D_e} > 0.65$. For a bad edge, the $k = 0$ and $k = 4$ bounds of \Cref{lem:parity-envelope} are at most $e^{-2(0.992)} < 0.138$ and $((3.001 - 2)/2)^4 < 0.063$, both far below $0.65$; hence $K[D_e]$ has exactly $k = 2$ large residual eigenvalues $\lambda_2, \lambda_3 \in (1/2, 1]$. Setting $d_e := -\frac{1}{2}\ln(-F_{D_e}) \in [0, 0.216)$ (verified via $E(0.432) < 0.65$) and applying $|1 - 2\lambda| \le e^{-2\min(\lambda, 1 - \lambda)}$ to every eigenvalue $\lambda_i$ of $K[D_e]$ yields
\[
-F_{D_e} \;=\; \prod_i |1 - 2\lambda_i| \;\le\; \exp\!\left(-2 \sum_i \min(\lambda_i, 1 - \lambda_i)\right),
\]
whence
\begin{equation}
\label{eq:bad-edge-bounds}
V_e \;=\; \sum_i \lambda_i(1 - \lambda_i) \;\le\; \sum_i \min(\lambda_i, 1 - \lambda_i) \;\le\; d_e \;<\; 0.216, \qquad |S_e - 2| \;\le\; d_e, \qquad R_e \;\le\; d_e.
\end{equation}
Here $|S_e - 2| \le d_e$ holds because $(1 - \lambda_2) + (1 - \lambda_3) \le d_e$ and $R_e \le d_e$, while $S_e - 2 = R_e - (1 - \lambda_2) - (1 - \lambda_3)$. Write $S_e = m(\delta(u)) + m(\delta(v)) - 2p_e - 1$. The two star traces have total error at most $2 \cdot 10^{-6}/n$, since the error on $e$ is counted in both, so $S_e = 4q - 1 - 2p_e \pm 2 \cdot 10^{-6}/n$. As $q \ge 250/251$, this forces $0.38 < p_e < 0.61$, $x_e < 0.62$, and $p_e(1 - p_e) > 0.216$ for every bad edge.

The main step is the following projection inequality.

\begin{lemma}[Local projection variance inequality]
\label{lem:four-edge-variance}
For any vertex $u \in V$ and any set $I \subseteq \delta(u)$ of $k \ge 4$ distinct edges incident to $u$,
\begin{equation}
\label{eq:variance-ineq}
\sum_{e \in I} V_e \;\ge\; \sum_{e \in I} p_e(1 - p_e) + (k - 4)[\delta(u), \delta(u)^c] \;\ge\; \sum_{e \in I} p_e(1 - p_e).
\end{equation}
In particular, at most three edges incident to $u$ are bad.
\end{lemma}

\begin{proof}
Set $H := \delta(u)$ and $L := [H, H^c]$. For each $e = uv \in I$, put $A_e := H \setminus \{e\}$, $B_e := \delta(v) \setminus \{e\}$, and $Y_e := (H \cup B_e)^c$, so $D_e = A_e \sqcup B_e$ and $D_e^c = \{e\} \sqcup Y_e$ (since $G$ is simple). Because $K$ is an orthogonal projection ($K^2 = K$),
\[
V_e \;=\; \tr(K[D_e] - K[D_e]^2) \;=\; [D_e, D_e^c] \;=\; [A_e, Y_e] + [B_e, Y_e] + [A_e, e] + [B_e, e].
\]
Since $H^c = B_e \sqcup Y_e$, expanding $L = [H, H^c] = [A_e, B_e] + [A_e, Y_e] + [e, B_e] + [e, Y_e]$ gives $[A_e, Y_e] + [B_e, e] = L - [A_e, B_e] - [e, Y_e]$. Dropping $[B_e, Y_e] \ge 0$ yields
\[
V_e \;\ge\; L - [A_e, B_e] - [e, Y_e] + [A_e, e].
\]
Now sum over all $e \in I$:
\begin{itemize}[leftmargin=2em]
    \item Every edge $j \in H^c$ has only two endpoints, so $j$ belongs to $B_e$ for at most two edges $e \in I$; hence $\sum_{e \in I} [A_e, B_e] \le \sum_{e \in I} [H, B_e] \le 2L$.
    \item Since $Y_e \subseteq H^c$, $\sum_{e \in I} [e, Y_e] \le \sum_{e \in I} [e, H^c] \le L$.
    \item For each $e \in I$, $[A_e, e] = \sum_{j \ne e} K_{ej}^2 - [e, H^c] = p_e(1 - p_e) - [e, H^c]$, so $\sum_{e \in I} [A_e, e] \ge \sum_{e \in I} p_e(1 - p_e) - L$.
\end{itemize}
Adding the three bounds yields $\sum_{e \in I} V_e \ge (k - 4)L + \sum_{e \in I} p_e(1 - p_e) \ge \sum_{e \in I} p_e(1 - p_e)$. Because every bad edge satisfies $V_e < 0.216 < p_e(1 - p_e)$, four bad edges incident to $u$ would violate~\eqref{eq:variance-ineq}.
\end{proof}

\begin{proposition}[Aggregate incident-star parity]
\label{prop:star-sum}
For every vertex $u \in V$ (when $n > 250$),
\begin{equation}
\label{eq:star-sum}
\sum_{e \ni u} x_e \PEE(e) \;\ge\; 0.045.
\end{equation}
\end{proposition}

\begin{proof}
Let $B_u \subseteq \delta(u)$ be the set of bad edges incident to $u$; by \Cref{lem:four-edge-variance}, $|B_u| \le 3$. If $|B_u| \le 2$, start from the good-edge baseline $0.050 \sum_{e \ni u} x_e = 0.100$. Each bad edge $e \in B_u$ loses at most $0.55 \cdot 0.050 = 0.0275$ when $x_e < 0.55$, and at most $0.62 \cdot (0.050 - 0.020) = 0.0186 < 0.0275$ when $x_e \ge 0.55$ (by the Ordinary large bound $\PEE(e) \ge 0.020$). Hence $\sum_{e \ni u} x_e \PEE(e) \ge 0.100 - 2(0.0275) = 0.045$.

Suppose $|B_u| = 3$, say $B_u = \{e_1, e_2, e_3\}$. Partition the range $[0, 0.216]$ of $d_e$ into ten closed intervals with endpoints
\[
0,\; 0.05,\; 0.06,\; 0.07,\; 0.08,\; 0.10,\; 0.125,\; 0.15,\; 0.18,\; 0.20,\; 0.216.
\]
For any bad edge $e$ with $d_e \in [\ell, t]$,~\eqref{eq:bad-edge-bounds} together with $4q - 3 - 2 \cdot 10^{-6}/n > 0.984$ and $q > 0.996$ gives $p_e \in [A, B]$ and $x_e \le X$, where
\[
A := \frac{0.984 - t}{2} - 0.0001, \qquad B := \frac{1 + t}{2} + 0.0001, \qquad X := \frac{B}{0.996}.
\]
Setting $g := \min(A(1-A), B(1-B)) - t$ and $P := \max\bigl(0,\; (1 - E(2\ell) - 2\widehat{B}_{0.992}(t))/4\bigr)$ (where $\widehat{B}_h(t)$ replaces $e^{-2t}$ by $E(2t)$ in~\eqref{eq:star-penalty}), we have $p_e(1 - p_e) - V_e \ge g > 0$ and $\PEE(e) \ge P$.

Now consider any fourth edge $f \in \delta(u) \setminus B_u$. Applying \Cref{lem:four-edge-variance} to $\{e_1, e_2, e_3, f\}$ yields
\[
V_f \;\ge\; p_f(1 - p_f) + \sum_{j=1}^3 g_j.
\]
If $p_f \in [0.13, 0.87]$, then $p_f(1 - p_f) > 0.11$, so $V_f \ge 0.11 + \sum_{j=1}^3 g_j$ and therefore $|F_{D_f}| = \prod_i |1 - 2\lambda_i| \le e^{-2\sum \lambda_i(1-\lambda_i)} = e^{-2V_f} \le E(2(0.11 + \sum_{j=1}^3 g_j))$ (using $|1 - 2\lambda| \le e^{-2\lambda(1-\lambda)}$ for all $\lambda \in [0, 1]$). If instead $p_f < 0.13$ or $p_f > 0.87$, then either $S_f > 2.72$ or $S_f < 1.261$; in the first case the two-mode bound gives $-F_{D_f} \le e^{-2(S_f - 2)} < e^{-1.44} < 0.24$ (since $R_f \ge S_f - 2 > 0.72$), and in the second case $(s - 1)^2 \le (0.261)^2 < 0.24$, while zero and four large modes also lie below $0.24$. Since the two star penalties sum to at most $2 E(2 \cdot 0.992) < 0.276$, every edge $f \in \delta(u) \setminus B_u$ satisfies
\[
\PEE(f) \;\ge\; G \;:=\; \max\!\left(0.050,\; \frac{1 - 0.276 - \max\bigl(0.24,\; E\bigl(2(0.11 + \sum_{j=1}^3 g_j)\bigr)\bigr)}{4}\right).
\]
Consequently,
\[
\sum_{e \ni u} x_e \PEE(e) \;\ge\; 2G - \sum_{j=1}^3 X_j (G - P_j)_+.
\]
The exact rational verifier \texttt{verifiers/verify\_atoms.py} evaluates this expression over all $\binom{10 + 3 - 1}{3} = 220$ unordered triples of closed intervals and confirms $2G - \sum_{j=1}^3 X_j(G - P_j)_+ > 0.045$ for every triple.
\end{proof}

\subsection{Metric cost aggregation and Kruskal fallback: Proof of \texorpdfstring{\Cref{thm:atom-all-delta}}{Theorem 1.2}}
\label{sec:kruskal}

\begin{proof}[Proof of \Cref{thm:atom-all-delta}]
For $\delta \ge 1$, \Cref{thm:atom-delta1} saves $\frac{23}{1200}C$ below $\frac{3}{2}C$. The saving claimed here is smaller: $\frac{\delta}{2(2+\delta)} < \frac{1}{2}$, so it is less than $\frac{11}{1000}C$, and $\frac{23}{1200} > \frac{11}{1000}$. (By~\eqref{eq:pair-cap}, $\delta < 2$, so it is in fact below $\frac{11}{2000}C$.) For $0 < \delta < 1$ and $n \le 250$, the baseline tour~\eqref{eq:baseline} suffices.

Assume $0 < \delta < 1$ and $n > 250$, and write $r = \frac{\delta}{2(2+\delta)}$. Compute rational product weights $w$ for target $z = qx$ via \Cref{thm:rational-approx}(i). We compute two candidate tours deterministically and return the cheaper one.

\medskip\noindent\textbf{Candidate 1 (Parity-discounted tree tour).}
Define the fractional $O(T)$-join vector
\[
u_e(T) \;:=\; \left(\frac{1}{2} - r\,\ind\bigl[\deg_T(u)\text{ even and }\deg_T(v)\text{ even}\bigr]\right) x_e \qquad (e = uv \in E).
\]
At any odd singleton $\{w\}$, the indicator vanishes on every $e \in \delta(w)$, so $u(T)(\delta(w)) = \frac{1}{2}x(\delta(w)) = 1$. At any nontrivial cut $S$ ($2 \le |S| \le n - 2$), $x(\delta(S)) \ge 2 + \delta$, so $u(T)(\delta(S)) \ge (\frac{1}{2} - r)(2 + \delta) = 1$. Thus $u(T)$ is deterministically $O(T)$-join feasible.

For every edge $e = uv$, the definition of $d_u, d_v$ gives $2 c_{uv} \ge d_u + d_v$. Summing \Cref{prop:star-sum} weighted by $d_u / 2$ over all $u \in V$ yields
\[
\sum_{e \in E} c_e x_e \PEE(e) \;\ge\; \frac{1}{2} \sum_{u \in V} d_u \sum_{e \ni u} x_e \PEE(e) \;\ge\; 0.0225\, D_0.
\]
By \Cref{thm:rational-approx}(ii) and \Cref{lem:metric-edge-bound}, deterministic derandomization produces a tour of cost at most
\[
\left(q + \frac{10^{-6}}{n} + \frac{1}{2}\right) C - 0.0225\, r D_0 \;<\; \frac{3}{2} C - 0.0225\, r D_0.
\]
Whenever $D_0 \ge 0.98\, C$, since $0.0225 \times 0.98 = 0.02205 > 0.022 = \frac{11}{500}$, Candidate~1 achieves cost at most $\bigl(\frac{3}{2} - \frac{11}{500} r\bigr) C$.

\medskip\noindent\textbf{Candidate 2 (Kruskal MST fallback).}
Compute a minimum spanning tree $\MST$ of $(K_n, c)$ and pair it with its minimum $O(\MST)$-join (costing at most $C/2$). For each threshold $t \ge 0$, let $G_t = (V, \{e \in E : c_e \le t\})$ have $k(t)$ connected components and $s(t)$ isolated vertices, and let $X(t) := \sum_{e : c_e > t} x_e$. We claim that for every $t \ge 0$,
\begin{equation}
\label{eq:kruskal-cut-count}
k(t) - 1 \;\le\; \frac{2 X(t) + \delta s(t)}{2 + \delta}.
\end{equation}
This is trivial for $k(t) = 1$. For $k(t) \ge 2$, sum $x(\delta(C_i))$ over the $k(t)$ connected components $C_i$ of $G_t$. Every edge of cost $> t$ is counted at most twice, so $\sum_{i=1}^{k(t)} x(\delta(C_i)) \le 2 X(t)$. Each of the $s(t)$ isolated vertices contributes $2$; each remaining component of size $2 \le |C_i| \le n - 2$ contributes at least $2 + \delta$; and at most one component can have size $n - 1$ (contributing $2$, losing $\delta$ relative to $2 + \delta$). Therefore
\[
2 X(t) \;\ge\; 2 s(t) + (2 + \delta)(k(t) - s(t)) - \delta \;=\; (2 + \delta)(k(t) - 1) - \delta s(t) + 2 \;>\; (2 + \delta)(k(t) - 1) - \delta s(t),
\]
proving~\eqref{eq:kruskal-cut-count}. Integrating~\eqref{eq:kruskal-cut-count} over $t \in [0, \infty)$ using Kruskal's identity $\int_0^\infty (k(t) - 1)\, dt = c(\MST)$, $\int_0^\infty X(t)\, dt = C$, and $\int_0^\infty s(t)\, dt = \sum_{u \in V} d_u = D_0$ gives
\[
c(\MST) \;\le\; \frac{2 C + \delta D_0}{2 + \delta} \;=\; C - \frac{\delta}{2 + \delta}(C - D_0) \;=\; C - 2r(C - D_0).
\]
Hence when $D_0 < 0.98\, C$, Candidate~2 costs at most $(3/2 - 0.04\, r) C < (3/2 - \frac{11}{500} r) C$. Taking the cheaper of Candidates~1 and~2 establishes \Cref{thm:atom-all-delta}.
\end{proof}

%% file: sections/sec4_exact_cuts.tex
\section{Exact Cuts at Arbitrary Nesting Depth}
\label{sec:exact-cuts}

An atom has no proper minimum cuts, so Section~\ref{sec:atoms} could discount the parity vector on every edge at once. With proper minimum cuts present, a cut of value exactly $2$ leaves no slack, and any reduction that crosses it must be repaid whenever the cut is odd. This section sets up reductions and repayments that close up at every level of the minimum-cut hierarchy, whatever its depth. Section~\ref{sec:hierarchy-rules} defines the hierarchy, the tree law, and the repair rules. Section~\ref{sec:polygon-flow} treats polygons. Section~\ref{sec:matching-011} shows that half-mass bundles with poor parity form a matching at each degree node. Section~\ref{sec:general-depth} combines these for an arbitrary gap $\delta > 0$.

Throughout Sections~\ref{sec:exact-cuts} through~\ref{sec:algorithm}, $x \in \SEP(n)$ ($n \ge 3$) is a rational $\delta$-gapped subtour point ($\delta > 0$), $c : E \to \Q_{\ge 0}$ is a metric with $C = c \cdot x > 0$, and $r := \frac{\delta}{2(2+\delta)}$.

\paragraph{Notation.}
The tree marginals here are those of $x$ itself, not of $\frac{n-1}{n}x$, so the factor $q = (n-1)/n$ of Sections~\ref{sec:prelim} and~\ref{sec:atoms} does not appear. In Sections~\ref{sec:exact-cuts} through~\ref{sec:algorithm}, $q$ is the polygon flow parameter of \Cref{lem:polygon-flow}. We write $w$ for the mass of a bundle and $w(T)$ for the random cover defined next. For a label set $F$, $N_F := |T \cap F|$ and $F_F := \E[(-1)^{N_F}] = \det(I - 2K[F])$, and $[\cdot,\cdot]$ is the transfer-current energy of Section~\ref{sec:prelim-kernels}. The rates $p, s, \theta$ and the letters $P, H, L$ are reset at the start of each regime.

\subsection{Exact-cut hierarchy, split-root tree law, and signed adjustments}
\label{sec:hierarchy-rules}

An \emph{exact cut} of $x$ is a proper nonempty set $S \subset V$ with $x(\delta(S)) = 2$. Every non-exact cut has value at least $2 + \delta$. If we construct a random connected spanning multigraph $T$ of expected cost $C$ together with a random nonnegative vector $w(T) \in \R_{\ge 0}^E$ satisfying $w(T)(\delta(S)) \ge 2$ for every exact cut $S$ that is odd in $T$ ($|T \cap \delta(S)|$ odd), then the convex combination
\begin{equation}
\label{eq:join-combo}
y(T) \;:=\; \left(\frac{1}{2} - r\right) x + r\, w(T)
\end{equation}
satisfies $y(T)(\delta(S)) \ge 1$ on every $O(T)$-odd cut $S$: if $S$ is non-exact, then $y(T)(\delta(S)) \ge (\frac{1}{2} - r)(2 + \delta) = 1$; if $S$ is exact and odd in $T$, then $y(T)(\delta(S)) \ge (\frac{1}{2} - r)\cdot 2 + r \cdot 2 = 1$. By the Edmonds--Johnson theorem~\cite{EdmondsJohnson1973}, an expected saving $\E[c \cdot w(T)] \le (1 - g) C$ yields expected tour cost at most $(\frac{3}{2} - r g) C$ before finite-precision approximation.

\paragraph{Critical sets and cactus structure.}
Choose a root vertex $o \in V$ minimizing the incident $x$-cost $\sum_{e \in \delta(o)} c_e x_e$ (breaking ties deterministically), set $R := V \setminus \{o\}$, and identify each exact cut with its shore contained in $R$. Since $x$ is rational, scaling capacities to integers preserves all minimum cuts, so the standard minimum-cut cactus structure applies~\cite{DinitsKarzanovLomonosov1976,KleinTaziki2025}. Call an exact shore $S \subseteq R$ \emph{critical} if no exact shore crosses $S$ (in particular, $R$ and all singletons $\{v\} \subset R$ are critical). The family of critical sets is laminar and forms a rooted tree hierarchy with root $R$ and leaves $\{v\}$ ($v \in R$).

At any nonsingleton critical set $S$, contract each maximal proper critical subset of $S$ (its \emph{children}) to a single vertex and contract the exterior $V \setminus S$ to a single exterior vertex. By the cactus representation of minimum cuts, the resulting quotient graph is one of two types:
\begin{itemize}[leftmargin=2em]
    \item \emph{Polygon node:} the children $u_1, \dots, u_m$ ($m \ge 2$) of $S$ arise from a crossing component of minimum cuts (a cycle in the cactus) or from the degenerate case $m = 2$, which we treat uniformly as a polygon whose quotient is a unit triangle. Ordered along the cycle with the exterior vertex removed, the children form a path $u_1 - u_2 - \dots - u_m$ in which every consecutive pair $(u_i, u_{i+1})$ is joined by a \emph{link} of mass $1$, and the exterior attaches to $u_1$ and $u_m$ through two disjoint \emph{exterior groups} $A$ and $B$ of mass $1$ each. (Subtracting adjacent cut values forces every adjacent interaction to equal $1$, exhausting the degrees of all $m$ children.) Every exact shore strictly inside $S$ that is not contained in a single child is a contiguous interval $\{u_a, \dots, u_b\}$.
    \item \emph{Degree node:} $S$ has $m \ge 3$ children and contains no proper minimum cuts other than the children themselves (and their complements in $S$). Partition the horizontal edges of $S$ (edges with endpoints in two distinct children) into \emph{bundles} according to the unordered pair of children they join. Every bundle $e = uv$ has merged mass $w = x_e \le 1 - \delta/2 < 1$ (since $x(\delta(\{u, v\})) = 4 - 2w \ge 2 + \delta$), and every child's upward mass $U_u := x(\delta(u) \cap \delta(S))$ to the exterior satisfies $U_u \le 1 - \delta/2 < 1$ (since $x(\delta(S \setminus u)) = 4 - 2U_u \ge 2 + \delta$).
\end{itemize}
Every nonroot edge $e \in E(R)$ is horizontal in a unique nonsingleton critical set (the least common ancestor of its endpoints), and every exact shore in $R$ is either a critical set or a proper contiguous interval of a polygon node.

\paragraph{Split-root product-weight tree law.}
We sample a random spanning multigraph $T$ of expected cost $C$ by taking a spanning tree $T_R$ on $R$ with marginals $x|_{E(R)}$ together with two independent root attachments, each selecting a single edge of $\delta(o)$ with probability $x_e / 2$ (keeping parallel labels distinct). Because $x(E(S)) = |S| - 1$ on every critical set $S$ and $x(E(W)) \le |W| - 1$ for all $W \subseteq R$, every spanning tree on $R$ in any decomposition of $x|_{E(R)}$ restricts to a spanning tree on each critical set $S$. Therefore the horizontal blocks of distinct nonsingleton critical sets can be sampled independently:
\begin{itemize}[leftmargin=2em]
    \item At each polygon node, sample one label independently from each unit link, proportional to mass.
    \item At each degree node with $m \ge 3$ children, every proper subset $W$ of at least two children satisfies $x_H(E(W)) \le |W| - 1 - \delta/2 < |W| - 1$ (where $x_H$ denotes the horizontal bundle vector of total mass $m - 1$), so $x_H$ lies in the relative interior of the spanning-tree polytope on the $m$ children. Sample a spanning tree on the children from the unique maximum-entropy (positive product-weight) law with marginals $x_H$; conditional on selecting a bundle $e$, choose one parallel label inside $e$ independently and proportionally to its mass.
\end{itemize}
Splitting any label into parallel sub-labels of summing mass preserves this distribution identically. Because each horizontal block is either a spanning-tree determinantal process or a product of rank-one link blocks, and the two root attachments are independent rank-one blocks, the entire law of $T$ is an independent product of projection determinantal processes with block-diagonal projection kernel $K$, obeying all properties of Section~\ref{sec:prelim-kernels} and \Cref{lem:prefix-capacity}.

\paragraph{Signed parity adjustments and centering.}
To construct $w(T)$, we start from $x$, subtract nonnegative \emph{raw reductions} $\rho_e(T) \in [0, x_e]$ (setting $\rho_e \equiv 0$ on all root edges $e \in \delta(o)$), and add nonnegative \emph{payments} on horizontal blocks. Write $s(T) := \text{payments}(T) - \rho(T)$ for the signed adjustment. We enforce two pointwise rules on raw reductions:
\begin{enumerate}[label=(R\arabic*), leftmargin=2.4em]
    \item Every horizontal reduction at a degree node on a bundle $e = uv$ vanishes unless both children $u$ and $v$ have even boundary count in $T$ (i.e., $N_{\delta(u)}$ and $N_{\delta(v)}$ are even).
    \item A polygon node reduces all of its horizontal links simultaneously by the same fraction of their masses, and only when both of its exterior counts equal $1$ ($N_A = N_B = 1$).
\end{enumerate}
Under (R1)--(R2), we repair every odd exact cut locally from the bottom up:
\begin{itemize}[leftmargin=2em]
    \item \emph{Degree repair:} At a degree node $S$, when a child $u$ is odd ($N_{\delta(u)}$ odd), its own horizontal reductions vanish by (R1), so $u$ needs a payment equal to its total upward reduction $\rho(\delta(u) \cap \delta(S))$. Suppose that for every subset $W$ of children of $S$, the sum of expected upward demands $\sum_{u \in W} \E[\rho(\delta(u) \cap \delta(S))\ind_{N_{\delta(u)}\text{ odd}}]$ is at most the capacity of the horizontal bundles incident to $W$ (each bundle counted once in the neighborhood of $W$). By fractional Hall's theorem (max-flow/min-cut on the bipartite incidence graph of children and bundles), we can allocate each child $u$'s expected demand across its incident bundles within their capacities. Pointwise, whenever $u$ is odd, we pay its actual upward reduction $\rho(\delta(u) \cap \delta(S))$ across its incident bundles in those fixed allocation proportions, distributing proportionally to mass within each bundle. (Zero expected demand requires zero payment almost surely.)
    \item \emph{Polygon repair:} At a polygon node $S$ with exterior groups $A, B$, add to every horizontal link edge $e$ of $S$ the nonnegative payment $x_e I_S(T)$, where
    \begin{equation}
    \label{eq:polygon-payment}
    I_S(T) \;:=\; \max\bigl\{\rho(A)\ind_{N_A \text{ even}},\; \rho(B)\ind_{N_B \text{ even}}\bigr\}.
    \end{equation}
    Let $S' = \{u_a, \dots, u_b\}$ be any proper contiguous interval of $S$. If $S'$ is strictly interior ($1 < a \le b < m$), its boundary consists of two tree links of $S$, so $N_{\delta(S')} = 2$ is always even. If $S'$ is a proper prefix ($a = 1, b < m$) and $N_{\delta(S')}$ is odd, then since $S'$ crosses one link of $S$ (count $1$), $N_A$ must be even; hence by (R2) the link's own reduction vanishes, and the payment $I_S(T) \ge \rho(A)$ on that link covers the upward reduction on $A$. Symmetrically, an odd proper suffix is covered by $I_S(T) \ge \rho(B)$. The whole polygon $S$ is either $R$ (which has $N_{\delta(R)} = 2$, always even) or a child repaired by its parent.
\end{itemize}
Because every later repair looks only at raw reductions (never at payments added at ancestors), the payments are nonnegative and $s(\delta(S')) \ge 0$ holds pointwise for every odd exact cut $S'$.

Finally, we convert expected savings on $s$ into an expected saving on $w(T)$ in one of two ways:
\begin{lemma}[Uniform and centered join saving]
\label{lem:centering}
Suppose $s(T)$ satisfies $x + s(T) \ge 0$ and $s(T)(\delta(S')) \ge 0$ pointwise on every odd exact cut $S'$.
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item If $\E[s_e] \le -g_0 x_e$ for every nonroot horizontal label $e \in E(R)$ (with $g_0 > 0$), then setting $w(T) := x + s(T)$ gives $w(T) \ge 0$, covers every odd exact cut to at least $2$, and satisfies $\E[c \cdot w(T)] \le \bigl(1 - g_0(1 - 2/n)\bigr) C$.
    \item If instead $\E[s_e] \le 0$ for every label $e$ and $-\E[s(\delta(S'))] \ge b > 0$ for every nonroot exact shore $S' \subsetneq R$ (including all singletons and proper polygon intervals), then setting
    \begin{equation}
    \label{eq:centering}
    w(T) \;:=\; \frac{x + s(T) - \E[s]}{1 + b/2}
    \end{equation}
    gives $w(T) \ge 0$, covers every odd exact cut to at least $2$, and satisfies $\E[c \cdot w(T)] = \frac{1}{1 + b/2} C = \bigl(1 - \frac{b}{2 + b}\bigr) C$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), because $o$ minimizes incident $x$-cost, $\sum_{e \in \delta(o)} c_e x_e \le \frac{1}{n}\sum_{v \in V} \sum_{e \in \delta(v)} c_e x_e = \frac{2}{n} C$, so the nonroot edges carry cost at least $(1 - 2/n) C$. For~(ii), nonnegativity follows from $x + s(T) \ge 0$ and $-\E[s] \ge 0$; for every odd exact cut $S'$ (necessarily $S' \subsetneq R$ since $N_{\delta(R)} = 2$ is even), $x(\delta(S')) = 2$, $s(T)(\delta(S')) \ge 0$, and $-\E[s(\delta(S'))] \ge b$, so $w(T)(\delta(S')) \ge \frac{2 + b}{1 + b/2} = 2$. Taking expectations in~\eqref{eq:centering} cancels $s(T) - \E[s]$ and gives $\E[c \cdot w(T)] = \frac{C}{1 + b/2}$.
\end{proof}

When bounding $\E[I_S(T)]$ through any pointwise upper bound $\tilde{I}_S(T) \ge I_S(T)$ (for instance, splitting the maximum in~\eqref{eq:polygon-payment} subadditively across groups of terms), one may replace $I_S$ by $\tilde{I}_S$ in $s(T)$ itself; the enlarged payments still satisfy $\tilde{s}(\delta(S')) \ge 0$ pointwise and may be centered directly in~\eqref{eq:centering}.

\subsection{Polygon flow selection and the polygon-only hierarchy}
\label{sec:polygon-flow}

We next construct the common polygon reduction event and bound its inherited parity charges.

\begin{lemma}[Polygon flow selection]
\label{lem:polygon-flow}
Let $S$ be a polygon node with exterior unit groups $A$ and $B$, and let $q \in (0, 0.21]$. Define
\begin{equation}
\label{eq:p0-flow}
P_0(q) \;:=\; (1 - q)\,\frac{27}{4}\, q^2 e^{-2}.
\end{equation}
There exists an event $\mathcal{E}_S$ (using auxiliary randomization independent of all other blocks, conditional on $T$) with $\Prb(\mathcal{E}_S) = P_0(q)$ such that on $\mathcal{E}_S$:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item $N_A = 1$ and $N_B = 1$ pointwise;
    \item for every label $i \in A$, $\Prb(i \in T \mid \mathcal{E}_S) \le \frac{x_i}{1 - q}$, and symmetrically for every $j \in B$. Consequently, the conditional label distribution on $A$ (and on $B$) lies within total variation distance $q$ of the unit mass vector $x|_A$ (respectively $x|_B$).
\end{enumerate}
\end{lemma}

\begin{proof}
Set $v := P_0(q) / (1 - q) = \frac{27}{4} q^2 e^{-2}$. Form a bipartite flow network with source $s_0$, left vertices $i \in A$, right vertices $j \in B$, and sink $t_0$: give each outer arc $(s_0, i)$ capacity $v x_i$, each outer arc $(j, t_0)$ capacity $v x_j$, and each middle arc $(i, j)$ capacity $p_{ij} := \Prb(T \cap A = \{i\} \text{ and } T \cap B = \{j\})$.

We verify that every $s_0$--$t_0$ cut has capacity at least $P_0(q)$. Let $U \subseteq A$ be the source-side left labels and $W \subseteq B$ be the sink-side right labels, and set $\alpha := x(U) + x(W) - 1$. The outer arcs crossing the cut have total capacity $v(x(A \setminus U) + x(B \setminus W)) = v(1 - \alpha)$. If $\alpha \le q$, then $v(1 - \alpha) \ge v(1 - q) = P_0(q)$ already suffices.

Assume therefore that $\alpha > q$, and write $z := \alpha - q > 0$. The middle arcs crossing the cut sum to $\Prb(T \cap A \subseteq U,\; T \cap B \subseteq W,\; N_A = 1,\; N_B = 1)$. Let $X_0 := |T \cap ((A \setminus U) \cup (B \setminus W))|$ count the deleted exterior labels, whose total mass is $1 - \alpha$. By the union bound, $\Prb(X_0 = 0) \ge 1 - (1 - \alpha) = \alpha$. Conditional on $X_0 = 0$, negative correlation under deletion and fixed total tree size imply that the conditional means $\mu_U := \E[|T \cap U| \mid X_0 = 0]$ and $\mu_W := \E[|T \cap W| \mid X_0 = 0]$ increase from $x(U)$ and $x(W)$ by at most $1 - \alpha$ in total; hence each lies in $[\alpha, 2 - \alpha]$ (since $x(U) = \alpha + (1 - x(W)) \ge \alpha$ and $\mu_U \le x(U) + (1 - \alpha) \le 2 - \alpha$), and their sum satisfies $\mu_U + \mu_W \in [1 + \alpha, 2]$. Thus every single-coordinate deviation from $1$ is at most $1 - \alpha$, and the two-coordinate deviation from $2$ is also at most $1 - \alpha$. Applying \Cref{lem:prefix-capacity} and~\eqref{eq:simple-capacity} with $j = 2$ and $b_1 = b_2 = \alpha$ gives
\[
\Prb(N_U = N_W = 1 \mid X_0 = 0) \;\ge\; e^{-2} \alpha^2,
\]
and multiplying by $\Prb(X_0 = 0) \ge \alpha$ yields middle-cut capacity at least $e^{-2} \alpha^3$. Since
\[
\alpha^3 - \frac{27}{4} q^2 (\alpha - q) \;=\; (z + q)^3 - \frac{27}{4} q^2 z \;=\; \left(z - \frac{q}{2}\right)^2 (z + 4q) \;\ge\; 0,
\]
we have $e^{-2} \alpha^3 \ge v(\alpha - q)$, and adding the outer capacity $v(1 - \alpha)$ yields total cut capacity at least $v(1 - q) = P_0(q)$.

By the max-flow min-cut theorem, there exists a flow $f_{ij} \in [0, p_{ij}]$ of value $P_0(q)$ satisfying $\sum_j f_{ij} \le v x_i$ and $\sum_i f_{ij} \le v x_j$. Define $\mathcal{E}_S$ by accepting the outcome $(T \cap A = \{i\}, T \cap B = \{j\})$ independently with probability $f_{ij} / p_{ij}$. Then $\Prb(\mathcal{E}_S) = P_0(q)$ and $\mu_i := \Prb(i \in T \mid \mathcal{E}_S) = \frac{\sum_j f_{ij}}{P_0(q)} \le \frac{v x_i}{P_0(q)} = \frac{x_i}{1 - q}$. Because $(1 - q)\mu_i \le x_i$ for every $i \in A$, we have $(x_i - \mu_i)_+ \le x_i - (1 - q)\mu_i$ pointwise, and therefore
\[
\frac{1}{2}\sum_{i \in A} |\mu_i - x_i| \;=\; \sum_{i \in A} (x_i - \mu_i)_+ \;\le\; \sum_{i \in A} \bigl(x_i - (1 - q)\mu_i\bigr) \;=\; 1 - (1 - q) \;=\; q.
\]
The same bound holds on $B$, proving~(ii).
\end{proof}

\begin{lemma}[Inherited parity bounds below a polygon owner]
\label{lem:polygon-inherited}
Let $q \in (0, 0.21]$ and suppose a polygon ancestor $S$ uses an event $\mathcal{E}_S$ satisfying \Cref{lem:polygon-flow}(i)--(ii).
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item Any sum of independent Bernoulli variables with mean in $[1 - q, 1 + q]$ is even with probability at most
    \begin{equation}
    \label{eq:Bq}
    B(q) \;:=\; \frac{1 + \max\bigl(e^{-2(1-q)},\; q^2\bigr)}{2}.
    \end{equation}
    This bounds the conditional probability (given $\mathcal{E}_S$) that a side of any strict descendant polygon is even, and also bounds the conditional probability that a strict descendant degree child is odd.
    \item Let $S'$ be a polygon child of a polygon parent $S$. If $S'$ is an interior child of $S$, the horizontal contribution of $S$ to $\E[I_{S'}]$ is at most $\frac{1}{2}$ times the rate of $S$. If $S'$ is an end child of $S$ whose larger horizontal side mass is $a \in [1/2, 1]$, then the horizontal contribution of $S$ to $\E[I_{S'}]$ is at most $H_q(a)$ times the rate of $S$, where
    \begin{equation}
    \label{eq:Hqa}
    H_q(a) \;:=\; a\bigl(2a(1 - a) + q(2a - 1)\bigr).
    \end{equation}
    \item For any strict polygon descendant $S'$ having a side with horizontal mass $h \in [0, 1]$ inside its own polygon parent, conditional on any higher polygon ancestor event $\mathcal{E}_S$ (at total variation $q$), the probability that this side is even is at most
    \begin{equation}
    \label{eq:side-specific}
    \begin{cases}
    \frac{1}{2}\bigl(1 + (2h - 1)(1 - 2h + 2q)_+\bigr) & \text{if } h \ge 1/2,\\[4pt]
    \frac{1}{2}\bigl(1 + (1 - 2h)\max\bigl(e^{-2(1 - h - q)},\; (q - h)_+^2\bigr)\bigr) & \text{if } h \le 1/2.
    \end{cases}
    \end{equation}
    Conditional on any higher degree ancestor event, the independent horizontal draw alone bounds either parity of that side by $\max(h, 1 - h)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), let $Y = \sum_i Y_i$ be a sum of independent Bernoullis with parameters $p_i \in [0, 1]$ and mean $\mu = \sum_i p_i \in [1 - q, 1 + q]$, so $\Prb(Y \text{ even}) = \frac{1}{2}(1 + \prod_i (1 - 2p_i))$. If no $p_i$ exceeds $1/2$, then $\prod_i (1 - 2p_i) \le e^{-2\mu} \le e^{-2(1-q)}$. If exactly one $p_i > 1/2$, the product is nonpositive. Because $\mu \le 1 + q < 3/2$, at most two parameters can exceed $1/2$; if $p_1, p_2 > 1/2$, then AM--GM gives $(2p_1 - 1)(2p_2 - 1) \le (p_1 + p_2 - 1)^2 \le (\mu - 1)^2 \le q^2$, proving~\eqref{eq:Bq}.

Now check that both descendant tests yield a Bernoulli sum of mean $1 \pm q$ conditional on $\mathcal{E}_S$. A strict descendant $S'$ lies entirely inside a single child of $S$, so its exterior edges intersecting $\delta(S)$ use at most one of the two exterior groups $A, B$ of $S$ (say $A$). Conditioning on $\mathcal{E}_S$ fixes the distribution of the single selected label in $A$ within total variation $q$ of $x|_A$, while all edges inside $S$ remain completely independent of $\mathcal{E}_S$. Hence for any side of a descendant polygon $S'$, its count conditional on $\mathcal{E}_S$ is the sum of an independent Bernoulli (whether the chosen label of $A$ falls in that side, with mean shifting by at most $q$) plus an independent internal Bernoulli sum (from the unaffected blocks inside $S$), giving total mean $1 \pm q$. Similarly, for a descendant degree child $u$ contained in a child $c$ of $S$, stripping one compulsory tree count inside $c$ leaves a Bernoulli sum of mean $1 \pm q$, and testing $N_{\delta(u)}$ odd is equivalent to testing this stripped sum even.

For~(ii), let $A'$ and $B'$ be the two exterior sides of an interior polygon child $S'$ of $S$. Its two incident parent links each have mass $1$ and split independently across $(A', B')$ with side-$A'$ probabilities $p_1, p_2$ satisfying $p_1 + p_2 = 1$ (since $x(A') = 1$). When $S$ fires (rate $P$), both links are reduced by $P$ times their masses, giving total horizontal reduction $P$ on each of $A'$ and $B'$. Because $N_{A'} + N_{B'} = 2$, either $N_{A'} = N_{B'} = 1$ (both sides odd, contribution $0$) or $N_{A'} \in \{0, 2\}$ (both sides even, contribution $P$). The latter occurs with probability $p_1 p_2 + (1 - p_1)(1 - p_2) = 2 p_1(1 - p_1) \le 1/2$, so the horizontal contribution of $S$ to $\E[I_{S'}]$ is at most $P/2$.

At an end polygon child $S'$ of $S$, one exterior group of $S'$ consists of a single incident link of $S$ plus part of the exterior group $A$ of $S$. Let $a \in [1/2, 1]$ be the larger horizontal side mass of the incident link on the two sides of $S'$ (so the link puts mass $a$ on side $1$ and $1 - a$ on side $2$, while the exterior group $A$ of $S$ puts mass $1 - a$ on side $1$ and $a$ on side $2$). On $\mathcal{E}_S$, the link picks side $1$ with probability $a$ (independently of $\mathcal{E}_S$), and the single exterior label of $A$ hits side $1$ with probability $r_1 \in [1 - a - q, 1 - a + q]$ (and side $2$ with probability $1 - r_1$). The horizontal reductions are $aP$ on side $1$ and $(1 - a)P$ on side $2$. Both sides have the same parity because $N_1 + N_2 = 2$; they are both even precisely when both choices hit side $1$ or both hit side $2$, an event of probability $a r_1 + (1 - a)(1 - r_1) = 1 - a + (2a - 1)r_1 \le 1 - a + (2a - 1)(1 - a + q) = 2a(1 - a) + q(2a - 1)$. Since the maximum of the two horizontal reductions is $\max(a, 1 - a)P = aP$, the expected horizontal contribution is at most $a[2a(1 - a) + q(2a - 1)] P = H_q(a) P$.

For~(iii), conditional on a higher polygon event $\mathcal{E}_S$, a side with horizontal mass $h$ in its own polygon parent has count $H + Y$, where $H \sim \mathrm{Bernoulli}(h)$ is independent of $Y$ and $Y$ is a Bernoulli sum of mean $\mu \in [1 - h - q, 1 - h + q]$. Hence $\Prb(H + Y \text{ even}) = \frac{1}{2}(1 + (1 - 2h)\E[(-1)^Y])$. If $h \ge 1/2$, then $1 - 2h \le 0$, so we need a lower bound on $\E[(-1)^Y]$: using $\E[(-1)^Y] \ge 1 - 2\E[Y] \ge 1 - 2(1 - h + q) = -(1 - 2h + 2q)$ (and $\E[(-1)^Y] \le 1$, so $-(1-2h)\E[(-1)^Y] \le (2h-1)(1 - 2h + 2q)_+$) gives the first line of~\eqref{eq:side-specific}. If $h \le 1/2$, then $1 - 2h \ge 0$, so we upper-bound $\E[(-1)^Y]$ exactly as in~(i): if no parameter of $Y$ exceeds $1/2$, $\E[(-1)^Y] \le e^{-2(1 - h - q)}$; if two exceed $1/2$, their sum is at most $\mu \le 1 - h + q$, so AM--GM gives $(\mu - 1)_+^2 \le (q - h)_+^2$, yielding the second line of~\eqref{eq:side-specific}. Finally, conditional on any higher degree event, $H \sim \mathrm{Bernoulli}(h)$ is still independent of $Y$, so $\Prb(H + Y \text{ even}) \le \max(h, 1 - h)$.
\end{proof}

These two lemmas already settle the polygon-only case, \Cref{thm:exact-cuts}(iii), apart from the deterministic implementation in Section~\ref{sec:algorithm}.

\begin{proposition}[Polygon-only exact-cut hierarchy]
\label{prop:polygon-only}
Suppose that with a minimum incident-$x$-cost root $o$, every nonsingleton critical set of $x$ is a polygon node. Using $q = 0.21$ and uniform polygon reduction rate $P = 0.0317$, every nonroot horizontal label achieves an expected saving of at least $g_0 x_e$ with $g_0 = 0.00218$.
\end{proposition}

\begin{proof}
By \Cref{lem:polygon-flow}, $P_0(0.21) > 0.0317 = P$ (certified in \texttt{verifiers/verify\_exact\_cuts.py}). The root polygon $R$ has no ancestors, so its payment is $0$ and it saves $P > 0.00218$ per unit. An interior polygon child of a polygon parent has zero inherited exterior reductions and horizontal payment at most $P/2$ by \Cref{lem:polygon-inherited}(ii), saving $P/2 > 0.00218$ per unit. At an end polygon child with larger horizontal side mass $a \in [1/2, 1]$, the inherited exterior masses on its two sides are $1 - a$ (on the side with horizontal mass $a$) and $a$ (on the side with horizontal mass $1 - a$). Splitting the maximum in~\eqref{eq:polygon-payment} subadditively into the parent's horizontal portion plus each individual inherited label, \Cref{lem:polygon-inherited}(ii)--(iii) bounds the total payment per unit by $P$ times
\[
H_q(a) + \frac{1}{2} + \frac{2a - 1}{2}\Bigl[(1 - a)(1 - 2a + 2q)_+ + a\max\bigl(e^{-2(a - q)},\; (a + q - 1)_+^2\bigr)\Bigr].
\]
In \texttt{verifiers/verify\_exact\_cuts.py}, partitioning $[1/2, 1]$ into $10{,}000$ closed intervals of width $1/20000$ and using monotonicity of each factor (including that $a(1 - a)$ is decreasing on $[1/2, 1]$) certifies that this multiplier is strictly below $0.931$ on all of $[1/2, 1]$. Thus every horizontal unit saves at least $(1 - 0.931) \cdot 0.0317 > 0.00218$.
\end{proof}

\subsection{The \texorpdfstring{$0.011$}{0.011} even-even matching lemma at a degree node}
\label{sec:matching-011}

Polygons reduce all their links together, but at a degree node the reductions are made bundle by bundle, and a bundle of mass near $1/2$ may have almost no even-even probability. We show that such bundles never share an endpoint. The proof compares transfer currents on three terminals, following~\cite[Lemma~4.15]{Song2026}.

\begin{lemma}[Three-terminal electrical comparison]
\label{lem:three-terminal}
In a product-weight spanning-tree distribution on a connected multigraph, let $e = uv$ and $f = uw$ be two distinct merged bundles incident to a common vertex $u$, with marginals $x_e, x_f \in (0, 1)$. Then
\begin{equation}
\label{eq:remote-energy}
\min\!\left(\frac{[e, \delta(w) \setminus f]}{x_e},\; \frac{[f, \delta(v) \setminus e]}{x_f}\right)
\;\le\; \max_{z \in [0, 1]} \Bigl(\frac{z}{1 + z} - \min(x_e, x_f)\, z^2\Bigr)
\;\le\; \frac{1}{9} + \frac{4}{81 \min(x_e, x_f)}.
\end{equation}
\end{lemma}

\begin{proof}
Work purely in the weighted horizontal tree block (other independent blocks have zero transfer-current entry with $e$ and $f$), merging parallel labels within each bundle since row energies to other bundles are preserved. Eliminate all vertices other than $\{u, v, w\}$ by Schur complement of the weighted Laplacian, yielding an effective triangle on $\{u, v, w\}$ with nonnegative conductances $A'$ on $uv$, $B'$ on $uw$, and $C'$ on $vw$. Put $\Delta := A'B' + B'C' + C'A' > 0$ and $z := C' / \sqrt{(A' + C')(B' + C')} \in [0, 1]$.

Inject $1$ unit of current at $v$ and extract $1$ unit at $u$. The resulting voltages at $(u, v, w)$ are $(0, (B' + C')/\Delta, C'/\Delta)$ (check KCL at $w$: $C'(V_w - V_v) + B' V_w = 0$, and total current leaving $v$ is $A' V_v + C'(V_v - V_w) = 1$). Every eliminated vertex $q \notin \{u, v, w\}$ has voltage $V_q$ equal to a convex combination of $(V_u, V_v, V_w)$ via harmonic extension (hitting probabilities of the conductance-weighted random walk starting at $q$ before hitting $\{u, v, w\}$). By convexity of the quadratic function $t \mapsto (t - V_w)^2$, summing over all edges $wq$ incident to $w$ gives
\[
\sum_{q \ne w} c_{wq} (V_q - V_w)^2 \;\le\; \sum_{q \ne w} c_{wq} \Bigl(\Prb_q(\text{hit } u)(V_u - V_w)^2 + \Prb_q(\text{hit } v)(V_v - V_w)^2\Bigr) \;=\; B' V_w^2 + C'(V_v - V_w)^2,
\]
because the summed conductances weighted by hitting probabilities are precisely the Schur triangle conductances $B'$ and $C'$.

By the transfer-current formula~\cite{BurtonPemantle1993}, $K_{ej}^2 = c_e c_j (V_a - V_b)^2$ for any edge $j = ab$, where $c_e$ is the conductance of $e$. Note that $x_e = c_e R_{\mathrm{eff}}(uv) = c_e (B' + C')/\Delta$, and similarly $x_f = c_f (A' + C')/\Delta$. Subtracting the energy on $f$ itself ($c_f V_w^2 = x_f \frac{\Delta}{A' + C'} \frac{(C')^2}{\Delta^2}$) from the incident energy at $w$ and multiplying by $c_e$ yields
\[
[e, \delta(w) \setminus f] \;\le\; c_e\bigl(B' V_w^2 + C'(V_v - V_w)^2 - c_f V_w^2\bigr).
\]
Simplifying using $B' V_w^2 + C'(V_v - V_w)^2 = \frac{B' C'(B' + C')}{\Delta^2}$ and $c_e = x_e \frac{\Delta}{B' + C'}$ gives
\[
\frac{[e, \delta(w) \setminus f]}{x_e} \;\le\; \frac{B' C'}{\Delta} - x_f \frac{(C')^2}{(A' + C')(B' + C')} \;=\; \frac{B' C'}{\Delta} - x_f z^2.
\]
Exchanging $(v, e, A') \leftrightarrow (w, f, B')$ gives the symmetric bound $\frac{[f, \delta(v) \setminus e]}{x_f} \le \frac{A' C'}{\Delta} - x_e z^2$. Let $m' := \min(A', B')$; then $\Delta = (A' + C')(B' + C') - (C')^2$, while
\[
\frac{m' C'}{\Delta} \;=\; \frac{m' C'}{m' C' + \max(A', B')(m' + C')} \;\le\; \frac{C'}{C' + \sqrt{(A' + C')(B' + C')}} \;=\; \frac{z}{1 + z},
\]
because, with $M' := \max(A', B')$ and $m' > 0$, we have $\frac{M' + C'}{m' + C'} \le \frac{M'}{m'}$ and hence $\sqrt{(A' + C')(B' + C')} \le \frac{M'}{m'}(m' + C')$. (For $m' = 0$ the left side is $0$.) Taking the direction attaining $m'$ proves the first inequality in~\eqref{eq:remote-energy}. For the second, concavity of $z \mapsto \frac{z}{1 + z}$ on $[0, 1]$ gives the tangent bound at $z = 1/2$: $\frac{z}{1 + z} \le \frac{1}{3} + \frac{4}{9}(z - \frac{1}{2}) = \frac{1}{9} + \frac{4}{9}z$. Maximizing the concave quadratic $\frac{1}{9} + \frac{4}{9}z - \alpha z^2$ over $z \in \R$ yields $\frac{1}{9} + \frac{4}{81 \alpha}$.
\end{proof}

The matching lemma follows. It uses only the tree law at the degree node and no near-cut hierarchy.

\begin{proposition}[The $0.011$ even-even matching lemma]
\label{prop:matching-011}
At any degree node of the exact-cut hierarchy (with arbitrary positive real bundle masses summing to $m - 1$ and independent upward blocks), the merged horizontal bundles $e = uv$ with $\PEE(e) < 0.011$ form a matching. Deleting all such bundles leaves at least $1.47$ boundary units and strictly more than $0.93$ horizontal units at every child; in particular, the weighted sum of even-even probabilities over horizontal bundles incident to any child exceeds $0.93 \times 0.011$.
\end{proposition}

\begin{proof}
Fix a merged horizontal bundle $e = uv$ of mass $w \in (0, 1)$ with $\PEE(e) < 0.011$, and write $D := (\delta(u) \cup \delta(v)) \setminus e$. Each star $\delta(u), \delta(v)$ has mean $2$ and a compulsory unit mode (from the spanning-tree block on the children), so $F_{\delta(u)}, F_{\delta(v)} \ge -e^{-2} > -0.136$. By~\eqref{eq:pee-identity},
\[
-F_D \;=\; 1 + F_{\delta(u)} + F_{\delta(v)} - 4\,\PEE(e) \;>\; 1 - 2(0.136) - 4(0.011) \;>\; e^{-0.4}
\]
(verified rationally via $E(0.4)$). Let $m := \sum_i \min(\lambda_i, 1 - \lambda_i)$ be the sum of distances of the eigenvalues of $K[D]$ to their nearest integers. Because $|1 - 2\lambda| \le e^{-2\min(\lambda, 1 - \lambda)}$, we have $-F_D \le e^{-2m}$, forcing $m < 0.2$. Since $F_D < 0$, the sum of the nearest integers to the eigenvalues of $K[D]$ must be odd; since $\tr(K[D]) = 4 - 2w \in (2, 4)$ and $m < 0.2$, that integer sum must equal $3$. Thus $K[D]$ has three leading eigenvalues near $1$ with total deficit $p := \sum_{i=1}^3 (1 - \lambda_i) \ge 0$, and tail eigenvalues summing to $t := \sum_{i \ge 4} \lambda_i \ge 0$, satisfying
\[
m \;=\; p + t \;<\; 0.2, \qquad 4 - 2w \;=\; 3 - p + t \;\implies\; 2w \;=\; 1 + p - t, \qquad 0.4 \;<\; w \;<\; 0.6.
\]

Set $L_u := [e, \delta(u) \setminus e]$, $L_v := [e, \delta(v) \setminus e]$, and $L := L_u + L_v = [e, D]$. We claim that
\begin{equation}
\label{eq:L-pt-bound}
L \;\le\; (1 - w) p + w t.
\end{equation}
Indeed, let $v_1, \dots, v_r$ be an orthonormal eigenbasis of $K[D]$ with eigenvalues $\lambda_1, \dots, \lambda_r \in [0, 1]$. For every $i$ with $0 < \lambda_i < 1$, the vectors $u_i := K[D^c, D] v_i / \sqrt{\lambda_i(1 - \lambda_i)}$ are orthonormal in $\R^{D^c}$ (because $K[D, D^c] K[D^c, D] = K[D] - K[D]^2$) and satisfy $K[D^c] u_i = (1 - \lambda_i) u_i$. Expanding coordinate $e \in D^c$ in an orthonormal eigenbasis of $K[D^c]$ extending $\{u_i\}$ gives
\[
L \;=\; \sum_{0 < \lambda_i < 1} \lambda_i(1 - \lambda_i)\, u_i(e)^2.
\]
On the three leading modes ($i \le 3$), $1 - \lambda_i \le p$, so $\lambda_i(1 - \lambda_i) u_i(e)^2 \le p \cdot \lambda_i u_i(e)^2 = p\, u_i(e)^2 (1 - (1 - \lambda_i))$; summing over all $i$ against the diagonal entries of $I - K[D^c]$ and $K[D^c]$ at coordinate $e$ (which are $1 - w$ and $w$, respectively) gives
\[
L \;\le\; p \sum_{i \le 3} (1 - (1 - \lambda_i)) u_i(e)^2 + t \sum_{i \ge 4} (1 - \lambda_i) u_i(e)^2
\;\le\; p (1 - K_{ee}) + t K_{ee} \;=\; (1 - w) p + w t,
\]
proving~\eqref{eq:L-pt-bound}.

Next, let $r_u$ be the second largest eigenvalue of $K[\delta(u)]$ (after its compulsory unit eigenvalue). Consider the discrete spectral probability measure of $K[\delta(u)]$ at the coordinate $e$, which has mean $K_{ee} = w$ and variance $\sum_{j \in \delta(u) \setminus e} K_{ej}^2 = L_u$. Letting $h \in [0, 1)$ be the weight of this spectral measure at eigenvalue $1$, the residual distribution has mean $\mu_{\mathrm{res}} = (w - h)/(1 - h)$ and variance decomposition gives $L_u \ge h(1 - w)^2 / (1 - h)$ (since the variance of a two-point law at $1$ with weight $h$ and at $\mu_{\mathrm{res}}$ with weight $1 - h$ is $h(1 - h)(1 - \mu_{\mathrm{res}})^2 = h(1 - w)^2/(1 - h)$). Since the maximum residual eigenvalue $r_u$ is at least $\mu_{\mathrm{res}}$,
\[
r_u \;\ge\; \frac{w - h}{1 - h} \;=\; w - \frac{h(1 - w)}{1 - h} \;\ge\; w - \frac{L_u}{1 - w}.
\]
When $F_{\delta(u)} < 0$, all residual eigenvalues of $K[\delta(u)]$ lie in $[0, 1/2)$ and sum to $1$, so
\[
-F_{\delta(u)} \;=\; (1 - 2r_u) \prod_{i \ge 3} (1 - 2\lambda_i) \;\le\; (1 - 2r_u) e^{-2(1 - r_u)} \;\le\; (1 - 2r_u) e^{-1},
\]
because $r_u < 1/2$ implies $2(1 - r_u) > 1$.

Now separate two cases for the signs of $F_{\delta(u)}$ and $F_{\delta(v)}$:
\begin{itemize}[leftmargin=2em]
    \item If at most one of $F_{\delta(u)}, F_{\delta(v)}$ is negative (say $F_{\delta(u)} < 0$), then using $2w = 1 + p - t$ and~\eqref{eq:L-pt-bound},
    \[
    1 - 2r_u \;\le\; 1 - 2w + \frac{2L}{1 - w} \;=\; t - p + \frac{2L}{1 - w} \;\le\; t - p + 2p + \frac{2 w t}{1 - w} \;=\; m + \frac{2 w t}{1 - w} \;\le\; 3m,
    \]
    where the last inequality uses $t \le m$ and $w/(1-w) \le 1$ when $w \le 1/2$, and uses $t = m - p \le m/2$ (since $p - t = 2w - 1 > 0$) and $w/(1-w) < 0.6/0.4 = 3/2$ when $w > 1/2$.
    \item If both $F_{\delta(u)} < 0$ and $F_{\delta(v)} < 0$, write $K[D] = P - H + J$, where $P$ is the rank-$3$ orthogonal projection onto the leading three eigenspaces of $K[D]$, $H \succeq 0$ has $\tr(H) = p$, and $J \succeq 0$ has $\tr(J) = t$. Restricting an orthonormal $3$-column frame of $P$ to the partition $D = (\delta(u) \setminus e) \sqcup (\delta(v) \setminus e)$ produces two positive semidefinite $3 \times 3$ Gram matrices $G_u, G_v$ summing to $I_3$, which share the same nonzero eigenvalues as the compressions $P_u, P_v$ of $P$ to $\delta(u) \setminus e$ and $\delta(v) \setminus e$. Because $\lambda_2(G_u) + \lambda_2(G_v) = \lambda_2(G_u) + (1 - \lambda_2(G_u)) = 1$, subtracting $H$ lowers the second eigenvalues by at most $\tr(H_u) + \tr(H_v) = p$, adding $J \succeq 0$ cannot lower them, and augmenting by the star coordinate $e$ cannot lower the second eigenvalue by Cauchy interlacing. Thus $r_u + r_v \ge 1 - p$, so $(1 - 2r_u) + (1 - 2r_v) \le 2p \le 2m < 3m$.
\end{itemize}
In every case, using $e^{-1} < 0.368$ and $-F_D \le e^{-2m}$,~\eqref{eq:pee-identity} yields
\[
4\,\PEE(e) \;\ge\; 1 - e^{-2m} - 3(0.368)m.
\]
The right-hand side is concave in $m$, and exact rational evaluation in \texttt{verifiers/verify\_exact\_cuts.py} verifies that it strictly exceeds $4(0.011)$ at both endpoints $m = 0.06$ and $m = 0.20$. Hence $m < 0.06$. It follows that $0.47 < w < 0.53$ and $\Var N_D = \sum_i \lambda_i(1 - \lambda_i) \le m < 0.06$.

Suppose for contradiction that two bundles $e = uv$ and $f = uv'$ incident to $u$ both satisfy $\PEE < 0.011$. Since $D_e = (\delta(u) \setminus e) \cup (\delta(v) \setminus e)$ and $D_f = (\delta(u) \setminus f) \cup (\delta(v') \setminus f)$, every edge $j \ne e$ belongs either to $D_e$, to $D_f^c$, or to $\delta(v') \setminus f$. Therefore
\[
x_e(1 - x_e) \;=\; [e, \{e\}^c] \;\le\; [e, D_e] + [e, D_f^c] + [e, \delta(v') \setminus f] \;\le\; \Var N_{D_e} + \Var N_{D_f} + [e, \delta(v') \setminus f],
\]
using $e \in D_f$ for $[e, D_f^c] \le [D_f, D_f^c] = \Var N_{D_f}$. Applying \Cref{lem:three-terminal} with $\min(x_e, x_f) > 0.47$ and $\max(x_e, x_f) < 0.53$, in at least one of the two directions ($e \to v'$ or $f \to v$) we get
\[
0.47(0.53) \;<\; 0.12 + 0.53\left(\frac{1}{9} + \frac{4}{81 \cdot 0.47}\right) \;<\; 0.47(0.53),
\]
a contradiction (certified in \texttt{verifiers/verify\_exact\_cuts.py}). Thus the bundles with $\PEE(e) < 0.011$ form a matching.

Finally, at any child $u$ incident to a skipped bundle $e$ of mass $w < 0.53$, deleting $e$ leaves at least $2 - 0.53 = 1.47$ boundary units. Conditional on $e \notin T$, the horizontal star of $u$ must still contain at least one edge by connectivity of the child tree, so its conditional mean satisfies $(2 - U_u - w) + L_u/(1 - w) \ge 1$, giving $U_u + w \le 1 + L/(1 - w) < 1 + 0.06(0.53)/0.47$. Hence the remaining horizontal mass at $u$ is $2 - U_u - w > 1 - 0.06(0.53)/0.47 > 0.93$. (Without an incident skipped bundle, the remaining horizontal mass is $2 - U_u > 1$.)
\end{proof}

\begin{remark}[Why projection variance and naive marginal biasing do not suffice here]
\label{rem:why-matching-not-variance}
Two natural alternatives to \Cref{prop:matching-011} fail at degree nodes. First, \Cref{lem:four-edge-variance} alone gives $\sum_{e \in I} V_e \ge \sum_{e \in I} w_e(1 - w_e) + (k - 4)L$, which cannot rule out two or three failures; indeed, $K_6$ minus a perfect matching with uniform weight $1/2$ (rooted at a non-neighbor of $u$) has all nontrivial cuts at least $3$ and four half-mass horizontal bundles meeting $u$ (checked in \texttt{verifiers/verify\_exact\_cuts.py}). Second, while one can raise the marginals of a matching $M$ inside a degree node by extending $M$ to a spanning tree $T_0$ and taking $(1 - \gamma)x_H + \gamma \chi_{T_0}$, doing so can strictly increase metric cost: on the rooted half-integral $K_5$, choosing a star $T_0$ on the four children with distance $2$ on the star and root edges and distance $1$ on the remaining three edges (a valid metric) moves the internal cost from $9/2$ toward $6$ as $\gamma \to 1$. Our proof keeps the exact marginals $x_H$ unchanged, avoiding both cost inflation and boundary drift.
\end{remark}

\subsection{Half-mass bundles, descendant overlap protection, and exact-cut induction}
\label{sec:general-depth}

We now treat an arbitrary gap $\delta > 0$ and arbitrary nesting depth. Two difficulties remain. A bundle can pass the even-even test and still give a poor joint probability on one side of a child, and a reduction made high in the hierarchy can hit many nested exact cuts at once. We handle the first by synchronizing the exceptional bundles at a child and the second by choosing each boundary split to respect the nested cuts below it. Fix the constants
\begin{gather*}
p := 7.4 \times 10^{-7}, \qquad s := 1.72, \qquad q := 0.012, \qquad \theta := 0.00084, \\
\beta_3 := 0.0075, \qquad \beta_2 := 0.021, \qquad \lambda := 0.0009.
\end{gather*}
We measure all rates and repair budgets in units of $p$: polygons reduce at rate $s p$ using \Cref{lem:polygon-flow} with parameter $q$ (feasible because $P_0(0.012) > s p$), and our cutwise saving target per usable horizontal unit is $\theta p$.

\paragraph{Protected boundary splits and forbidden marks.}
At every child $u$ of a degree node, we partition $\delta(u)$ into two unit-mass groups $A, B$ ($x(A) = x(B) = 1$) as follows. If $u$ is a polygon child, let $A, B$ be its two real exterior sides. Otherwise, consider all proper critical descendants $z \subsetneq u$ whose overlap $F_z := \delta(z) \cap \delta(u)$ has mass $x(F_z) \ge 1 - \lambda$. Every such overlap satisfies $x(F_z) \le 1$, because $x(\delta(u \setminus z)) = x(\delta(u)) + x(\delta(z)) - 2x(F_z) = 4 - 2x(F_z) \ge 2$. By laminarity of critical sets, any two overlaps $F_z, F_{z'}$ are either nested or disjoint, and incomparable descendants have disjoint overlaps. No overlap $F_z$ of mass at most $1$ can contain two disjoint overlaps of mass at least $1 - \lambda > 1/2$, so the relevant overlaps form at most two maximal chains under inclusion. Place the largest overlap of each maximal chain into a distinct group ($A$ or $B$) and complete $A, B$ arbitrarily to unit mass by splitting labels if needed. (When $u$ is a polygon child, every relevant chain already lies inside one real exterior side: a proper critical descendant of $u$ lies in a single child of $u$, and only the two end children meet the exterior, one through $A$ and the other through $B$.) On each group occupied by a relevant chain, mark as \emph{forbidden} the subset outside its smallest relevant overlap; since the smallest relevant overlap has mass at least $1 - \lambda$, each occupied group has at most $\lambda$ forbidden mass (and unoccupied groups have none). Any tree realization that hits both $A$ and $B$ exactly once and hits no forbidden mark hits every relevant overlap $F_z$ exactly once.

\paragraph{Split tests, skipped bundles, and exceptional orientations.}
Fix a merged horizontal bundle $e = uv$ of mass $w \in (0, 1)$ at a degree node. Write $V' := \delta(v) \setminus e$ and $D := (\delta(u) \setminus e) \cup V'$. For a side $A$ of $u$, write $Y := (A \setminus e) \cup V'$ and $b := x(e \setminus A)$ (the mass of $e$ outside $A$). Condition on the entire merged bundle $e$ as follows:
\begin{itemize}[leftmargin=2em]
    \item \emph{Absence branch ($w \le 1/2$):} condition on $e \notin T$, and set $C' := N_{V'} - 1$ (stripping the compulsory tree count in $V'$).
    \item \emph{Presence branch ($w > 1/2$):} condition on $e \in T$, restore the independently chosen parallel label of $e$ to its side ($A$ or $B$) at $u$, and set $C' := N_{V'}$.
\end{itemize}
In both branches, consider the triple of counts $(N_A, N_B, C')$. Requiring $(N_A, N_B, C') = (1, 1, 1)$ forces $N_{\delta(u)} = 2$ and $N_{\delta(v)} = 2$ (both children even). For the full triple ($j = 3$, sum $X = N_A + N_B + C'$) and for each side pair $(N_A, C')$ or $(N_B, C')$ ($j = 2$, sum $X = N_A + C'$ or $N_B + C'$), define the deficit random variable
\[
Z \;:=\; \begin{cases}
X - (j - 1) & \text{in the absence branch } (w \le 1/2),\\
(j + 1) - X & \text{in the presence branch } (w > 1/2).
\end{cases}
\]
Call $e$ \emph{skipped} if $\E[Z_+] < \beta_3$ on the full triple. (This test is symmetric in $u$ and $v$: under absence, $X - 2 = N_D - 3$; under presence, the restored label contributes $1$ to $N_A + N_B$, so $4 - X = 3 - N_D$.) On an unskipped bundle $e$, call the orientation toward $u$ \emph{exceptional} on side $A$ if $\E[Z_+] < \beta_2$ on the pair $(N_A, C')$. Both tests use the untrimmed groups $A, B$.

\begin{lemma}[Consequences of a failed triple or side test]
\label{lem:failed-test}
Let $F = D$ ($b = 0$, $a = \beta_3$) for a full triple failure, or $F = Y$ ($b = x(e \setminus A)$, $a = \beta_2$) for a side-$A$ failure, and set $L := [e, F]$. Then:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item The conditional mean $d := \E[Z]$ satisfies
    \begin{equation}
    \label{eq:d-formula}
    d \;=\; \begin{cases}
    1 - 2w + b + \frac{L}{1 - w} & (w \le 1/2),\\[4pt]
    2w - 1 + \frac{b(1 - w)}{w} + \frac{L}{w} & (w > 1/2).
    \end{cases}
    \end{equation}
    Whenever $\E[Z_+] < a$, we have $0 \le d < a$, $\E|Z| < 2a - d$, $|1 - 2w| < a$, $b < 0.022$, and $L < 0.011$. For a full failure ($a = \beta_3$), $0.496 < w < 0.504$, $L/(1-w) < 0.0077$, $U_u + w < 1.0077$, and $U_u < 0.512$.
    \item Under the unconditioned law,
    \begin{equation}
    \label{eq:var-NF}
    \Var N_F \;\le\; -\frac{1}{2}\log(1 - 4a + 2d) + d \;\le\; -\frac{1}{2}\log(1 - 4a) \;<\; 0.046.
    \end{equation}
    \item For a side-$A$ failure ($a = \beta_2$), we have the parity mismatch bound
    \begin{equation}
    \label{eq:side-mismatch}
    \Prb\bigl(N_A \not\equiv N_{\delta(v)} \pmod 2\bigr) \;\le\; \E|N_Y - 2| + b \;\le\; 2a + 2b,
    \end{equation}
    and the parity expectation on $A$ (as well as on the horizontal portion $A_{\mathrm{hor}}$ of $A$) satisfies
    \begin{equation}
    \label{eq:side-sign}
    |F_A|,\; |F_{A_{\mathrm{hor}}}| \;\le\; |1 - 2w| + 2b + 4L \;\le\; \frac{2a(1 + a)}{1 - a} \;<\; 0.044.
    \end{equation}
    No orientation can fail on both sides $A$ and $B$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), compute $\E[Z]$ directly from the Schur conditional mean shifts of Section~\ref{sec:prelim-kernels}. In the absence branch ($w \le 1/2$), $\E[N_F \mid e \notin T] = x(F) + L/(1 - w)$; for $F = D$, $x(D) = 4 - 2w$ and $Z = N_D - 3$, giving $d = 1 - 2w + L/(1 - w)$; for $F = Y$, $x(Y) = (1 - (w - b)) + (2 - w) = 3 - 2w + b$ and $Z = N_Y - 2$, giving $d = 1 - 2w + b + L/(1 - w)$. In the presence branch ($w > 1/2$), $\E[N_F \mid e \in T] = x(F) - L/w$; for $F = D$, $Z = 3 - N_D$, giving $d = 2w - 1 + L/w$; for $F = Y$, the restored label hits $A$ with probability $(w - b)/w = 1 - b/w$, so $Z = 3 - N_Y - \ind_{e \text{ in } A}$ has mean $d = 3 - (3 - 2w + b - L/w) - (1 - b/w) = 2w - 1 + b(1 - w)/w + L/w$.

Since every term in~\eqref{eq:d-formula} is nonnegative, $0 \le d \le \E[Z_+] < a$. Also $\E|Z| = 2\E[Z_+] - \E[Z] < 2a - d$. From~\eqref{eq:d-formula}, $|1 - 2w| \le d < a$, so $w \in (\frac{1 - a}{2}, \frac{1 + a}{2}) \subset (0.489, 0.511)$, $L \le \max(w, 1 - w) d < \frac{1 + a}{2} a < 0.011$, and $b \le \max\bigl(1, \frac{w}{1 - w}\bigr) d < \frac{1 + a}{1 - a} a < 0.022$. For $a = \beta_3 = 0.0075$, $(1 + \beta_3)/2 < 0.504$ and $L/(1 - w) \le \max\bigl(1, \frac{w}{1 - w}\bigr) d < \frac{1 + \beta_3}{1 - \beta_3}\beta_3 < 0.0077$; connectivity of the horizontal star of $u$ conditioned on $e \notin T$ gives $(2 - U_u - w) + L/(1 - w) \ge 1$, so $U_u + w < 1.0077$ and $U_u < 0.512$.

For~(ii), since $Z$ is integer-valued, $\Prb(Z \ne 0) \le \E|Z| < 2a - d$, so the conditional parity expectation of $Z$ has magnitude at least $1 - 2\Prb(Z \ne 0) \ge 1 - 4a + 2d$. Conditional on the branch, $N_F$ is a Bernoulli sum whose variance is at most $\Var(Z)$ (any restored side indicator is independent of $N_F$). Because any Bernoulli sum of variance $V$ has parity magnitude $\prod |1 - 2\lambda_i| \le e^{-2\sum \lambda_i(1-\lambda_i)} = e^{-2V}$, we get $\Var(N_F \mid \text{branch}) \le -\frac{1}{2}\log(1 - 4a + 2d)$. Passing back to the unconditioned law shifts $\E[N_F]$ by $L/(1-w)$ when $w \le 1/2$ and by $L/w$ when $w > 1/2$. By~\eqref{eq:d-formula} this shift is at most $d$ in both cases, and hence it changes $\Var N_F$ by at most $d$. Since $g(d) = -\frac{1}{2}\log(1 - 4a + 2d) + d$ has $g'(d) = 1 - \frac{1}{1 - 4a + 2d} \le 0$ on $[0, a]$,~\eqref{eq:var-NF} follows and $-\frac{1}{2}\log(1 - 4\beta_2) < 0.046$ is certified via $1 - 4\beta_2 > E(0.092)$.

For~(iii), note that $N_A + N_{\delta(v)} \equiv N_Y + \ind_{e \text{ in } B} \pmod 2$, where $e \cap B = e \setminus A$ has mass $b$. Thus $N_A \not\equiv N_{\delta(v)} \pmod 2$ implies either $N_Y \ne 2$ or $e \cap B$ is selected, giving $\Prb(N_A \not\equiv N_{\delta(v)} \pmod 2) \le \E|N_Y - 2| + b$. Under the branch, $\E[|N_Y - 2| \mid e \notin T] = \E|Z| < 2a - d$ (for $w \le 1/2$), while for $w > 1/2$, $N_Y - 2 = (1 - \ind_{e \text{ in } A}) - Z$ gives $\E[|N_Y - 2| \mid e \in T] \le \E|Z| + b/w < 2a - d + b/w$. Unconditioning $N_Y$ via stochastic monotonicity changes $\E|N_Y - 2|$ by at most the shift in $\E[N_Y]$ between the branch and the unconditioned law, which is $L/(1 - w) \le d$ (for $w \le 1/2$) or $L/w \le d - b(1-w)/w$ (for $w > 1/2$). In the absence case we get $2a + b \le 2a + 2b$; in the presence case we get $2a + b/w - b(1 - w)/w + b = 2a + 2b$, proving~\eqref{eq:side-mismatch}.

For~\eqref{eq:side-sign}, let $R_A := A \setminus e$ (or $A_{\mathrm{hor}} \setminus e$). First consider $R_A \cup e$ (all of $e$ included). Under $e \notin T$ versus $e \in T$, $N_{R_A}$ is stochastically ordered with mean difference $[e, R_A]/(w(1 - w)) \le L/(w(1 - w))$, so the conditional parity signs satisfy $|F_{R_A}^{\mathrm{out}} - F_{R_A}^{\mathrm{in}}| \le 2L/(w(1 - w))$. Writing
\[
F_{R_A \cup e} \;=\; (1 - w) F_{R_A}^{\mathrm{out}} - w F_{R_A}^{\mathrm{in}}
\;=\; (1 - 2w)\bigl((1 - w) F_{R_A}^{\mathrm{out}} + w F_{R_A}^{\mathrm{in}}\bigr) + 2w(1 - w)\bigl(F_{R_A}^{\mathrm{out}} - F_{R_A}^{\mathrm{in}}\bigr)
\]
gives $|F_{R_A \cup e}| \le |1 - 2w| + 4L$. Removing the labels of $e \setminus A$ (total mass $b$) changes parity with probability at most $b$, shifting the parity expectation by at most $2b$, so $|F_A|, |F_{A_{\mathrm{hor}}}| \le |1 - 2w| + 2b + 4L$. From~\eqref{eq:d-formula}: when $w \le 1/2$, $4L = 4(1 - w)\frac{L}{1 - w} \le 2(1 + a)\frac{L}{1 - w}$ since $1 - w < \frac{1 + a}{2}$, giving $|1 - 2w| + 2b + 4L \le 2(1 + a) d < 2a(1 + a)$; when $w > 1/2$, we have $2b = \frac{2w}{1 - w}\frac{b(1-w)}{w} \le \frac{2(1+a)}{1-a}\frac{b(1-w)}{w}$, $4L = 4w\frac{L}{w} \le 2(1+a)\frac{L}{w} \le \frac{2(1+a)}{1-a}\frac{L}{w}$, and $2w - 1 \le \frac{2(1+a)}{1-a}(2w - 1)$, so summing gives $|1 - 2w| + 2b + 4L \le \frac{2(1+a)}{1-a} d < \frac{2a(1+a)}{1-a} < 0.044$.

Finally, if the same bundle $e$ failed on both sides $A$ and $B$, then $w = x(e \cap A) + x(e \cap B) = b_B + b_A < 0.044$, contradicting $w > 0.489$.
\end{proof}

\begin{lemma}[Matching property for skipped bundles and same-side exceptions]
\label{lem:two-matchings}
At every degree node:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item Skipped bundles form a matching.
    \item At each child $u$ and on each side ($A$ or $B$) of $u$, at most one unskipped bundle is exceptional on that side.
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose two distinct incident bundles $e = uv$ and $f = uv'$ both fail the full test (for~(i)) or both fail the side-$A$ test at $u$ (for~(ii)). Let $F_e, F_f$ be the corresponding sets ($D_e, D_f$ for~(i); $Y_e, Y_f$ for~(ii)). By \Cref{lem:failed-test}(i)--(ii), $x_e, x_f \in (0.489, 0.511)$ and $\Var N_{F_e}, \Var N_{F_f} < 0.046$.

In both cases, $e$ is disjoint from $F_e$, and the proportion of $e$'s mass that lies inside $F_f$ is $(x_e - b_e)/x_e = 1 - b_e/x_e$. (In~(i), $b_e = 0$; in~(ii), both $Y_e$ and $Y_f$ use the very same side $A$ of $u$, so $e \cap Y_f = e \cap A$ has mass $x_e - b_e$.) Since $b_e / x_e < \frac{2\beta_2}{1 - \beta_2}$ (from~\eqref{eq:d-formula}: for $w \le 1/2$, $b/w < \beta_2 / \frac{1 - \beta_2}{2}$; for $w > 1/2$, $b/w < \beta_2 / (1 - w) < \frac{2\beta_2}{1 - \beta_2}$), the fraction of $e$ contained in $F_f$ is at least $1 - \frac{2\beta_2}{1 - \beta_2} > 0.955$. Because parallel labels inside $e$ split row energy to other bundles proportionally to mass (by the rank-one parallel block), $[e, F_f^c \setminus e] \le \frac{1}{0.955}[e \cap F_f, F_f^c \setminus e] \le \frac{1}{0.955}\Var N_{F_f}$. Every label outside $e$ that lies in $F_f \setminus F_e$ is contained in $\delta(v') \setminus f$. Therefore
\[
x_e(1 - x_e) \;=\; [e, \{e\}^c] \;\le\; [e, F_e] + [e, F_f^c \setminus e] + [e, \delta(v') \setminus f] \;\le\; \Var N_{F_e} + \frac{\Var N_{F_f}}{0.955} + [e, \delta(v') \setminus f].
\]
Applying \Cref{lem:three-terminal} with $\min(x_e, x_f) > 0.489$ and $\max(x_e, x_f) < 0.511$, in at least one of the two directions we obtain
\[
0.489(1 - 0.489) \;<\; 0.046\left(1 + \frac{1}{0.955}\right) + 0.511(0.213),
\]
which fails strictly (certified in \texttt{verifiers/verify\_exact\_cuts.py}).
\end{proof}

So a child $u$ has at most two exceptional orientations, and if it has two, they fail on \emph{opposite} sides $A$ and $B$.

\paragraph{Oriented events and synchronization of opposite exceptions.}
Next we construct the reduction events of rate $p$ on every unskipped bundle.

\begin{lemma}[Oriented events with mark avoidance and exception synchronization]
\label{lem:oriented-events}
At every degree node, let $e = uv$ be any unskipped horizontal bundle.
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item If the orientation of $e$ toward $u$ is nonexceptional (passes both side tests at $u$), then the event that $N_A = N_B = 1$, $N_{\delta(v)} = 2$, and no forbidden mark at $u$ is selected has probability strictly greater than $p$.
    \item If a child $u$ has two unskipped bundles $e_1 = uv_1$ and $e_2 = uv_2$ that are exceptional on opposite sides ($A$ and $B$, respectively), then the common synchronized event that $N_A$, $N_B$, $N_{\delta(v_1)}$, and $N_{\delta(v_2)}$ are all even has probability strictly greater than $p$.
    \item If a child $u$ has a single exceptional unskipped bundle $e = uv$, then $\PEE(e) > p$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), work in the conditioning branch for $e$ (which has probability $\max(w, 1 - w) \ge 1/2$). Move all forbidden marks at $u$ (total mass at most $2\lambda$ unconditionally, hence conditional mean at most $4\lambda$ in the branch of probability $\ge 1/2$) into a single zero-targeted variable $X_0$. Before this move, consider the untrimmed triple $(N_A, N_B, C')$:
\begin{itemize}[leftmargin=2em]
    \item In the absence branch ($w \le 1/2$), the pre-conditioning means are $(1 - x(A \cap e), 1 - x(B \cap e), 1 - w)$, and conditioning increases them by at most $w$ in total. Hence each single coordinate has mean in $[1/2, 3/2]$, the pair $N_A + N_B$ has mean in $[2 - w, 2] \subset [3/2, 2]$, and every prefix has excess at most $1/2$ above its target.
    \item In the presence branch ($w > 1/2$), restoring the label gives pre-conditioning means $(1 + x(A \cap e)\frac{1-w}{w}, 1 + x(B \cap e)\frac{1-w}{w}, 2 - w)$, and conditioning decreases them by at most $1 - w$ in total. Hence each single coordinate has mean in $[1/2, 3/2]$, the pair $N_A + N_B$ has mean in $[2, 2 + (1-w)] \subset [2, 5/2]$, and every prefix has deficit at most $1/2$ below its target.
\end{itemize}
Thus every single coordinate, the pair $(A, B)$, and every prefix in the noncritical direction has deviation at most $1/2$ from its target, giving a prefix factor at least $1/2$ before moving marks. Only the two side pairs $(A, C')$, $(B, C')$ and the full triple $(A, B, C')$ can reach deviation $1$ in the critical direction, and because the orientation is unskipped and nonexceptional, these pass their tests with thresholds $\beta_2$ and $\beta_3$, respectively.

Moving the marks into $X_0$ removes counts in positive prefixes (decreasing $Z_+$ by at most $\E[X_0 \mid \text{branch}] \le 4\lambda$) and adds $X_0$ to negative prefixes (since $X_0$ is prepended first on the negative list in \Cref{lem:prefix-capacity}(i), changing any negative prefix mean or $Z_+$ by at most $4\lambda$). The hypotheses of \Cref{lem:prefix-capacity}(ii) therefore hold with $\eta = 4\lambda$, and $\frac{1 - \eta}{2}$ exceeds both $\beta_2$ and $\beta_3$. The zero-only prefix satisfies $\Prb(X_0 = 0 \mid \text{branch}) \ge 1 - 4\lambda$. In any prefix ordering of $(N_A, N_B, C')$, the critical list is a nested chain of distinct sizes, so it can contain at most one single coordinate (factor $\ge 1/2 - 4\lambda$), at most one tested pair (factor $\ge \beta_2 - 4\lambda$), and at most the full triple (factor $\ge \beta_3 - 4\lambda$). Prefixes in the noncritical direction have factor at least $\frac{1}{2} - 4\lambda$, so replacing a critical pair or triple by one of them only helps. By~\eqref{eq:gkl-capacity} and \Cref{lem:prefix-capacity} (multiplying by the branch probability $\ge 1/2$), the probability of $(X_0, N_A, N_B, C') = (0, 1, 1, 1)$ is at least
\[
\frac{1}{2}\, e^{-3} (1 - 4\lambda)\left(\frac{1}{2} - 4\lambda\right)(\beta_2 - 4\lambda)(\beta_3 - 4\lambda) \;>\; p,
\]
certified in \texttt{verifiers/verify\_exact\_cuts.py}.

For~(ii), let $e_1 = uv_1$ fail on side $A$ and $e_2 = uv_2$ fail on side $B$. By the parity expansion,
\[
\Prb(N_A \text{ even and } N_B \text{ even}) \;=\; \frac{1 + F_A + F_B + F_{\delta(u)}}{4} \;\ge\; \frac{1 - 2(0.044) - 0.136}{4},
\]
using \Cref{lem:failed-test}(iii) ($|F_A|, |F_B| < 0.044$) and $F_{\delta(u)} \ge -e^{-2} > -0.136$. By~\eqref{eq:side-mismatch}, the probability that $N_{\delta(v_1)}$ disagrees in parity with $N_A$ or $N_{\delta(v_2)}$ disagrees with $N_B$ is at most $2(2 \beta_2 + 2(0.022))$. Subtracting gives
\[
\Prb(N_A, N_B, N_{\delta(v_1)}, N_{\delta(v_2)} \text{ all even}) \;\ge\; \frac{1 - 2(0.044) - 0.136}{4} - 2\bigl(2 \beta_2 + 2(0.022)\bigr) \;>\; p,
\]
certified in \texttt{verifiers/verify\_exact\_cuts.py}.

For~(iii), for a lone exceptional unskipped bundle $e = uv$ at $u$, temporarily replace the split $(A, B)$ in the proof of~(i) by dividing every incident label of $\delta(u)$ equally ($50/50$) across two artificial unit groups $A', B'$ with no marks ($\lambda = 0$). Neither artificial side can fail the $\beta_2$ test because failure requires $w > 0.489$ and $b = x(e \setminus A') = w/2 < 0.022$, impossible. The full triple still passes the $\beta_3$ test since $e$ is unskipped. Hence~(i) produces an even-even event for $e$ of probability $> p$.
\end{proof}

\paragraph{Reduction prescription and depth-independent repair budgets.}
On every skipped bundle we set $\rho_e \equiv 0$. On every unskipped bundle $e = uv$ we set
\begin{equation}
\label{eq:degree-reduction}
\rho_\ell(T) \;:=\; \frac{x_\ell}{2}\bigl(\ind_{\mathcal{E}_{e \to u}}(T) + \ind_{\mathcal{E}_{e \to v}}(T)\bigr) \qquad (\ell \in e),
\end{equation}
where each oriented event $\mathcal{E}_{e \to u}$ is thinned independently to exact probability $p$:
\begin{itemize}[leftmargin=2em]
    \item if $e \to u$ is ordinary, thin the mark-avoiding event of \Cref{lem:oriented-events}(i);
    \item if $u$ has two opposite exceptions $e_1, e_2$, thin the \emph{same} synchronized event of \Cref{lem:oriented-events}(ii) for both $e_1 \to u$ and $e_2 \to u$;
    \item if $u$ has a lone exception $e$, thin the even-even event of \Cref{lem:oriented-events}(iii).
\end{itemize}
Clearly $\E[\rho_\ell] = p x_\ell$ on every unskipped label $\ell$, and (R1) holds everywhere.

\begin{proposition}[Depth-independent polygon and degree Hall budgets]
\label{prop:general-budgets}
Under the reduction rule~\eqref{eq:degree-reduction} and polygon rate $s p$ ($q = 0.012$), every polygon horizontal unit saves at least $\theta p$ in expectation, every degree node satisfies fractional Hall's inequalities with capacity $(1 - \theta)p w$ on each unskipped bundle of mass $w$, and every nonroot exact shore $S' \subsetneq R$ achieves $-\E[s(\delta(S'))] \ge b := 0.992\,\theta p$.
\end{proposition}

\begin{proof}
Work throughout in units of $p$.

\medskip\noindent\textbf{Part 1: Polygon repairs.}
If a polygon $S$ has a polygon parent, \Cref{lem:polygon-inherited}(ii) gives expected payment at most $s/2$ (interior child) or $H_q(a) s + 1 < 0.34 s + 1$ (end child, since $H_{0.012}(a) < 0.34$ across $[1/2, 1]$ by \texttt{verifiers/verify\_exact\_cuts.py}, and every inherited unit costs at most $1$ because $s B(0.012) < 0.9804 < 1$). Both leave saving strictly above $\theta$ since $s/2 > \theta$ and $s - 1 - 0.34s > \theta$.

Now suppose polygon $S$ is a child of a degree node with upward mass $U \in [0, 1)$. Every inherited exterior unit costs at most $1$ (higher polygons cost at most $s B(q) < 0.9804$, higher degree nodes at most $1$). On every ordinary horizontal orientation toward $S$, $N_A = N_B = 1$ (both sides odd), so that orientation contributes $0$ to $I_S$; the opposite orientation contributes at most $1/2$ per horizontal unit. Starting from the crude total payment bound of $2$ (from $U$ upward plus $2 - U$ horizontal units), ordinary horizontal edges save at least $(2 - U)/2$ (skipped edges save even more).
\begin{itemize}[leftmargin=2em]
    \item With $0$ exceptions at $S$: total payment is at most $2 - (2 - U)/2$.
    \item With $1$ exception $e_1$ at $S$: its mass is $< 0.511$, so its orientation toward $S$ adds at most $0.511/2$ back to the payment.
    \item With $2$ opposite exceptions $e_1, e_2$ at $S$: because they use the \emph{same} synchronized indicator, on each side $A$ or $B$ the combined reduction from $e_1 \to S$ and $e_2 \to S$ is at most $\frac{1}{2}(0.511 + 0.022)$ (one failing bundle's large part plus the opposite bundle's small part $b < 0.022$). Hence the maximum in~\eqref{eq:polygon-payment} receives at most $0.533/2$ from their synchronized orientations toward $S$.
\end{itemize}
If $U \le 0.9$, then even with two exceptions the saving below $2$ is at least $(2 - 0.9 - 0.533)/2 > 2 - s + \theta$, so payment is at most $s - \theta$.

If $U \in [0.9, 1)$ and there are $j \in \{1, 2\}$ exceptions (if $j = 0$, $(2 - U)/2 > 0.5 > 2 - s + \theta$ already holds), we recover an extra inherited saving on each failed side. Fix a failed side $A$ of $S$ (failing bundle $e$ of mass $w \in (0.489, 0.511)$), and let $\ell$ be the horizontal mass of $A$ outside $e$. Because the horizontal star $\delta(S)_{\mathrm{hor}}$ always contains at least one tree edge, $N_{\delta(S)_{\mathrm{hor}}} - 1 \ge 0$ almost surely and has unconditional expectation $1 - U$. By the law of total expectation,
\[
\E\bigl[N_{A_{\mathrm{hor}} \setminus e} \;\big|\; e \in T\bigr]
\;\le\; \E\bigl[N_{\delta(S)_{\mathrm{hor}}} - 1 \;\big|\; e \in T\bigr]
\;\le\; \frac{\E\bigl[N_{\delta(S)_{\mathrm{hor}}} - 1\bigr]}{\Prb(e \in T)}
\;=\; \frac{1 - U}{w}.
\]
On the other hand, $\E[N_{A_{\mathrm{hor}} \setminus e} \mid e \in T] = \ell - [e, A_{\mathrm{hor}} \setminus e]/w \ge \ell - L/w$ (since $[e, A_{\mathrm{hor}} \setminus e] \le [e, Y] = L < 0.011$). Therefore $\ell \le (1 - U + L)/w < (1 - U + 0.011)/0.489$, so the inherited (upward) mass on side $A$ is at least
\[
1 - x(e \cap A) - \ell \;\ge\; 1 - 0.511 - \frac{1 - U + 0.011}{0.489} \;=:\; t_0(U).
\]
By \Cref{lem:failed-test}(iii), the horizontal part $A_{\mathrm{hor}}$ of side $A$ has parity expectation $|F_{A_{\mathrm{hor}}}| < 0.044$. Since horizontal choices at the degree parent are independent of every higher ancestor's reduction event, every inherited unit on side $A$ sees side $A$ even with probability at most $(1 + 0.044)/2 = 0.522$. Multiplying by the maximum ancestor rate $s$ gives cost at most $0.522 s < 0.90$ per inherited unit on side $A$ (saving at least $0.10$ per unit). Adding $0.10\, t_0(U)$ per failed side gives total saving below $2$ of at least
\[
\frac{2 - U - 0.511 - (j - 1)(0.022)}{2} + \frac{j}{10}\, t_0(U),
\]
which is affine in $U$ and verified $\ge 2 - s + \theta$ at both endpoints $U = 0.9$ and $U = 1$ for $j \in \{1, 2\}$ in \texttt{verifiers/verify\_exact\_cuts.py}. Thus every polygon saves at least $\theta$ per horizontal unit.

\medskip\noindent\textbf{Part 2: Degree upward losses and Hall repairs.}
For any child $u$ of a degree node with upward mass $U \in [0, 1)$, let $B_u$ denote its expected upward reduction on the event that $u$ is odd, in units of $p$: $B_u := \E[\rho(\delta(u) \cap \delta(S)) \ind_{N_{\delta(u)} \text{ odd}}] / p$. Group the upward edges of $u$ by their owner ancestors (the unique node where each upward edge is horizontal), ordered from nearest ancestor to farthest, ending with root edges (which carry zero reduction). Just before an owner group is reached, let $t \in [0, U]$ be the remaining upward mass of $u$, which equals the overlap mass of $\delta(u)$ with the boundary of the child $v$ of that owner containing $u$.

Conditional on a degree-owner event, the internal edges of $u$ inside $v$ remain completely independent of that owner's event, and stripping one compulsory tree count inside $v$ leaves a Bernoulli sum of mean $z := 1 - t \in [0, 1]$ whose parity tests $N_{\delta(u)}$ odd. For any Bernoulli sum $X$ of mean $z \in [0, 1]$, both parities occur with probability at least $z(1 - z)$: indeed, if $\E[(-1)^X] \ge 0$ then $\E[(-1)^X] \le e^{-2z} \le 1 - 2z(1 - z)$ (the function $e^{-2z} - (1 - 2z + 2z^2)$ and its first derivative vanish at $z = 0$, and its second derivative $4e^{-2z} - 4$ is nonpositive for $z \ge 0$), while if $\E[(-1)^X] < 0$ then $|\E[(-1)^X]| \le 2z - 1$ (since at most one parameter exceeds $1/2$ when $z \le 1$, giving $2p_1 - 1 \le 2z - 1$), and $\frac{1 - (2z - 1)}{2} = 1 - z \ge z(1 - z)$. Therefore every unit in a degree-owner group saves at least $t(1 - t)$ relative to a budget of $1$, regardless of the exterior parity. Every unit in a polygon-owner group saves at least $1 - s B(q) > 0.0196$, and every root unit saves $1$.

We deduce two bounds on $B_u$:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item \emph{When $U \le 0.512$:} for every group starting at $t \in [0.02, 0.512]$, $t(1 - t) \ge \min(0.02 \cdot 0.98, 0.512 \cdot 0.488) = 0.0196$, so $B_u \le U - 0.0196(U - 0.02)_+$. If $u$ is incident to a skipped bundle of mass $w < 0.504$, then by \Cref{lem:failed-test}(i), $U \le 0.512$ and $U + w < 1.0077$:
    \begin{itemize}[leftmargin=1.5em]
        \item if $U \le 0.48$, then $B_u + w \le U + w \le 0.48 + 0.504 < 1 - \theta$;
        \item if $U > 0.48$, then $B_u + w \le (U + w) - 0.0196(0.48 - 0.02) < 1.0077 - 0.0196(0.46) < 1 - \theta$.
    \end{itemize}
    \item \emph{For all $U \in [0, 1)$, we have $B_u \le 1 - \theta$, and for $U > 0.98$ we have $U - B_u \ge 0.00086 > \theta$:}
    If $U \le 0.98$, groups down to $t = 0.02$ save at least $0.0196$ per unit, giving $B_u \le U - 0.0196(U - 0.02)_+ \le 0.98 < 1 - \theta$. Now assume $U > 0.98$.
    \begin{itemize}[leftmargin=1.5em]
        \item If $U < 1 - \lambda$, groups starting at $t \ge 0.01$ cover mass $> 0.97$ and each saves at least $\min(0.01 \cdot 0.99, \lambda(1 - \lambda), 0.0196) = \lambda(1 - \lambda)$, giving $U - B_u > 0.97\,\lambda(1 - \lambda) > 0.00086$.
        \item If $U \ge 1 - \lambda$, consider the first group that crosses from $t \ge 1 - \lambda$ to below $1 - \lambda$. If this group has size $< 0.8$, then the remaining mass after it is $t' > 1 - \lambda - 0.8 = 0.1991$: if $t' > 0.98$, the previous bullet applies to the remaining groups; otherwise, groups from $t'$ down to $0.02$ save at least $0.0196$ per unit on mass $> 0.1791$, giving $U - B_u > 0.0196 \cdot 0.1791 > 0.00086$.
        \item If the crossing group has size $\ge 0.8$, a polygon or root owner already saves $\ge 0.8 \cdot 0.0196 > 0.00086$. If the owner is a degree node with child $v \supsetneq u$, then $F_u = \delta(u) \cap \delta(v)$ has mass $t \ge 1 - \lambda$, so $u$ is a \emph{relevant descendant} of $v$ and $F_u$ lies inside one protected group (say $A$) at $v$. Among the labels of this crossing group, at most $0.511$ mass belongs to an exception on side $A$ at $v$, and at most $0.022$ mass belongs to an exception on side $B$ at $v$, leaving at least $0.8 - 0.511 - 0.022 = 0.267$ mass on skipped or nonexceptional bundles. Skipped labels save $1$ per unit. On any unskipped nonexceptional label, the orientation toward $v$ avoids all marks at $v$ and therefore supplies \emph{exactly one} edge in $F_u$; independently, the internal residual count of $u$ inside $v$ (mean $1 - t$) vanishes with probability at least $1 - (1 - t) = t$ by Markov's inequality. Thus $N_{\delta(u)}$ is even with probability at least $t \ge 1 - \lambda$ on that orientation, saving at least $0.267(1 - \lambda)/2 > 0.00086$.
    \end{itemize}
\end{enumerate}
Hence $B_u + w_{\mathrm{skipped}}(u) \le 1 - \theta$ for every child $u$ (setting $w_{\mathrm{skipped}}(u) = 0$ if no skipped bundle meets $u$).

We now verify Hall's condition at a degree node with $m \ge 3$ children, giving each unskipped bundle $e$ capacity $(1 - \theta) w_e$:
\begin{itemize}[leftmargin=2em]
    \item \emph{Proper subset $W$ of $k$ children ($1 \le k \le m - 1$):} By subtracting the forest bound $x_H(E(W^c)) \le (m - k) - 1$ from $x_H(E) = m - 1$, the horizontal neighborhood of $W$ before omissions has mass at least $k$. Counting any skipped bundle meeting $W$ at both of its endpoints in $W$ if needed, the usable neighborhood capacity is at least $(1 - \theta)\bigl(k - \sum_{u \in W} w_{\mathrm{skipped}}(u)\bigr) \ge \sum_{u \in W} (1 - \theta - w_{\mathrm{skipped}}(u)) \ge \sum_{u \in W} B_u$.
    \item \emph{All $m$ children ($W$ full):} Total upward mass is $\sum_u U_u = 2$, so total demand is $\sum_u B_u \le 2$.
    \begin{itemize}[leftmargin=1.5em]
        \item If $m = 3$, no bundle $e = uv$ can be skipped: the only other two horizontal bundles both meet $e$, so $L = [e, D] = w(1 - w) > 0.496(0.504) > 0.011$, contradicting \Cref{lem:failed-test}(i). Thus usable capacity is $2(1 - \theta) = 2 - 2\theta$. If at most one child has $U_u > 0.98$, the other two have total upward mass $\ge 1$ and save at least $0.0196(1 - 3 \cdot 0.02) > 2\theta$; if two children have $U_u > 0.98$, their combined saving is at least $2(0.00086) > 2\theta$.
        \item If $m \ge 5$, at most $\lfloor m/2 \rfloor$ bundles are skipped, each of mass $< 0.504$, so usable capacity is at least $(1 - \theta)(m - 1 - 0.504 \lfloor m/2 \rfloor) \ge (1 - \theta)(4 - 2 \cdot 0.504) > 2$.
        \item If $m = 4$ with at most $1$ skipped bundle, usable capacity is at least $(1 - \theta)(3 - 0.504) > 2$.
        \item If $m = 4$ with $2$ skipped bundles of total mass $W_{\mathrm{skip}} < 1.008$: if $W_{\mathrm{skip}} \le 1 - 4\theta$, then usable capacity is at least $(1 - \theta)(2 + 4\theta) > 2$; otherwise all four children are incident to a skip, so each has $U_u < 0.512$, and total saving is at least $0.0196(2 - 4 \cdot 0.02) > 2 - (1 - \theta)(3 - 1.008)$.
    \end{itemize}
\end{itemize}
All inequalities are certified in \texttt{verifiers/verify\_exact\_cuts.py}. Thus fractional Hall's theorem allocates every degree child's upward demand within capacity $(1 - \theta) w_e$, so every unskipped horizontal label saves at least $\theta x_\ell$ (in units of $p$) and every skipped label has $\E[s_\ell] = 0$.

Finally, every proper polygon interval crosses at least one horizontal unit link (saving $\ge \theta p$), and every degree child $u$ has unskipped horizontal mass at least $1$ without a skip, and $2 - U_u - w > 1 - 0.0077 > 0.992$ with a skip. Hence every nonroot exact shore $S' \subsetneq R$ satisfies $-\E[s(\delta(S'))] \ge 0.992\,\theta p = b$, completing the proof.
\end{proof}

%% file: sections/sec5_explicit_rates.tex
\section{Explicit Rates: Thirds, Quarters, and General \texorpdfstring{$\delta$}{delta}-Gaps}
\label{sec:explicit-rates}

The constants in Section~\ref{sec:general-depth} are small because they must handle bundle masses arbitrarily close to $1/2$ and overlaps arbitrarily close to $1$. On a fixed denominator lattice neither occurs, and no forbidden labels are needed. The tight case is then a degree node with only three children, where the horizontal mass is just enough to carry the upward losses. We give such nodes a higher reduction rate, using the event that a child is the center of the sampled two-edge tree. Nodes with four or more children have horizontal mass to spare. This section proves \Cref{thm:exact-cuts}(i)--(ii) up to the algorithm and collects the rates in \Cref{tab:rates}.

\subsection{Common discrete parity and inherited estimates}
\label{sec:discrete-common}

Three tools serve both thirds and quarters.

\begin{lemma}[Discrete non-half parity and oriented split bounds]
\label{lem:discrete-common}
Let $e = uv$ be a merged horizontal bundle of mass $w$ at a degree node.
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item If $w \in \{1/3, 2/3, 1/4, 3/4\}$, then $\PEE(e) > 0.02$.
    \item Let $a := \max(w, 1 - w)$, and suppose $(A, B)$ is any unit split of $\delta(u)$ (in particular, the real exterior sides of a polygon child $u$). The event that $N_A = N_B = 1$ and $N_{\delta(v)} = 2$ has probability at least
    \begin{equation}
    \label{eq:three-count-discrete}
    a^2 (2a - 1)^2 e^{-3}.
    \end{equation}
    In particular, this probability exceeds $0.0024$ when $w \in \{1/3, 2/3\}$, and exceeds $0.0069$ when $w \in \{1/4, 3/4\}$.
    \item Suppose an unskipped bundle $e = uv$ is reduced at rate $\varrho$ (half on each orientation), that $\PEE(e) \ge \varrho$, and that the event $N_A = N_B = 1$, $N_{\delta(v)} = 2$ toward a polygon child $u$ has probability at least $\varrho_0 \in [0, \varrho]$. Thin that event to probability $\varrho_0$ and extend it to probability $\varrho$ inside the remaining even-even outcomes. Then the horizontal contribution of $e$ to $\E[I_u]$ is at most $(\varrho - \varrho_0/2) w$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), each star $\delta(u), \delta(v)$ has a compulsory unit mode and residual trace $1$, so $F_{\delta(u)}, F_{\delta(v)} \ge -e^{-2} > -0.136$. On $D = (\delta(u) \cup \delta(v)) \setminus e$, the trace $4 - 2w$ lies at distance at least $1/3$ from every odd integer (distance $1/3$ for $w \in \{1/3, 2/3\}$, distance $1/2$ for $w \in \{1/4, 3/4\}$). If $F_D < 0$, the nearest integers to the eigenvalues of $K[D]$ must sum to an odd integer, so $\sum_i \min(\lambda_i, 1 - \lambda_i) \ge 1/3$ and hence $-F_D \le e^{-2/3}$. By~\eqref{eq:pee-identity}, $\PEE(e) \ge (1 - 2(0.136) - e^{-2/3})/4 > 0.02$.

For~(ii), work in the conditioning branch of Section~\ref{sec:general-depth} (probability $a = \max(w, 1 - w)$) on the untrimmed triple $(N_A, N_B, C')$ with no marks. Because the total conditional mean shift across the three coordinates is at most $1 - a$, every single coordinate has absolute mean deviation at most $1 - a$ from $1$ (giving $b_1 = a$), and every pair or triple has absolute mean deviation at most $2(1 - a)$ from its target (giving $b_2 = b_3 = 2a - 1$). In~\eqref{eq:simple-capacity} with $j = 3$, the product is $b_1 b_2 b_3 = a(2a - 1)^2$ for $l \in \{0, 3\}$ and $b_1^2 b_2 = a^2(2a - 1)$ for $l \in \{1, 2\}$. The first is smaller because $2a - 1 \le a$. Multiplying by the branch probability $a$ proves~\eqref{eq:three-count-discrete}. At $a = 2/3$, $\frac{4}{9}\cdot\frac{1}{9}\cdot e^{-3} = \frac{4}{81} e^{-3} > 0.0024$; at $a = 3/4$, $\frac{9}{16}\cdot\frac{1}{4}\cdot e^{-3} = \frac{9}{64} e^{-3} > 0.0069$ (certified in \texttt{verifiers/verify\_exact\_cuts.py}).

For~(iii), the part of rate $\varrho_0 / 2$ toward $u$ has $N_A = N_B = 1$ (both sides odd) and contributes $0$ to $I_u$. The remaining $(\varrho - \varrho_0)/2$ toward $u$ and $\varrho/2$ toward $v$ contribute at most $\varrho - \varrho_0/2$ per unit.
\end{proof}

The center-of-triangle events need a lower bound on the probability that a sum of independent Bernoulli variables equals $1$.

\begin{lemma}[Poisson--Binomial atom at $1$]
\label{lem:pb-atom1}
Let $X = \sum_{i=1}^k X_i$ be a sum of independent Bernoulli variables with mean $t = \E[X]$. If $t \in [2/3, 4/3]$ or $t \in [3/4, 3/2]$, then $\Prb(X = 1) > 1/3$.
\end{lemma}

\begin{proof}
Fix $t \in [2/3, 3/2]$ and the number $k$ of variables. By compactness, $\Prb(X = 1)$ attains its minimum over $(p_1, \dots, p_k) \in [0, 1]^k$ with $\sum p_i = t$; choose a minimizer with the fewest coordinates in $(0, 1)$. For any two interior coordinates $p_1, p_2 \in (0, 1)$ with fixed sum $s = p_1 + p_2$, writing $q := p_1 p_2$ gives
\[
\Prb(X_1 + X_2 = 0) = 1 - s + q, \qquad \Prb(X_1 + X_2 = 1) = s - 2q,
\]
so $\Prb(X = 1)$ is affine in $q$ when all other coordinates are held fixed. If $p_1 \ne p_2$, then $q$ can move in both directions, so at a minimizer the affine function is constant in $q$. We could then decrease $q$ until $p_1$ or $p_2$ reaches $\{0, 1\}$ without changing the value, contradicting the choice of minimizer. Hence all interior coordinates are equal.

After discarding zeros and renaming $k$, a minimizer has $m \in \{0, 1\}$ coordinates equal to $1$ (since $t \le 3/2 < 2$) and $k$ coordinates equal to $p = (t - m)/k \in [0, 1)$.
\begin{itemize}[leftmargin=2em]
    \item If $m = 1$, then $X = 1$ iff all $k$ fractional variables vanish, so $\Prb(X = 1) = (1 - (t - 1)/k)^k \ge 1 - (t - 1) = 2 - t \ge 1/2 > 1/3$.
    \item If $m = 0$ and $k = 1$, then $\Prb(X = 1) = t \ge 2/3 > 1/3$.
    \item If $m = 0$ and $k = 2$, then $\Prb(X = 1) = t(1 - t/2)$, which is concave on $[2/3, 3/2]$ and equals $4/9 > 1/3$ at $2/3$ and $3/8 > 1/3$ at $3/2$.
    \item If $m = 0$ and $k \ge 3$, then $t \le 3/2 \le \frac{2k}{k + 1}$. Setting $z := t/k \in (0, 1/2]$ and using $\log(1 - z) \ge -z - \frac{z^2}{2(1 - z)}$ (by comparing Taylor series termwise) gives
    \[
    (k - 1)\log(1 - z) \;\ge\; -t + z - \frac{(k - 1)z^2}{2(1 - z)} \;=\; -t + z\,\frac{2 - (k + 1)z}{2(1 - z)} \;\ge\; -t,
    \]
    because $(k + 1)z = (k + 1)t / k \le 2$. Exponentiating yields $\Prb(X = 1) = t(1 - t/k)^{k-1} \ge t e^{-t}$. Since $t e^{-t}$ increases on $(0, 1]$ and decreases on $[1, \infty)$, its minimum on $[2/3, 3/2]$ occurs at an endpoint: both $\frac{2}{3} e^{-2/3} > 1/3$ and $\frac{3}{2} e^{-3/2} > 1/3$ are certified rationally in \texttt{verifiers/verify\_exact\_cuts.py}. \qedhere
\end{itemize}
\end{proof}

Finally, the parity bounds inherited from higher nodes improve when all masses lie on a lattice.

\begin{lemma}[Inherited parity factors on discrete lattices]
\label{lem:discrete-inherited}
Consider a degree-child oddness test (stripping one compulsory count inside its degree parent) or a polygon-side evenness test (for a polygon child with a degree parent), each yielding a residual count of original mean $1$ with even parity the costly outcome.
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item Conditional on a higher degree-owner event at remaining external mass $t \in (0, U]$ (a positive multiple of the denominator unit), the costly-outcome probability is at most
    \begin{equation}
    \label{eq:deg-inh-discrete}
    \frac{1 + \max\bigl(e^{-2(1-t)},\; (1 - 2t)_+\bigr)}{2}.
    \end{equation}
    \item Conditional on a higher polygon-owner event (with parameter $q$) that contributes a horizontal group of mass $h > 0$ at remaining external mass $t \ge h$, the count decomposes into an independent internal Bernoulli sum of mean $1 - t$, at most two independent horizontal link Bernoullis of masses summing to $h$, and (if $t - h > 0$, in which case only one parent link can contribute) one independent exterior Bernoulli of parameter $t - h \pm q$ (or identically $0$ if $t = h$). In particular:
    \begin{itemize}[leftmargin=1.5em]
        \item For $1/3$-integral points ($t \in \{1/3, 2/3\}$) at $q = 0.2$, every polygon-ancestor cost factor is at most $0.564$.
        \item For $1/4$-integral points ($t \in \{1/4, 1/2, 3/4\}$) at $q = 0.116$, every polygon-ancestor cost factor is at most $0.57$.
    \end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), the internal count inside the child of the degree owner containing the descendant is an independent Bernoulli sum $Y$ of mean $1 - t \in [0, 1)$. Its parity sign satisfies $\E[(-1)^Y] \le e^{-2(1-t)}$ if positive, and $|\E[(-1)^Y]| \le 2(1 - t) - 1 = 1 - 2t$ if negative (at most one parameter exceeds $1/2$). Multiplying by the arbitrary sign ($\in [-1, 1]$) of the exterior count gives~\eqref{eq:deg-inh-discrete}.

For~(ii), separating the child of the polygon owner that contains the descendant from its incident parent links and the polygon's exterior groups yields the stated independent factorization; all masses are multiples of the denominator unit because every polygon split is a real cut.
\begin{itemize}[leftmargin=2em]
    \item \emph{Thirds ($q = 0.2$):} At $t = 1/3$, necessarily $h = 1/3$ (one link) and $t - h = 0$, so the horizontal sign is $1 - 2(1/3) = 1/3$ and the internal sign (mean $2/3$) is at most $e^{-4/3}$, giving even probability $\le \frac{1}{2}(1 + \frac{1}{3} e^{-4/3}) < 0.564$. At $t = 2/3$, the internal mean is $1/3$ so the internal sign lies in $[0, e^{-2/3}]$. Either $h = 2/3$ via one link (sign $-1/3 \le 0$), or $h = 2/3$ via two links of $1/3$ each (sign $(1/3)^2 = 1/9$), or $h = 1/3$ via one link plus exterior $t - h = 1/3$ (sign $\le \frac{1}{3}(\frac{1}{3} + 2q)$). All yield even probability $\le \frac{1}{2}(1 + e^{-2/3}\max(\frac{1}{9}, \frac{1}{3}(\frac{1}{3} + 2q))) < 0.564$.
    \item \emph{Quarters ($q = 0.116$):} At $t = 1/4$, $h = 1/4$ gives product $\le \frac{1}{2} e^{-3/2}$. At $t = 1/2$, any half link gives sign $0$; two quarter links give $(1/2)^2$; one quarter link plus exterior $1/4$ gives $\le \frac{1}{2}(\frac{1}{2} + 2q)$, multiplied by internal sign $\le e^{-1}$. At $t = 3/4$, the internal mean is $1/4$ (sign in $[0, e^{-1/2}]$): a single $3/4$ link gives negative sign, any $1/2$ link gives zero sign, and the only remaining positive case is one $1/4$ link plus exterior $1/2$ (exterior sign $\le 2q$), giving product $\le \frac{1}{2}(2q) e^{-1/2}$. All three cases give even probability $< 0.57$.
\end{itemize}
Every numerical comparison is certified in \texttt{verifiers/verify\_exact\_cuts.py}.
\end{proof}

\subsection{Thirds: \texorpdfstring{$1.49975125$}{1.49975125} for \texorpdfstring{$1/3$}{1/3}-integral points}
\label{sec:thirds}

Let $x \in \SEP(n) \cap \frac{1}{3}\Z^E$, so $\delta \ge 2/3$ and $r = \frac{\delta}{2(2+\delta)} \ge \frac{1}{8}$. Every bundle mass $w$ and upward mass $U$ at a degree node is a multiple of $1/3$ strictly below $1$, hence lies in $\{1/3, 2/3\}$ (or $0$ for $U$).

Fix the parameters
\[
P := 0.0289, \qquad H := 0.01845, \qquad L := 0.013, \qquad q := 0.2, \qquad g_0 := 0.002.
\]
We assign reduction rate $P$ to all polygons (feasible since $P_0(0.2) > P$), rate $H$ to all three-child degree nodes ($m = 3$), and rate $L$ to all larger degree nodes ($m \ge 4$). No bundles are skipped: every bundle has $w \in \{1/3, 2/3\}$, so $\PEE(e) > 0.02 > H > L$ by \Cref{lem:discrete-common}(i).

\begin{lemma}[Three-child center-of-triangle orientation for thirds]
\label{lem:thirds-m3}
At a three-child degree node of a $1/3$-integral point, every horizontal bundle $e = uv$ has mass $2/3$ and every child has upward mass $2/3$. For every child $u$ and every real polygon split $(A, B)$ of $\delta(u)$, the oriented event that $N_A = N_B = 1$ and $N_{\delta(v)} = 2$ has probability at least $1/54 > H$.
\end{lemma}

\begin{proof}
The three horizontal bundles sum to $m - 1 = 2$ and each has mass $\le 2/3$, forcing all three bundles to have mass $2/3$, and hence $U_u = 2 - \frac{4}{3} = \frac{2}{3}$ at every child. Because the spanning tree on the three children drops one of the three bundles, the opposite bundle $vw$ is omitted (making $u$ the center of the sampled two-edge tree) with probability $1 - 2/3 = 1/3$.

Conditional on $u$ being the center, the two chosen horizontal bundles $uv$ and $uw$ pick their parallel labels independently. On a real polygon split $(A, B)$ of $\delta(u)$, the mass of each bundle on side $A$ is a multiple of $1/3$ in $\{0, 1/3, 2/3\}$, so the side-$A$ hit proportions $p_1, p_2$ lie in $\{0, 1/2, 1\}$. Since $U_u = 2/3 < 1$ and $x(A) = x(B) = 1$, $p_1$ and $p_2$ cannot both be $0$ and cannot both be $1$; thus their sum lies in $\{1/2, 1, 3/2\}$, and $p_1(1 - p_2) + (1 - p_1)p_2 \ge 1/2$. (If $u$ is not a polygon child, no split is needed and we simply use the tree event itself.)

Independently of the horizontal tree, the upward edges of $u$ (mass $2/3$) receive $0$ tree edges with probability at least $1 - 2/3 = 1/3$ by Markov's inequality. Conditional on zero upward hits at $u$, negative correlation and fixed total size imply that the upward count at $v$ (which has unconditional mean $2/3$) is a Bernoulli sum with mean $t \in [2/3, 4/3]$. By \Cref{lem:pb-atom1}, this upward count equals $1$ with probability $> 1/3$. On the intersection of these independent events, $N_A = N_B = 1$ and $N_{\delta(v)} = 1 + 1 = 2$, with total probability at least $\frac{1}{3} \cdot \frac{1}{2} \cdot \frac{1}{3} \cdot \frac{1}{3} = \frac{1}{54} > 0.01845 = H$.
\end{proof}

\begin{proposition}[Uniform horizontal saving for thirds]
\label{prop:thirds-saving}
Using full oriented rate $H$ on three-child degree nodes, subrate $0.0024$ (extended on even-even to $L$) on degree nodes with $m \ge 4$, and rate $P$ on polygons, every nonroot horizontal label of a $1/3$-integral point achieves expected saving at least $g_0 x_e = 0.002\, x_e$.
\end{proposition}

\begin{proof}
Set $d := 0.01632$. By \Cref{lem:discrete-inherited}, every upward unit into a degree child or a degree-parent polygon child costs at most $d$: for polygon owners, $0.564 P < d$; for degree owners (maximum rate $H$ and $t \in \{1/3, 2/3\}$), $\max(\frac{2}{3}, \frac{1 + e^{-2/3}}{2}) H < d$.

\emph{Degree Hall budgets:} At any degree node with $m \ge 3$ children, total upward mass is $2$. For any proper subset of $k$ children, the horizontal neighborhood has mass at least $k$ and total upward mass is at most $\frac{2}{3}k$ (since $U_u \le 2/3$). For all $m$ children, the horizontal neighborhood has mass $m - 1$ and total upward mass is $2$. Thus:
\begin{itemize}[leftmargin=2em]
    \item when $m = 3$, every horizontal bundle needs $H - d > 0.002 = g_0$ (since $\frac{2}{3}k \le k$ and $2 = m - 1$);
    \item when $m \ge 4$, the ratio of upward mass to horizontal neighborhood is at most $\max(\frac{2}{3}, \frac{2}{m - 1}) = \frac{2}{3}$, so $L - \frac{2}{3} d > 0.002 = g_0$ suffices.
\end{itemize}

\emph{Polygon budgets:}
\begin{itemize}[leftmargin=2em]
    \item If a polygon $S$ has a three-child degree parent ($U = 2/3$), its horizontal edges use full oriented rate $H$ (costing $H/2$ per unit on the $4/3$ horizontal units) and its $2/3$ upward units cost at most $d$ each, giving total payment $\frac{4}{3}(H/2) + \frac{2}{3}d = \frac{2}{3}(H + d) < P - g_0$.
    \item If $S$ has a degree parent with $m \ge 4$ ($U \in \{0, 1/3, 2/3\}$), \Cref{lem:discrete-common}(iii) gives horizontal payment at most $(2 - U)(L - 0.0012)$ plus upward payment $U d$. Checking the endpoints $U \in \{0, 2/3\}$ of this affine function verifies $(2 - U)(L - 0.0012) + U d \le P - g_0$.
    \item If $S$ has a polygon parent, an interior child pays at most $P/2 < P - g_0$. An end child has larger horizontal side mass $a \in \{2/3, 1\}$. For $a = 1$, $H_q(1) = q$, so the payment is at most $q P + \max(H, B(q) P) < P - g_0$. For $a = 2/3$, \Cref{lem:polygon-inherited}(ii)--(iii) gives horizontal term $H_q(2/3) P = \frac{2}{3}(\frac{4}{9} + \frac{q}{3}) P$; on the inherited mass ($1/3$ on the $h = 2/3$ side and $2/3$ on the $h = 1/3$ side), a higher degree owner costs at most $\frac{2}{3} H$ (via $\max(h, 1-h) = 2/3$) and a higher polygon owner costs at most $0.566 P$ (verified via $\frac{1}{2}(1 + \frac{1}{3} e^{-2(2/3 - q)}) < 0.566$ and $\frac{1}{2}(1 + \frac{1}{3}(1 - \frac{4}{3} + 2q)) < 0.566$). Together, $H_q(2/3) P + \max(\frac{2}{3} H, 0.566 P) < P - g_0$.
\end{itemize}
All inequalities are certified in \texttt{verifiers/verify\_exact\_cuts.py}.
\end{proof}

As shown in Section~\ref{sec:algorithm}, absorbing the $(1 - 2/n)$ root factor and precision error via $g_0(1 - g_0) > 0.00199 \cdot 1.00001$ yields $g = 0.00199$ and tour ratio
\[
\frac{3}{2} - \frac{0.00199}{8} \;=\; \frac{3}{2} - 0.00024875 \;=\; 1.49975125,
\]
establishing \Cref{thm:exact-cuts}(i).

\subsection{Quarters: \texorpdfstring{$1.4999911$}{1.4999911} for \texorpdfstring{$1/4$}{1/4}-integral points}
\label{sec:quarters}

Let $x \in \SEP(n) \cap \frac{1}{4}\Z^E$, so $\delta \ge 1/2$ and $r = \frac{\delta}{2(2+\delta)} \ge \frac{1}{10}$. (This includes all half-integral points, where $\delta \ge 1$ gives $r \ge 1/6$.) Every bundle mass $w$ lies in $\{1/4, 1/2, 3/4\}$, and every child upward mass $U$ lies in $\{0, 1/4, 1/2, 3/4\}$.

Fix the unit rate $p := 0.0045$ and dimensionless parameters
\[
s := 2.265, \qquad R := 1.34, \qquad q := 0.116, \qquad \theta := 0.04.
\]
We assign rate $s p$ to polygons (feasible since $P_0(0.116) > s p$), fully oriented rate $R p$ to three-child degree nodes ($m = 3$), and rate $p$ (using even-even alone) to all unskipped bundles of degree nodes with $m \ge 4$.

\paragraph{The $1/144$ center-of-triangle step for three-child quarter nodes.}
At a three-child degree node, the three bundle masses sum to $2$ and each is in $\{1/4, 1/2, 3/4\}$, so the unordered triple of bundle masses must be $\{1/2, 3/4, 3/4\}$. On the two $3/4$-bundles, \Cref{lem:discrete-common}(ii) already guarantees an oriented split event of probability $> 0.0069 > 0.00603 = R p$. For the single half-mass bundle,~\eqref{eq:three-count-discrete} vanishes (since $2a - 1 = 0$), so we establish a direct center-of-triangle lower bound of $1/144$.

\begin{lemma}[Center-of-triangle orientation for a three-child quarter half bundle]
\label{lem:quarter-144}
Let $e_1 = uv$ be the half-mass horizontal bundle ($w_1 = 1/2$) of a three-child degree node in a $1/4$-integral point, with third child $w$, so $x(uw) = x(vw) = 3/4$ and $U_u = U_v = 3/4$. For any real polygon split $(A, B)$ of $\delta(u)$, the oriented event that $N_A = N_B = 1$ and $N_{\delta(v)} = 2$ has probability at least
\[
\frac{1}{144} \;>\; 0.00694 \;>\; 0.00603 \;=\; R p.
\]
\end{lemma}

\begin{proof}
Because $e_3 = vw$ has mass $3/4$, the spanning tree on $\{u, v, w\}$ omits $e_3$ (making $u$ the center, selecting $e_1 = uv$ and $e_2 = uw$) with probability $1 - 3/4 = 1/4$.

Conditional on $u$ being the center, let $a_1 := x(e_1 \cap A) \in \{0, 1/4, 1/2\}$ and $a_2 := x(e_2 \cap A) \in \{0, 1/4, 1/2, 3/4\}$, so the side-$A$ hit proportions of the independent label choices on $e_1$ and $e_2$ are $p_1 = 2a_1 \in \{0, 1/2, 1\}$ and $p_2 = \frac{4}{3} a_2 \in \{0, 1/3, 2/3, 1\}$. Since $x(A) = x(B) = 1$ and $U_u = 3/4$, the horizontal mass $a_1 + a_2$ on side $A$ must satisfy $1/4 = 1 - U_u \le a_1 + a_2 \le 1$. (In particular, $e_1$ and $e_2$ cannot both lie completely on $A$ or completely on $B$.) Exhaustive checking over all $10$ feasible pairs $(a_1, a_2)$ gives
\[
p_1(1 - p_2) + (1 - p_1) p_2 \;\ge\; \frac{1}{3}
\]
(minimum $1/3$, attained for instance at $(a_1, a_2) = (0, 1/4)$ with $p_1 = 0, p_2 = 1/3$ and at $(1/2, 1/2)$ with $p_1 = 1, p_2 = 2/3$; verified across all $10$ feasible pairs in \texttt{verifiers/verify\_exact\_cuts.py}). Thus the two chosen horizontal labels hit opposite sides of $(A, B)$ with probability at least $1/3$.

Independently of the horizontal tree, the upward edges of $u$ (mass $U_u = 3/4$) receive $0$ tree edges with probability at least $1 - 3/4 = 1/4$ by Markov's inequality. Conditional on zero upward hits at $u$, negative correlation and fixed total size imply that the upward count at $v$ (unconditional mean $U_v = 3/4$) is a Bernoulli sum of mean $t \in [3/4, 3/2]$. By \Cref{lem:pb-atom1}, this upward count equals $1$ with probability $> 1/3$.

Combining these independent events gives $N_A = N_B = 1$ and $N_{\delta(v)} = 1 + 1 = 2$ with probability at least
\[
\frac{1}{4} \cdot \frac{1}{3} \cdot \frac{1}{4} \cdot \frac{1}{3} \;=\; \frac{1}{144} \;>\; 0.00694 \;>\; 0.00603 \;=\; R p. \qedhere
\]
\end{proof}

\paragraph{Quarter matching, high children, and the four-child exception.}
At degree nodes with $m \ge 4$ children, we skip a bundle $e$ if and only if $\PEE(e) < p = 0.0045$. By \Cref{lem:discrete-common}(i), every skipped bundle necessarily has mass $w = 1/2$.

\begin{lemma}[Quarter matching, high children, and no four-child skips]
\label{lem:quarter-matching}
At a degree node of a $1/4$-integral point:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item Every skipped bundle $e = uv$ ($\PEE(e) < 0.0045$) has $w = 1/2$, $L = [e, D] < 0.01$, $\Var N_D < 0.02$, and $U_u, U_v \le 1/2$. Skipped bundles form a matching.
    \item Call a child \emph{high} if it is incident to a skipped bundle and has $U = 1/2$. No two high children share an unskipped horizontal bundle, and every inherited upward unit at a high child sees that child odd with probability at most $0.52$.
    \item No degree node with $m = 3$ or $m = 4$ children contains a skipped bundle.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), let $e = uv$ be skipped, so $w = 1/2$ and $\tr(K[D]) = 3$. By~\eqref{eq:pee-identity}, $-F_D > 1 - 2(0.136) - 4(0.0045) > e^{-0.4}$, so the sum $m_* := \sum_i \min(\lambda_i, 1 - \lambda_i)$ on $K[D]$ satisfies $m_* < 0.2$. Because $\tr(K[D]) = 3$ and the nearest integers sum to an odd integer, they sum to $3$, so the total deficit $p_*$ on the three leading modes equals the tail trace $t_*$, giving $p_* = t_* = m_* / 2$. By~\eqref{eq:L-pt-bound} at $w = 1/2$, $L \le \frac{1}{2} p_* + \frac{1}{2} t_* = m_* / 2$.

At each star $\delta(u)$, the spectral measure at coordinate $e$ has mean $1/2$ and variance $L_u = [e, \delta(u) \setminus e]$, so the same variance decomposition as in \Cref{prop:matching-011} gives $r_u \ge \frac{1}{2} - 2 L_u$. When $F_{\delta(u)} < 0$, all residual eigenvalues are below $1/2$, so $-F_{\delta(u)} \le (1 - 2r_u) e^{-1} \le 4 L_u e^{-1}$ (and symmetrically for $v$). Summing over $u, v$ yields
\[
4\,\PEE(e) \;\ge\; 1 - e^{-2 m_*} - 4 L e^{-1} \;\ge\; 1 - e^{-2 m_*} - 2(0.368) m_*.
\]
Concavity and endpoint checks at $m_* = 0.02$ and $m_* = 0.20$ in \texttt{verifiers/verify\_exact\_cuts.py} force $m_* < 0.02$, hence $L < 0.01$ and $\Var N_D \le m_* < 0.02$. By the electrical comparison of \Cref{lem:three-terminal} (already strictly tighter than the $0.06$ bound in \Cref{prop:matching-011}), skipped bundles form a matching. Conditioning on $e \notin T$, the horizontal star of $u$ still contains at least one edge, so $(2 - U_u - 1/2) + L/(1/2) \ge 1$, giving $U_u \le 1/2 + 2L < 0.52$; on the quarter lattice, this forces $U_u \le 1/2$ (and symmetrically $U_v \le 1/2$).

For~(ii), let $u$ be a high child ($U_u = 1/2$ with incident skip $e$). Its horizontal star excluding $e$, $H_u' := \delta(u)_{\mathrm{hor}} \setminus e$, has unconditional mean $2 - 1/2 - 1/2 = 1$. Conditioned on $e \notin T$, $N_{H_u'} \ge 1$ almost surely and has mean $1 + 2 L_u < 1.02$, so $\Var(N_{H_u'} \mid e \notin T) \le \E[N_{H_u'} - 1 \mid e \notin T] < 0.02$ (for any integer variable $\ge 1$, every residual Bernoulli parameter beyond its unit mode sums to at most $0.02$). Passing back to the unconditioned law adds at most the mean shift $2L_u < 0.02$, giving $\Var(N_{H_u'}) < 0.04$. If two high children $u, v$ shared an unskipped bundle $f$ (of mass $w_f \in \{1/4, 1/2, 3/4\}$), then $H_u' \cap H_v' = \{f\}$ has variance $w_f(1 - w_f) \ge 3/16 = 0.1875$, whereas for any two sets $A, B$ in a projection determinantal process,
\begin{align*}
\Var(N_{A \cap B}) \;=\; [A \cap B, (A \cap B)^c]
&\;\le\; [A \cap B, A^c] + [A \cap B, B^c] \\
&\;\le\; \Var(N_A) + \Var(N_B) \;<\; 0.08 \;<\; 0.1875,
\end{align*}
a contradiction. Thus high children form an independent set in the usable horizontal graph. The full horizontal star $H_u = H_u' \cup \{e\}$ has parity expectation $F_{H_u} = \frac{1}{2}(F_{H_u'}^{\mathrm{out}} - F_{H_u'}^{\mathrm{in}})$. Because $N_{H_u'}$ is stochastically ordered between $e \notin T$ and $e \in T$ with mean difference $[e, H_u']/(1/4) = 4 L_u$, we have $|F_{H_u'}^{\mathrm{out}} - F_{H_u'}^{\mathrm{in}}| \le 2(4 L_u) = 8 L_u$, and hence $|F_{H_u}| \le 4 L_u < 0.04$. Since the horizontal star $H_u$ is independent of all upward edges of $u$, every inherited upward reduction sees $u$ odd with probability at most $(1 + 0.04)/2 = 0.52$.

For~(iii), $m = 3$ has no skips because the other two horizontal bundles both meet $e$ (so $L = 1/4 > 0.01$). Suppose $m = 4$ has a skipped bundle $e = uv$, and let $f = ab$ be the unique horizontal bundle disjoint from $e$. Then $w_e(1 - w_e) = 1/4 = [e, D] + [e, f] < 0.01 + [e, f]$, so $[e, f] > 0.24$. Since $[e, f] \le \Var(N_f) = w_f(1 - w_f)$ and $3/16 = 0.1875 < 0.24$, this forces $w_f = 1/2$. Also $[f, \{e, f\}^c] \le w_f(1 - w_f) - [e, f] < 0.01$, so $f$ also has transfer-current energy $< 0.01$ to its adjacent horizontal edges. Conditioning on $f \notin T$ at endpoints $a, b$ therefore gives $U_a, U_b \le 1/2$ by the exact same argument as in~(i). Since $U_u + U_v + U_a + U_b = 2$ and all four are $\le 1/2$, all four equal $1/2$. Hence each of the four horizontal stars excluding its own bundle in $\{e, f\}$ has variance $< 0.04$ (by the proof of~(ii), which used only $U = 1/2$ and energy $< 0.01$, not that $f$ itself failed the $\PEE$ test). By the intersection variance bound above, no horizontal edge can exist between $\{u, v\}$ and $\{a, b\}$, contradicting connectivity of the degree node.
\end{proof}

\begin{proposition}[Quarter repair budgets and centered saving]
\label{prop:quarter-budgets}
Under the quarter reduction parameters ($p = 0.0045$, $s = 2.265$, $R = 1.34$, $q = 0.116$, $\theta = 0.04$), every polygon horizontal unit saves at least $\theta p$, every degree node satisfies fractional Hall's inequalities with capacity $(1 - \theta) p w$ on each unskipped bundle, and every nonroot exact shore satisfies $-\E[s(\delta(S'))] \ge b := 0.04 p = 0.00018$.
\end{proposition}

\begin{proof}
Work in units of $p$. By \Cref{lem:discrete-inherited}, every upward unit into a degree child or degree-parent polygon child costs at most $0.57 s$ from a polygon ancestor and at most $\max(0.75, \frac{1 + e^{-1/2}}{2}) R < 0.57 s$ from a degree ancestor; thus each quarter-unit ($1/4$) of upward mass has demand at most $0.57 s / 4 < 0.323$. At a high child ($U = 1/2$), \Cref{lem:quarter-matching}(ii) lowers the upward demand to at most $0.52 s / 2 < 0.59$ (instead of $2 \cdot 0.323 = 0.646$).

\emph{Polygon budgets:} A polygon child of a polygon parent pays at most $s/2 < s - \theta$ (interior) or $0.34 s + \max(R, B(q) s) < s - \theta$ (end, since $H_{0.116}(a) < 0.34$ on $[1/2, 1]$). A polygon child of a degree parent with upward mass $U \in \{0, 1/4, 1/2, 3/4\}$ pays at most $(2 - U)\max(1, R/2) + 4 U (0.323) < s - \theta$ (checked at endpoints $U \in \{0, 3/4\}$; note that a three-child degree parent uses full oriented rate $R$, costing $R/2$ horizontally, while $m \ge 4$ costs at most $1$ horizontally).

\emph{Degree Hall budgets:} At $m = 3$, there are no skips (\Cref{lem:quarter-matching}(iii)) and every proper subset of $k$ children has upward mass at most $\frac{3}{4}k$ and horizontal neighborhood $\ge k$, while the full set has upward mass $2$ and neighborhood $2$; hence $4(0.323) + \theta < R$ suffices.

At $m \ge 4$, give each unskipped bundle capacity $(1 - \theta) w = 0.96 w$.
\begin{itemize}[leftmargin=2em]
    \item \emph{All $m$ children or $m - 1$ children:} The original horizontal neighborhood has mass $m - 1$. Omitting skipped bundles costs at most $0.5 \lfloor m/2 \rfloor$ for $m \ge 5$ and $0$ for $m = 4$ (by \Cref{lem:quarter-matching}(iii)). For every $m \ge 4$, $0.96(m - 1 - \frac{1}{2}\lfloor m/2 \rfloor \ind_{m \ge 5}) \ge 8(0.323)$ covers the maximum total demand of all children (checked for $m = 4, \dots, 8$ and trivial for $m \ge 9$).
    \item \emph{Subset $W$ of $k$ children with $|W^c| \ge 2$:} Because $W^c$ has size $m - k \ge 2$, the cut slack on $W^c$ gives $x_H(E(W^c)) \le m - k - 1 - 1/4$ (since $x(\delta(W^c)) \ge 5/2$), so the original horizontal neighborhood of $W$ has mass at least $k + 1/4$ (for $k \ge 2$). If $k \ge 7$, even subtracting $k/2$ for skips leaves usable mass at least $k/2 + 1/4 \ge 7/2$, and $0.96(7/2) > 8(0.323)$ covers all demand.
    \item \emph{Subset $W$ of $1 \le k \le 6$ children with $|W^c| \ge 2$:} Represent $W$ by the multiset of pairs $(i_u, b_u)$ where $U_u = i_u / 4$ ($i_u \in \{0, 1, 2, 3\}$) and $b_u \in \{0, 1\}$ indicates an incident skip (forbidding $b_u = 1$ when $i_u = 3$ by \Cref{lem:quarter-matching}(i)), with $u := \frac{1}{4}\sum i_u \le 2$. Let $\ell := \sum b_u$, $a := \sum \ind_{i_u = 2, b_u = 1}$ (number of high children in $W$), and $H := 2k - u - \ell/2$ (sum of usable horizontal degrees of $W$). The usable horizontal neighborhood mass of $W$ is at least
    \[
    M(W) \;:=\; \max\!\left\{\frac{H}{2},\;\; a,\;\; H - \frac{3}{8}\bigl(k(k - 1) - a(a - 1)\bigr),\;\; \ind_{k \ge 2}\left(k + \frac{1}{4} - \frac{\ell}{2}\right) + \ind_{k = 1} H\right\}.
    \]
    Here $H/2$ counts each internal bundle twice and each boundary bundle once; $a$ holds because the $a$ high children each have usable horizontal degree $1$ and form an independent set in the usable graph (\Cref{lem:quarter-matching}(ii)), so their usable stars are pairwise disjoint; the third term subtracts at most $3/4$ for each of the at most $\frac{1}{2}(k(k-1) - a(a-1))$ usable pairs inside $W$ not both high (since every bundle has mass $\le 3/4$); and the fourth term subtracts at most $\ell/2$ from $k + 1/4$ (for $k \ge 2$). The total demand of $W$ is $D(W) = \sum_{u \in W} (0.59 \cdot \ind_{i_u = 2, b_u = 1} + 0.323 i_u \cdot \ind_{\neg(i_u = 2, b_u = 1)})$. Exhaustive exact rational evaluation across all $1{,}220$ feasible multisets in \texttt{verifiers/verify\_exact\_cuts.py} confirms $\max_W D(W)/M(W) = \frac{2149}{2250} < 0.96 = 1 - \theta$.
\end{itemize}
Finally, every degree child has at least $1$ usable horizontal unit (since $2 - U - w_{\mathrm{skip}} \ge 2 - 1/2 - 1/2 = 1$ when skipped, and $2 - U \ge 5/4 > 1$ when unskipped), and every proper polygon interval has a horizontal unit link. Thus $-\E[s(\delta(S'))] \ge 0.04 p = b$ on every nonroot exact shore.
\end{proof}

By \Cref{lem:centering}(ii), $b = 0.04 p = 0.00018$ gives $\frac{b}{2 + b} > 0.000089 \cdot 1.00001$, yielding $g = 0.000089$ after Section~\ref{sec:algorithm}'s precision reserve and tour ratio
\[
\frac{3}{2} - \frac{0.000089}{10} \;=\; \frac{3}{2} - 0.0000089 \;=\; 1.4999911
\]
for all $1/4$-integral points (and saving $0.000089 / 6$ on half-integral points at $\delta = 1$), proving \Cref{thm:exact-cuts}(ii).

\subsection{General \texorpdfstring{$\delta$}{delta}-gapped points and summary of rates}
\label{sec:general-rates}

For an arbitrary $\delta$-gapped subtour point ($\delta > 0$), \Cref{prop:general-budgets} and \Cref{lem:centering}(ii) yield
\begin{gather*}
b \;=\; 0.992\,\theta p \;=\; 0.992 \times 0.00084 \times 7.4 \times 10^{-7}, \\
\frac{b}{2 + b} \;=\; \frac{24087}{78125000024087} \;>\; 3.05 \times 10^{-10} \cdot 1.00001.
\end{gather*}
Hence after the deterministic approximation reserve of Section~\ref{sec:algorithm}, we obtain $g = 3.05 \times 10^{-10}$ and tour saving
\[
r g \;=\; \frac{\delta}{2(2+\delta)} \cdot 3.05 \times 10^{-10} \;=\; 1.525 \times 10^{-10} \cdot \frac{\delta}{2 + \delta}.
\]
For any $1/k$-integral point $x \in \SEP(n) \cap \frac{1}{k}\Z^E$ ($k \ge 2$), $k x(\delta(S)) = 2k|S| - 2k x(E(S))$ is even for every $S \subset V$, so $\delta \ge 2/k$, giving $\frac{\delta}{2(2 + \delta)} \ge \frac{1}{2(k + 1)}$ and tour saving at least $\frac{1.525 \times 10^{-10}}{k + 1}$. This completes all rate bounds of \Cref{thm:exact-cuts}, summarized in \Cref{tab:rates}.

\begin{table}[t]
\centering
\caption{Rounding rates in \Cref{thm:exact-cuts}, valid at every nesting depth.}
\label{tab:rates}
\small
\begin{tabular}{@{}lrrl@{}}
\toprule
Domain & Raw saving & Certified $g$ & Tour saving below $3/2$ \\
\midrule
General $\delta$-gapped ($\delta > 0$) & $b = 0.992\,\theta p$ & $3.05 \times 10^{-10}$ & $1.525 \times 10^{-10}\,\delta/(2+\delta)$ \\
Every $1/k$-integral point ($k \ge 2$) & $b = 0.992\,\theta p$ & $3.05 \times 10^{-10}$ & $1.525 \times 10^{-10}/(k+1)$ \\
Quarters ($1/4$-integral, $\delta = 1/2$) & $b = 0.04 p$ & $0.000089$ & $0.0000089$ (ratio $1.4999911$) \\
Halves ($1/2$-integral, $\delta = 1$) & $b = 0.04 p$ & $0.000089$ & $0.000089 / 6$ \\
Thirds ($1/3$-integral, $\delta = 2/3$) & $g_0 = 0.002$ & $0.00199$ & $0.00024875$ (ratio $1.49975125$) \\
Polygon-only hierarchy ($\delta > 0$) & $g_0 = 0.00218$ & $0.00217$ & $0.001085\,\delta/(2+\delta)$ \\
\bottomrule
\end{tabular}
\end{table}

%% file: sections/sec6_algorithm.tex
\section{Deterministic Polynomial-Time Algorithm}
\label{sec:algorithm}

The existence proofs in Sections~\ref{sec:exact-cuts} and~\ref{sec:explicit-rates} use ideal real maximum-entropy weights, auxiliary coins for thinning and polygon flow selection, and fractional Hall transport coefficients. None of these needs to be computed. For a fixed tree $T$, the comparison cost is an affine function of polynomially many count statistics of $T$. It is therefore enough to find a small set of trees whose average statistics match those of a rational approximation to the ideal law; one of them must cost no more than the average. This gives a deterministic polynomial-time algorithm in rational arithmetic and completes the proof of \Cref{thm:exact-cuts}.

\subsection{Exact-shore enumeration and common-refined split labels}
\label{sec:alg-cactus}

Given rational $x \in \SEP(n)$ and metric $c : E \to \Q_{\ge 0}$, first select a root $o \in V$ minimizing $\sum_{e \in \delta(o)} c_e x_e$ (breaking ties by vertex index). To enumerate all exact shores $S \subseteq R = V \setminus \{o\}$ deterministically in polynomial time, branch sequentially on vertex membership while fixing $o$ outside and fixing a designated least vertex inside $S$ (iterating over the $n - 1$ choices for that least inside vertex to avoid empty shores). At any partial assignment $(S_{\mathrm{in}}, S_{\mathrm{out}})$, contract $S_{\mathrm{in}}$ to a source and $S_{\mathrm{out}}$ to a sink and compute a minimum $s$--$t$ cut; prune the branch whenever this minimum cut exceeds $2$. Because the cactus of minimum cuts contains $O(n^2)$ exact shores~\cite{DinitsKarzanovLomonosov1976}, the pruned search tree has $O(n^3)$ nodes and outputs all exact shores deterministically in polynomial time.

Testing pairwise crossing among exact shores immediately identifies all critical sets, their laminar parent-child hierarchy, and the partition into polygon nodes (with ordered links and exterior groups $A, B$) and degree nodes (with horizontal bundles). At each degree child $u$, deterministically compute all proper critical descendants $z \subsetneq u$ with overlap $x(\delta(z) \cap \delta(u)) \ge 1 - \lambda$, assemble the at most two maximal chains, complete the unit groups $A, B$ in input edge order (introducing at most one breakpoint per child to reach mass $1$), and mark the forbidden regions outside the smallest relevant overlaps. At each original edge $e \in E$, take the common refinement of all finitely many mass breakpoints introduced across all its ancestor nodes (splitting root attachments identically). Each original edge receives $O(n)$ breakpoints, so the total number $M$ of refined labels is polynomial in $n$.

\subsection{Finite-feature representation of the comparison expectation}
\label{sec:alg-features}

Let $\mathcal{F}$ be the collection of subsets of the $M$ refined labels consisting of: all individual refined labels, all critical-set boundaries $\delta(S)$, all polygon exterior sides $A, B$, and all degree split groups and forbidden mark unions. Clearly $|\mathcal{F}| = \mathrm{poly}(n)$.

Define the \emph{feature vector} $\phi(T) \in \{0, 1\}^D$ of a sampled spanning multigraph $T$ to consist of all joint count indicators
\[
\ind\bigl(|T \cap F_1| = c_1,\; \dots,\; |T \cap F_k| = c_k\bigr)
\]
for every tuple of $1 \le k \le 8$ sets $F_1, \dots, F_k \in \mathcal{F}$ and integer counts $0 \le c_1, \dots, c_k \le n$ (or even/odd parity indicators, which are finite sums of exact count indicators). Because $k \le 8$ is fixed, the feature dimension $D$ is polynomial in $n$.

\begin{lemma}[Linearity of comparison cost in $\phi(T)$]
\label{lem:feature-linear}
In every regime of Sections~\ref{sec:exact-cuts} and~\ref{sec:explicit-rates}, let $\tilde{w}(T)$ be the nonnegative odd-exact-cut cover constructed from the ideal law $\mu$ using the enlarged subadditive polygon payments bounded in \Cref{prop:polygon-only,prop:general-budgets,prop:thirds-saving,prop:quarter-budgets}. Taking the conditional expectation over auxiliary thinning and flow coins (holding $T$ fixed), the comparison cost
\[
\psi(T) \;:=\; \E_{\mathrm{aux}}\Bigl[c(T) + c \cdot \Bigl(\Bigl(\frac{1}{2} - r\Bigr)x + r\,\tilde{w}(T)\Bigr)\;\Big|\; T\Bigr]
\]
is an affine function of $\phi(T)$: there exist fixed real coefficients $\alpha_0 \in \R$ and $\alpha \in \R^D$ (determined by the ideal law $\mu$, the flows, and the Hall allocations, but not by $T$) such that $\psi(T) = \alpha_0 + \alpha \cdot \phi(T)$ for every spanning multigraph $T$, and $|\psi(T)| \le 100 n^2 C$ pointwise.
\end{lemma}

\begin{proof}
Check every constituent of $\tilde{w}(T)$:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Tree cost and centering constants:} $c(T)$ is linear in single-label indicators ($k = 1$), and $\E_\mu[\tilde{s}]$ is a constant absorbed into $\alpha_0$.
    \item \emph{Degree raw reductions:} Every oriented degree event tests either two boundary parities ($2$ sets), two split counts plus one mark count plus the opposite boundary count ($4$ sets), or a synchronized pair of two side parities and two neighbor boundary parities ($4$ sets). A partial subrate (as in thirds) is a linear combination of the split indicator and the even-even indicator. Conditional on $T$, the auxiliary thinning coins multiply each indicator by a fixed scalar in $[0, 1]$.
    \item \emph{Polygon raw reductions:} On a polygon $S$, accepting a pair $(i, j) \in A \times B$ in \Cref{lem:polygon-flow} multiplies the joint indicator of $\{N_A = 1, N_B = 1, i \in T, j \in T\}$ ($4$ sets) by the fixed scalar $f_{ij} / p_{ij}$. Summing over $(i, j)$ expresses $\E_{\mathrm{aux}}[\rho_\ell \mid T]$ as a linear combination of $4$-set count indicators.
    \item \emph{Degree payments:} A child $u$'s payment multiplies an ancestor's raw reduction (at most $4$ sets) by the single indicator $\ind_{N_{\delta(u)} \text{ odd}}$ ($1$ set) and a fixed Hall transport proportion, using at most $5 \le 8$ sets.
    \item \emph{Enlarged polygon payments:} In every polygon proof, the maximum $I_S(T)$ in~\eqref{eq:polygon-payment} was upper-bounded pointwise by a sum of separate terms $\tilde{I}_S(T)$: each inherited ancestor label's reduction (at most $4$ sets) multiplied by one side parity ($1$ set, total $\le 5$ sets); the polygon parent's horizontal portion determined by its event ($4$ sets) and the two current side parities ($2$ sets, total $\le 6$ sets); and any synchronized opposite-exception pair determined by its single indicator ($4$ sets) and the two side parities ($2$ sets, total $\le 6$ sets). Other horizontal contributions are separated by label and side parity ($\le 5$ sets). Replacing $I_S$ by $\tilde{I}_S$ preserves pointwise odd-cut coverage and satisfies the proved expectation bounds, so no expected maximum is replaced by a maximum of expectations.
\end{enumerate}
For the magnitude bound, recall that $c_e \le C/2$ for every edge (\Cref{lem:metric-edge-bound}). Since $T$ has $n$ edges, $c(T) \le nC/2$. The payment on a polygon label $\ell$ is at most $2x_\ell$, because the exterior groups $A$ and $B$ have total mass $2$; over all polygon labels this costs at most $2C$. The payments made at one degree node have total mass at most $2$, the exterior mass of that node, and so cost at most $C$; there are at most $n$ degree nodes. As $0 \le \rho_\ell \le x_\ell$, the vector $x + \tilde{s}(T)$ is nonnegative and costs at most $(n + 3)C$. Centering adds $-\E_\mu[\tilde{s}] \le x$, at cost at most $C$, and divides by a number at least $1$. Hence $0 \le \psi(T) \le \frac{n}{2}C + \frac{1}{2}C + \frac{1}{2}(n + 4)C \le 100 n^2 C$.
\end{proof}

\subsection{Rational multi-block approximation and total variation}
\label{sec:alg-tv}

Let $\mu$ denote the ideal split-root product-weight law on the $M$ refined labels (with exact marginals $x'$). Set the rational tolerance
\[
\tau \;:=\; \frac{1}{10^{10} M^2 n^3}.
\]
On each polygon link block and each root-attachment block, the ideal rank-one sampling probabilities are already exact rational numbers proportional to $x'$. On each degree-node horizontal tree block, apply the multiplicative weight-scaling loop of \Cref{thm:rational-approx}(i) with tolerance $\tau$ (starting from all weights $1$, updating $w_i \leftarrow w_i(1 + v_i / 4)$ where $v_i$ is $x'_i - p_i$ rounded toward zero to a multiple of $\tau / 2$). The potential argument of \Cref{thm:rational-approx}(i) works for every tolerance $\tau$ and gives at most $\lceil 64 M \log 2 / (3\tau^2) \rceil = O(M^5 n^6)$ iterations per degree block, producing positive rational weights of polynomial bit length defining a rational multi-block product-weight law $\nu$ whose marginals $p(\nu)$ satisfy $\|p(\nu) - x'\|_\infty \le \tau$.

\begin{lemma}[Total variation bound via nested prefix tilts]
\label{lem:tv-bound}
The total variation distance between the rational law $\nu$ and the ideal law $\mu$ satisfies
\[
d_{\mathrm{TV}}(\nu, \mu) \;\le\; M^2 \tau \;=\; \frac{1}{10^{10} n^3}.
\]
\end{lemma}

\begin{proof}
Order the $M$ refined labels so that the log weight ratios $\eta_i := \log(w_i^{(\nu)} / w_i^{(\mu)})$ are nonincreasing: $\eta_1 \ge \eta_2 \ge \dots \ge \eta_M$. (The ordering is used only in the analysis.) Multiplying all weights in a block by a common positive factor leaves the law unchanged, so transforming $\mu$ into $\nu$ is achieved by a sequence of $M - 1$ nonnegative exponential tilts $\theta_k := \eta_k - \eta_{k+1} \ge 0$ applied successively to the nested prefixes $P_k := \{1, \dots, k\}$ ($k = 1, \dots, M - 1$), producing intermediate product-weight laws $\mu = \mu_0, \mu_1, \dots, \mu_{M-1} = \nu$.

At step $k$, $\mu_k$ is obtained from $\mu_{k-1}$ by tilting the integer count $N_k := |T \cap P_k|$ by $e^{\theta_k N_k}$ ($\theta_k \ge 0$). Because the likelihood ratio $d\mu_k / d\mu_{k-1}$ depends only on $N_k$ and is nondecreasing in $N_k$, the total variation distance $d_{\mathrm{TV}}(\mu_k, \mu_{k-1})$ equals the total variation distance between the laws of $N_k$ under $\mu_k$ and $\mu_{k-1}$. For any two integer-valued laws ordered by monotone likelihood ratio (hence stochastically ordered),
\begin{align*}
d_{\mathrm{TV}}\bigl(N_k^{(\mu_k)}, N_k^{(\mu_{k-1})}\bigr)
&\;=\; \max_{t \in \Z} \Bigl(\Prb_{\mu_k}(N_k \ge t) - \Prb_{\mu_{k-1}}(N_k \ge t)\Bigr) \\
&\;\le\; \sum_{t \in \Z} \Bigl(\Prb_{\mu_k}(N_k \ge t) - \Prb_{\mu_{k-1}}(N_k \ge t)\Bigr)
\;=\; \E_{\mu_k}[N_k] - \E_{\mu_{k-1}}[N_k].
\end{align*}
Moreover, as shown in the proof of \Cref{lem:prefix-capacity}(i), for every $j$ and every step $k$, $\Cov(N_j, N_k) \ge 0$ along every positive tilt because the prefixes $P_j, P_k$ are nested and block sizes are fixed. Hence $\E_{\mu_m}[N_k]$ is nondecreasing in $m$ for every $k$. Summing over $k = 1, \dots, M - 1$ gives
\[
d_{\mathrm{TV}}(\nu, \mu) \;\le\; \sum_{k=1}^{M-1} \bigl(\E_{\mu_k}[N_k] - \E_{\mu_{k-1}}[N_k]\bigr) \;\le\; \sum_{k=1}^{M-1} \bigl(\E_\nu[N_k] - \E_\mu[N_k]\bigr) \;\le\; \sum_{k=1}^{M-1} k \tau \;\le\; M^2 \tau. \qedhere
\]
\end{proof}

\subsection{Support compression and error absorption}
\label{sec:alg-compress}

It remains to find polynomially many spanning multigraphs whose convex combination has the same feature vector $\E_\nu[\phi(T)] \in \Q^D$ as the rational law $\nu$.

\begin{theorem}[Deterministic polynomial-time tour construction]
\label{thm:alg-main}
There is a deterministic polynomial-time algorithm that outputs a TSP tour of cost at most $\bigl(\frac{3}{2} - r g\bigr) C$ in each regime of \Cref{thm:exact-cuts}.
\end{theorem}

\begin{proof}
Let $\sigma := r g$ be the target fractional saving below $3/2$. First compute the baseline MST-plus-matching tour~\eqref{eq:baseline}, which costs at most $(3/2 - 1/n) C$. If $\sigma \le 1/n$, return the baseline tour immediately.

Assume henceforth that $\sigma > 1/n$, which implies $2/n < 2 r g \le g$ (since $r = \frac{\delta}{2(2+\delta)} < 1/2$). In the uncentered regimes (thirds and polygon-only, \Cref{lem:centering}(i)), the ideal law $\mu$ therefore retains at least $g_0(1 - 2/n) > g_0(1 - g) > 1.00001\, g$ (certified in \texttt{verifiers/verify\_exact\_cuts.py}). In the centered regimes (quarters and general $\delta$-gapped, \Cref{lem:centering}(ii)), the ideal law achieves $\frac{b}{2 + b} > 1.00001\, g$ directly. Thus in all four regimes, the ideal comparison expectation satisfies
\[
\E_\mu[\psi(T)] \;\le\; \left(\frac{3}{2} - 1.00001\,\sigma\right) C.
\]
By \Cref{lem:feature-linear} and \Cref{lem:tv-bound}, passing from $\mu$ to the rational law $\nu$ shifts the expectation by at most
\[
\bigl|\E_\nu[\psi(T)] - \E_\mu[\psi(T)]\bigr| \;\le\; 2\, d_{\mathrm{TV}}(\nu, \mu) \cdot 100 n^2 C \;\le\; \frac{200}{10^{10} n}\, C \;=\; \frac{2 \cdot 10^{-8}}{n}\, C \;<\; 10^{-5} \sigma C,
\]
since $1/n < \sigma$ and $2 \cdot 10^{-8} < 10^{-5}$. Consequently, $\E_\nu[\psi(T)] \le (\frac{3}{2} - \sigma) C$.

To extract a single spanning multigraph $T^*$ with $\psi(T^*) \le \E_\nu[\psi(T)]$ without ever knowing the coefficients $\alpha_0, \alpha$ of $\psi$, compute first the exact rational target vector $v^* := \E_\nu[\phi(T)] \in \Q^D$. For any partial assignment $(I, O)$ of contracted and deleted labels across the independent blocks, and any tuple of $k \le 8$ sets $F_1, \dots, F_k \in \mathcal{F}$, we compute the exact rational conditional joint count probabilities by introducing formal indeterminates $z_1, \dots, z_k$, multiplying each surviving edge's rational weight by $\prod_{j: e \in F_j} z_j$, taking the product of block Laplacian determinants (or rank-one linear sums) at $(n + 1)^k$ rational grid points, and applying exact multivariate Lagrange interpolation (tracking fixed counts from $I$). Because $k \le 8$ is constant, each conditional feature vector $v(I, O) := \E_\nu[\phi(T) \mid I \subseteq T,\; O \cap T = \emptyset] \in \Q^D$ is computed in deterministic polynomial time with polynomially bounded bit length (denominators divide the block partition functions).

Now run iterative support compression over the $M$ refined labels $\ell_1, \dots, \ell_M$. Maintain a set $\mathcal{B}$ of at most $D + 1$ active partial assignments $(I, O)$ whose conditional feature vectors $v(I, O)$ contain $v^*$ in their convex hull (initially $\mathcal{B} = \{(\emptyset, \emptyset)\}$ with weight $1$). At step $t = 1, \dots, M$, replace each active branch $(I, O) \in \mathcal{B}$ by its at most two positive-probability child branches $(I \cup \{\ell_t\}, O)$ and $(I, O \cup \{\ell_t\})$. By the law of total expectation, $v^*$ remains in the convex hull of the at most $2(D + 1)$ child vectors. Using exact rational linear programming / Carath\'eodory pivoting (Gaussian elimination on a $(D + 1) \times (2D + 2)$ matrix), reduce the convex combination to a basic feasible solution supported on at most $D + 1$ child branches. Because each basic feasible solution is computed fresh from the current conditional vectors and the fixed target $v^*$, rational bit lengths never grow recursively across the $M$ steps.

After step $M$, every active branch in $\mathcal{B}$ is a complete spanning multigraph $T_i$ ($i = 1, \dots, s \le D + 1$) with rational weights $\lambda_i \ge 0$, $\sum_i \lambda_i = 1$, satisfying $\sum_i \lambda_i \phi(T_i) = v^* = \E_\nu[\phi(T)]$. By linearity of $\psi$ (\Cref{lem:feature-linear}),
\[
\min_{1 \le i \le s} \Bigl(c(T_i) + c(J^*(T_i))\Bigr) \;\le\; \min_{1 \le i \le s} \psi(T_i) \;\le\; \sum_{i=1}^s \lambda_i \psi(T_i) \;=\; \E_\nu[\psi(T)] \;\le\; \left(\frac{3}{2} - \sigma\right) C.
\]
Finally, compute a minimum-weight $O(T_i)$-join $J^*(T_i)$ via Edmonds' algorithm~\cite{Edmonds1965,EdmondsJohnson1973} for each of the at most $D + 1$ completed multigraphs $T_i$, shortcut each Eulerian multigraph $T_i \cup J^*(T_i)$, and return the cheapest tour (also comparing against the baseline tour). Every step runs in deterministic polynomial time in $n$ and the bit length of $(x, c)$ (with no dependence on $1/\delta$), completing the proof of \Cref{thm:exact-cuts}.
\end{proof}

%% file: sections/sec7_limits.tex
\section{Limits of the Method}
\label{sec:limits}

The proofs above average parity over stars or skip a matching of bad bundles, and they round $x$ directly. This section shows why two simpler plans fail: a parity bound on every single edge (\Cref{thm:prism-obstruction}), and a lossless passage through half-integral points (\Cref{thm:gamma-half}). It also proves the sign property of vertex potentials (\Cref{prop:metric-potentials}). Open problems, declarations, and the list of verification programs follow.

\subsection{The subdivided triangular prism obstruction: Proof of \texorpdfstring{\Cref{thm:prism-obstruction}}{Theorem 1.4}}
\label{sec:prism}

If one keeps only the projection-matrix constraints and forgets the graph, $\PEE(e) = 0$ is already attained at $n = 41$. Take $q = 40/41$, $p = 2q - 3/2$ (so $x_e = p/q = 37/80$), and index $D = \delta(\{u, v\})$ by four coordinates $U_1, U_2, V_1, V_2$. Let $K[D]$ be the rank-$3$ orthogonal projection onto $\mathrm{span}\{e_{U_1}, e_{V_1}, (e_{U_2} + e_{V_2})/\sqrt{2}\}$, coupled to $e$ via $k = 0$ (checked in \texttt{verifiers/verify\_atoms.py}). Then each star has trace $2q$ and $F_{\delta(u)} = F_{\delta(v)} = 0$, while $K[D]$ has eigenvalues $(1, 1, 1, 0)$, giving $F_D = -1$ and $\PEE(e) = 0$. The subdivided triangular prism approaches the same spectrum inside $\SEP(n)$.

Fix $n \ge 6$. Define a graph on six base vertices $\{u, v, a, b, s, t\}$ together with $n - 6$ internal vertices forming a path $P_{st}$ from $s$ to $t$ of length $L := n - 5$. Define $x \in [0, 1]^E$ by assigning weight $1/2$ to each of the six edges of the two triangles $uvt$ and $abs$, and weight $1$ to the two matching edges $ua, vb$ and to every edge of $P_{st}$. Every vertex has weighted degree $2$, the support is simple, and every proper cut has value at least $2$ (a cut splitting both triangles costs at least $2$; splitting one triangle costs $1$ inside plus at least $1$ on $\{ua, vb, P_{st}\}$; separating the two triangles costs $3$; isolating an internal subpath of $P_{st}$ costs $2$). Thus $x \in \SEP(n)$ with $x_{uv} = 1/2$.

\begin{proof}[Proof of \Cref{thm:prism-obstruction}]
Let $T$ be any random spanning tree with edge marginals $z = qx$, where $q = (n-1)/n$. Define three events:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item $E_1$: at least one of $ua, vb$ is absent from $T$. By the union bound, $\Prb(E_1) \le 2(1 - q) = \frac{2}{n}$.
    \item $E_2$: the path $P_{st}$ is completely intact ($P_{st} \subseteq T$). Since $T$ is connected, $P_{st}$ can miss at most one edge, so $\Prb(P_{st} \text{ broken}) = \E[|P_{st} \setminus T|] = L(1 - q) = \frac{n - 5}{n}$ and $\Prb(E_2) = \frac{5}{n}$.
    \item $E_3$: letting $N := |T \cap \{uv, ab\}|$, the event $N \ne 1$. We have $\E[N] = q = 1 - \frac{1}{n}$, and $\{N = 2\} \subseteq E_1$ (otherwise $u, v, a, b$ contain a $4$-cycle), so $\Prb(N = 0) = \frac{1}{n} + \Prb(N = 2) \le \frac{3}{n}$ and $\Prb(E_1 \cup \{N \ne 1\}) = \Prb(E_1 \cup \{N = 0\}) \le \frac{5}{n}$.
\end{enumerate}
Outside $E_1 \cup E_2 \cup \{N = 0\}$, both $ua, vb$ lie in $T$, $P_{st}$ has a single missing edge, and $N = 1$. Removing the two pendant fragments of $P_{st}$ leaves a spanning tree on $\{u, v, a, b, s, t\}$ containing $ua, vb$, one edge of $\{uv, ab\}$, and hence exactly one spoke in $\{ut, vt\}$ and one spoke in $\{as, bs\}$. Consequently, one of $u, v$ receives the single spoke to $t$ and the other does not, forcing $\deg_T(u)$ and $\deg_T(v)$ to have opposite parity. Thus
\[
\PEE(uv) \;\le\; \Prb(E_1) + \Prb(N = 0) + \Prb(E_2) \;\le\; \frac{2}{n} + \frac{3}{n} + \frac{5}{n} \;=\; \frac{10}{n},
\]
proving~(i).

For~(ii), the unique maximum-entropy law $\mu_z$ is invariant under the automorphism swapping the two triangles ($u \leftrightarrow a$, $v \leftrightarrow b$, $t \leftrightarrow s$, reversing $P_{st}$). On $E_2 \setminus (E_1 \cup \{N = 0\})$, the reduced tree on $\{u, v, a, b, s, t\}$ uses exactly one spoke from $\{ut, vt, as, bs\}$; only when that spoke lies in $\{as, bs\}$ can $u, v$ have the same parity, which by symmetry has probability at most $\frac{1}{2}\Prb(E_2) = \frac{5}{2n}$. Hence $\PEE(uv) \le \frac{2}{n} + \frac{3}{n} + \frac{5}{2n} = \frac{15}{2n}$. As $n \to \infty$, on the complement of the $O(1/n)$ exception events we have $|T \cap D| = 3$ and $|T \cap \{ut, vt\}| = 1$. Since $1 - p = 1 - q/2 \ge 1/2$, conditioned on $uv \notin T$ the four-dimensional block $K_{\mathrm{out}}[D]$ (which always has $\mu_1 = \mu_2 = 1$) has trace tending to $3$ and $\Prb_{\mathrm{out}}(|T \cap D| = 4) \to 0$, forcing $\mu_3 \to 1$. Similarly, $F_D = 2\Prb(|T \cap D| \text{ even}) - 1 \to -1$. For the energy fraction $\alpha_D := \|K[D, uv]\|_2^2 / (p(1 - p))$, each unit edge $f \in \{ua, vb\}$ has $\sum_{j \ne f} K_{fj}^2 = q(1 - q) = O(1/n)$, while $\Var(\ind_{ut} + \ind_{vt}) \to 0$ implies $K_{ut, uv}^2 + K_{vt, uv}^2 = -\Cov(\ind_{ut} + \ind_{vt}, \ind_{uv}) \to 0$ by Cauchy--Schwarz; hence $\alpha_D \to 0$.

Finally, mixing $x$ with the uniform complete-graph point $U_{ij} = 2/(n-1)$ in proportion $\epsilon = n^{-3}$ gives a $(2 + \delta_n)$-atom $x' = (1 - \epsilon)x + \epsilon U$ with strictly positive conductances on all of $K_n$. Letting $Z$ count selected non-prism edges and $G$ count missing edges on $P_{st}$ under $\mu_{qx'}$, we have $\E[Z] \le \epsilon q n = O(n^{-2})$, $\E[G] = \frac{n-5}{n} + O(n^{-2})$, and $G \le 1 + Z$ deterministically, so $\Prb(G = 0) \le \E[1 - G + Z] = O(1/n)$. Repeating the union bound gives $\PEE(uv) = O(1/n) \to 0$ and $\det(I - 2 K_{qx'}[D]) \to -1$.
\end{proof}

Collapsing $P_{st}$ into a single effective edge of conductance $l$ gives an exact algebraic solution for $\mu_z$ in $\Q[r]$, where $r > 0$ is the unique positive root of $3(n-1)r^2 + (n^2 - 9)r - 6(n+1) = 0$, with $h = r + \frac{n+1}{2}$ on $ua, vb$, $r$ on the four spokes, $1$ on $uv, ab$, and $l = \frac{10hr}{(n-5)(2h+r)}$. \Cref{tab:prism-witnesses} records certified values checked over all $75$ reduced spanning trees in \texttt{verifiers/verify\_atoms.py}.

\begin{table}[t]
\centering
\caption{Certified exact values (truncated down to six decimals) for the subdivided triangular prism under $\mu_z$, verified in $\Q[r]$ by \texttt{verifiers/verify\_atoms.py}.}
\label{tab:prism-witnesses}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$n$ & $\alpha_D$ & $\mu_3$ & $\PEE^{\mathrm{out}}$ & $P_{\mathrm{OO}}^{\mathrm{in}}$ & $\PEE$ \\
\midrule
$20$ & $0.290943$ & $0.873241$ & $0.100384$ & $0.179841$ & $0.138126$ \\
$30$ & $0.207046$ & $0.916127$ & $0.076904$ & $0.129463$ & $0.102307$ \\
$41$ & $0.156704$ & $0.938810$ & $0.060515$ & $0.098650$ & $0.079118$ \\
$100$ & $0.067669$ & $0.974985$ & $0.027798$ & $0.043110$ & $0.035377$ \\
$1000$ & $0.006976$ & $0.997499$ & $0.002977$ & $0.004481$ & $0.003728$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Fractional-to-half-integral domination: Proof of \texorpdfstring{\Cref{thm:gamma-half}}{Theorem 1.5}}
\label{sec:gamma}

For any integer $k \ge 2$ and metric $c \in \MET(n)$, let $F_k$ be the minimum cost of a nonnegative vector covering every proper cut to at least $k$, let $I_k$ be the integer minimum ($k$-edge-connected spanning multigraph), and let $E_4$ be the minimum cost of an Eulerian $4$-edge-connected spanning multigraph.

\begin{lemma}[Metric equivalence via Lov\'asz Eulerian splitting-off]
\label{lem:e4-equiv}
For every symmetric metric $c \in \MET(n)$ ($n \ge 3$), $F_k = \frac{k}{2} \min_{x \in \SEP(n)} c \cdot x$ and $\min_{y \in H_{\mathrm{strict}}(n)} c \cdot y = \frac{1}{2} E_4$. Moreover, if $c$ is the shortest-path metric of a weighted connected graph $H$, then $F_k, I_k, E_4$ are attained by vectors supported on $E(H)$.
\end{lemma}

\begin{proof}
Let $M$ be an Eulerian multigraph whose cuts all have value at least an even integer $K$, and suppose some vertex $v$ has $\deg_M(v) > K$. By submodularity of cuts, any two intersecting proper subsets $S, T \subset V \setminus \{v\}$ with $M(\delta(S)) = M(\delta(T)) = K$ have $M(\delta(S \cup T)) = K$ (and $S \cup T \ne V \setminus \{v\}$ since $\deg_M(v) > K$). Thus the inclusion-maximal tight shores avoiding $v$ are pairwise disjoint, and none can contain all neighbors of $v$. Choosing two edges $vu, vw$ whose endpoints $u, w$ do not lie in a common tight shore avoiding $v$ and replacing $vu, vw$ by $uw$ (discarding loops) reduces $\deg_M(v)$ by $2$, preserves parity and $K$-edge-connectivity (any cut losing $2$ had even value $\ge K + 2$), and does not increase metric cost~\cite{Lovasz1976}. Setting $K = 4$ gives $E_4 = 2 \min_{y \in H_{\mathrm{strict}}(n)} c \cdot y$ (note $y_e \le 1$ follows from pair cuts and degree $2$ for $n \ge 3$). Scaling a rational $F_k$ optimum by an even denominator gives $F_k = \frac{k}{2}\min_{x \in \SEP(n)} c \cdot x$~\cite{GoemansBertsimas1993}. Expanding non-edges along shortest paths proves the support claim.
\end{proof}

Consider the $8$-vertex core on $V_0 = \{0, 1, 2, 3, 4, 6, A, B\}$ with $12$ edges partitioned into five \emph{marked} edges $\{01, 36, 2B, 4A, AB\}$ and seven half edges, with lengths $c_0$ and cut-LP weights $x_0$ listed in \Cref{tab:core-graph}. For any integer $L \ge 2$, scale all $12$ lengths by $L$ and replace each marked edge $e$ by a path of $c_0(e) L$ unit-length edges, giving $n(L) = 8 + 2(L - 1) + 3(2L - 1) = 8L + 3$ vertices equipped with the strictly positive integer shortest-path metric $c_L$.

\begin{table}[t]
\centering
\caption{The eight-vertex core generating the $(8L+3)$-vertex positive path-metric family.}
\label{tab:core-graph}
\small
\begin{tabular}{@{}l|ccccc|ccccccc@{}}
\toprule
Edge & $01$ & $36$ & $2B$ & $4A$ & $AB$ & $03$ & $04$ & $16$ & $1B$ & $24$ & $26$ & $3A$ \\
\midrule
Length $c_0$ & $1$ & $1$ & $2$ & $2$ & $2$ & $1$ & $2$ & $1$ & $1$ & $2$ & $2$ & $1$ \\
Cut-LP $x_0$ & $1$ & $1$ & $1$ & $1$ & $1$ & $1/2$ & $1/2$ & $1/2$ & $1/2$ & $1/2$ & $1/2$ & $1/2$ \\
$w_4$ (minima) & $1$ & $2$ & $2$ & $2$ & $2$ & $2$ & $1$ & $1$ & $2$ & $1$ & $1$ & $0$ \\
$w_3$ (minima) & $1$ & $2$ & $2$ & $2$ & $2$ & $1$ & $1$ & $1$ & $1$ & $0$ & $1$ & $0$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of \Cref{thm:gamma-half}]
\Cref{lem:e4-equiv} establishes the first claim. On the $(8L + 3)$-vertex graph:

\medskip\noindent\textbf{Step 1 ($\min_{x \in \SEP} c_L \cdot x = 13L$).}
Extending $x_0$ with value $1$ on all subdivided paths yields a feasible $F_2$-solution of cost $13L$. Conversely, for any $F_2$-solution supported on the graph edges, replacing each subdivided path by its average value gives path averages $\ge 1$ (by pairwise interval cuts) and preserves all core cuts $\ge 2$. Assign dual cut weights (in units of $L$) $1$ on $\{2\}$ and $\{4\}$, $1/2$ on $\{3\}, \{6\}, \{2, 4, A, B\}, \{0, 1\}$, and lower-bound weights $(1, 0, 1, 1, 2)$ on the five path averages $(01, 36, 2B, 4A, AB)$. Edge-by-edge inspection confirms dual feasibility against $c_0$, with dual objective $2(1 + 1 + 4 \cdot \frac{1}{2}) + (1 + 0 + 1 + 1 + 2) = 13$ (in units of $L$). By weak duality and \Cref{lem:e4-equiv}, $\min_{x \in \SEP} c_L \cdot x = F_2 = 13L$.

\medskip\noindent\textbf{Step 2 (Hand proof of $\Ghalf \ge 14/13$).}
Consider any Eulerian $4$-edge-connected integer vector $y$ on the $8$-vertex core satisfying $y_e \ge 2$ on all five marked edges. Doubling the dual above gives $c_0 \cdot y \ge 26$. Since the odd-length edges $\{01, 36, 03, 16, 1B, 3A\}$ form precisely the cut $\delta(\{1, 3\})$ and $y$ is Eulerian, $c_0 \cdot y$ is even. Suppose for contradiction that $c_0 \cdot y = 26$. Complementary slackness forces $y_{01} = y_{2B} = y_{4A} = y_{AB} = 2$ and cut value $4$ on $\{2\}, \{4\}, \{3\}, \{6\}, \{2, 4, A, B\}, \{0, 1\}$. Writing $y_{24} = p, y_{04} = q, y_{26} = r, y_{36} = t, y_{03} = u, y_{16} = v, y_{1B} = w, y_{3A} = h$: tightness at $\{2\}$ and $\{4\}$ gives $p + r = 2 = p + q \implies q = r$; tightness at $\{3\}$ and $\{6\}$ gives $u + h = 4 - t = v + r$; tightness on $\{0, 1\}$ and $\{2, 4, A, B\}$ gives $u + q + v + w = 4 = q + w + h + r$. Hence $u = r$, $v = h$, and $w = t - r$. Degrees at $0$ and $1$ are $2 + 2r \ge 4$ and $6 - 2r \ge 4$, forcing $r = 1$. The cut $\{3, 6\}$ has value $8 - 2t \ge 4$ with $t \ge 2$, forcing $t = 2$, hence $h = 1$ and $w = 1$. Then $\deg_y(A) = y_{4A} + y_{AB} + y_{3A} = 2 + 2 + 1 = 5$, contradicting evenness. Thus $c_0 \cdot y \ge 28$.

On any optimal $E_4$-solution $M$ of the $(8L + 3)$-vertex graph, on each marked path of length $d_e = c_0(e) L$, all edges share the same parity and any two sum to at least $4$. Letting $m_e$ be the minimum multiplicity along the path, raising $m_e = 0$ to $2$ or $m_e = 1$ to $3$ yields a forced core solution while increasing cost by at most $2$ per marked path (since $1 + 3(d_e - 1) = 3d_e - 2$), hence by at most $10$ in total. Thus $E_4 \ge 28L - 10$, giving $\Ghalf \ge \lim_{L \to \infty} \frac{28L - 10}{26L} = \frac{14}{13}$.

\medskip\noindent\textbf{Step 3 (Exact finite formulas $I_3 = 23L - 1$, $E_4 = 28L - 2$ for all $L \ge 2$).}
For $k \in \{3, 4\}$ (imposing parity when $k = 4$), a marked path of length $d = c_0(e) L$ with minimum multiplicity $v_e$ has least cost $v_e + (d - 1)\max(v_e, k - v_e)$, so every feasible core vector of minima lifts to an exact linear cost $a L + b$, and caps $y_e \le 5$ ($k=4$) and $y_e \le 3$ ($k=3$) suffice. The exhaustive branch-and-bound verifier \texttt{verifiers/verify\_gamma\_half.py} certifies that the global minima for all $L \ge 2$ are attained by $w_4$ and $w_3$ in \Cref{tab:core-graph}, giving $E_4 = 28L - 2$ and $I_3 = 23L - 1$ (and directly constructs the $67$-vertex positive metric witness at $L = 8$, attaining $\SEP = 104, I_3 = 183, E_4 = 222$, ratio $111/104 > 16/15$).
\end{proof}

\begin{remark}[Implications for black-box reductions]
\label{rem:blackbox-barrier}
By \Cref{thm:gamma-half}, beating $3/2$ via black-box reduction to half-integral TSP requires a half-integral ratio strictly below $\frac{3/2}{14/13} = \frac{39}{28} \approx 1.392857$. The natural upper-bound route via $3$-edge-connected multigraphs plus an odd-degree join ($\Ghalf \le \frac{3}{4}\alpha_3 + \frac{1}{4}$, where $\alpha_3 := \sup I_3 / F_3$) cannot establish $\Ghalf < 9/8$ via $\alpha_3 < 7/6$: on a unit $n$-cycle, $F_3 = 3n/2$ while $I_3 = 2n - 1$, so $\alpha_3 \ge \frac{4n - 2}{3n} \to \frac{4}{3}$ (already exceeding $7/6$ at $n = 5$). While Fu, Klein, and Koh~\cite{FuKleinKoh2026} round fractional $3$-edge-connectivity to simple $2$-edge-connectivity, an even $2$-cut is not repaired by a parity join.
\end{remark}

\subsection{Metric nonnegativity of laminar subtour-LP vertex potentials}
\label{sec:dual-potentials}

Let $x^* \in \SEP(n)$. A set $Q \subset V$ with $|Q| \ge 3$ is a \emph{leaf $(2+\delta)$-atom} of $x^*$ if $x^*(\delta(Q)) = 2$ and $x^*(\delta(W)) \ge 2 + \delta$ for every $W \subset Q$ with $2 \le |W| \le |Q| - 1$. Equivalently, contracting $V \setminus Q$ to one vertex gives a $(2+\delta)$-atom.

For a leaf atom $Q$ we also prove a formula for the edges leaving it. For $w \notin Q$ put
\begin{equation}
\label{eq:phi-out}
\Phi_{\mathrm{out}}(w) \;:=\; \pi_w \;+ \sum_{S \in \mathcal{L}:\; Q \subseteq S,\; w \notin S} y_S \;+ \sum_{S \in \mathcal{L}:\; S \cap Q = \emptyset,\; w \in S} y_S.
\end{equation}
The first sum includes the cuts that contain $Q$ properly but not $w$, which occur once $\mathcal{L}$ has depth at least two. We show that $\Phi_{\mathrm{out}}(w) \ge 0$ and that every $vw \in \supp(x^*)$ with $v \in Q$, $w \notin Q$ has $c_{vw} = \pi_v + \Phi_{\mathrm{out}}(w)$. Consequently, for every multigraph $J$ on $E(Q) \cap \supp(x^*)$ and every multiset $B$ of edges in $\delta(Q) \cap \supp(x^*)$,
\begin{equation}
\label{eq:degree-cost}
c(J) + c(B) \;=\; \sum_{v \in Q} \pi_v \bigl(\deg_J(v) + \deg_B(v)\bigr) \;+\; \sum_{w \notin Q} \Phi_{\mathrm{out}}(w)\, \deg_B(w),
\end{equation}
where $\deg_B(v) := \sum_{w \notin Q} \mathrm{mult}_B(vw)$ for $v \in Q$, and $\deg_B(w)$ is defined in the same way for $w \notin Q$.

\begin{proof}[Proof of \Cref{prop:metric-potentials}]
The linear dual of $\min\{c \cdot x : x \in \SEP(n)\}$ (with variables $x_e \in [0, 1]$) maximizes $2\sum_{v \in V} \pi_v + 2\sum_{S} y_S - \sum_{e \in E} u_e$ subject to $y_S \ge 0$ ($2 \le |S| \le n - 2$), $u_e \ge 0$, and
\[
\pi_a + \pi_b + \sum_{S \in \mathcal{L}} y_S\,\ind_{ab \in \delta(S)} - u_{ab} \;\le\; c_{ab} \qquad \forall\, ab \in E,
\]
with equality on every $ab \in \supp(x^*)$. By standard uncrossing of tight $2$-cuts, an optimal dual with laminar tight-cut support $\mathcal{L}$ always exists. Since $\max_{e \in E} x^*_e < 1$, complementary slackness forces $u_e = 0$ on all $e \in E$.

Fix a vertex $v \in V$. Replace every $S \in \mathcal{L}$ that contains $v$ by $V \setminus S$. This changes neither $\delta(S)$ nor the condition $2 \le |S| \le n - 2$. Two members of the new family cannot cross, and $v$ lies outside both, so they are nested or disjoint. The new family $\mathcal{L}_v$ is therefore a laminar family of subsets of $V \setminus \{v\}$. Let $C_1, \dots, C_m$ be its inclusion-maximal members, which are pairwise disjoint.

No $C_j$ contains all neighbors of $v$ in $\supp(x^*)$. Otherwise $x^*(\delta(C_j \cup \{v\})) = x^*(\delta(C_j)) - x^*(\delta(v)) = 2 - 2 = 0$, which contradicts $x^* \in \SEP(n)$ because $|C_j \cup \{v\}| \le n - 1$. Also $v$ has at least two neighbors, since $x^*(\delta(v)) = 2$ and every $x^*_e < 1$. Hence $v$ has two distinct neighbors $a, b$ in $\supp(x^*)$ that do not lie in a common $C_j$. No $S \in \mathcal{L}_v$ then contains both $a$ and $b$, and none contains $v$, so $\ind_{va \in \delta(S)} + \ind_{vb \in \delta(S)} = \ind_{ab \in \delta(S)}$ for every $S$. Applying the triangle inequality $c_{va} + c_{vb} \ge c_{ab}$, complementary slackness on $va, vb \in \supp(x^*)$, and dual feasibility ($u_{ab} = 0$) on $ab$ gives
\[
2\pi_v + \pi_a + \pi_b + \sum_{S \in \mathcal{L}} y_S\bigl(\ind_{va \in \delta(S)} + \ind_{vb \in \delta(S)}\bigr) \;=\; c_{va} + c_{vb} \;\ge\; c_{ab} \;\ge\; \pi_a + \pi_b + \sum_{S \in \mathcal{L}} y_S\,\ind_{ab \in \delta(S)},
\]
which cancels to $2\pi_v \ge 0$, i.e., $\pi_v \ge 0$.

Now let $Q$ be a leaf $(2+\delta)$-atom. We claim that no $S \in \mathcal{L}$ separates two vertices of $Q$. Complementary slackness gives $x^*(\delta(S)) = 2$, so $S$ is not a proper subset of $Q$ by the definition of $Q$. Suppose $S$ meets both $Q$ and its complement and does not contain $Q$. If $|Q \setminus S| \ge 2$, posimodularity gives $x^*(\delta(Q \setminus S)) + x^*(\delta(S \setminus Q)) \le 4$, but the left side is at least $(2 + \delta) + 2$. If $|Q \setminus S| = 1$, then $|Q \cap S| \ge 2$, and $S \cup Q \ne V$ because $|S| \le n - 2$; submodularity gives $x^*(\delta(Q \cap S)) + x^*(\delta(Q \cup S)) \le 4$ with the same contradiction. Hence every $uv \in E(Q) \cap \supp(x^*)$ satisfies $c_{uv} = \pi_u + \pi_v$.

An edge $vw \in \supp(x^*)$ with $v \in Q$ and $w \notin Q$ lies in $\delta(S)$ exactly when $S$ contains $Q$ but not $w$, or contains $w$ and is disjoint from $Q$. This condition does not involve the choice of $v \in Q$, so $c_{vw} = \pi_v + \Phi_{\mathrm{out}}(w)$ with $\Phi_{\mathrm{out}}$ as in~\eqref{eq:phi-out}, and $\Phi_{\mathrm{out}}(w) \ge 0$ because $\pi_w \ge 0$ and $y \ge 0$. Summing over the edges of $J$ and $B$ gives~\eqref{eq:degree-cost}.

Conversely, given $\pi \in \R_{\ge 0}^Q$ with $\pi \ne 0$, set $\pi_w := 0$ for $w \notin Q$ and $c_{ab} := \pi_a + \pi_b$ for $a \ne b$. Then $c_{ab} + c_{bd} - c_{ad} = 2\pi_b \ge 0$, so $c \in \MET(n)$, and every $x \in \SEP(n)$ has $c \cdot x = 2\sum_v \pi_v$. Thus $x^*$ is LP-optimal. (Setting $\pi_w := \epsilon > 0$ outside $Q$, and adding $\epsilon$ on $Q$, makes all distances positive.)

Without the triangle inequality, $\pi_v < 0$ already occurs on $K_4$ with $x^*_e = 2/3$ on all six edges: setting $c_{0i} = 0$ ($i \in \{1, 2, 3\}$) and $c_{ij} = 1$ ($1 \le i < j \le 3$) gives $c_{uv} = \pi_u + \pi_v$ with $\pi = (-1/2, 1/2, 1/2, 1/2)$ and $c \cdot x^* = 2 = 2\sum_v \pi_v$ (verified in \texttt{verifiers/verify\_gamma\_half.py}).
\end{proof}

\begin{remark}[Unit edges outside the atom]
\label{rem:unit-elsewhere}
If $x^*$ has unit edges, an optimal dual may have $u \ne 0$, but $\pi_v \ge 0$ still holds for every $v$ in a leaf $(2+\delta)$-atom $Q$. For $a, b \in Q$ the pair cut gives $x^*_{ab} \le 1 - \delta/2 < 1$, so $u_{ab} = 0$. Also $2x^*(v, Q \setminus \{v\}) = x^*(\delta(Q \setminus \{v\})) \ge 2 + \delta$, so $v$ has at least two neighbors $a, b \in Q$ in $\supp(x^*)$. No $S \in \mathcal{L}$ separates vertices of $Q$, so $2\pi_v = c_{va} + c_{vb} - (\pi_a + \pi_b) \ge c_{va} + c_{vb} - c_{ab} \ge 0$.
\end{remark}

\subsection{Open problems}
\label{sec:open}

Three questions remain open.
\begin{openproblem}[Larger constants at arbitrary depth]
Improve the coefficient $g = 3.05 \times 10^{-10}$ in \Cref{thm:exact-cuts}(iv) to at least $10^{-5}$ by a direct argument, and improve the ratio $1.49975125$ for $1/3$-integral points to below $1.499$.
\end{openproblem}

\begin{openproblem}[Sharper atom constants]
Determine the best deterministic polynomial-time rounding ratio achievable for general fractional $(2+\delta)$-atoms at $\delta = 1$ (improving $\frac{1777}{1200} \approx 1.480834$ toward Klein--Taziki's half-integral even-$n$ bound $1.4671$~\cite{KleinTaziki2025}).
\end{openproblem}

\begin{openproblem}[Exact value of $\Ghalf$]
Determine the supremum $\Ghalf$ of fractional-to-half-integral domination. In particular, does $\Ghalf = 14/13$, or at least $\Ghalf < 9/8$?
\end{openproblem}

\subsection{Declarations and verification programs}
\label{sec:verification}

\paragraph{Author and license.}
James Kurz, Independent Researcher (\texttt{james.kurz@gmail.com}, ORCID \href{https://orcid.org/0009-0005-1784-7675}{0009-0005-1784-7675}). There was no external funding, and the author declares no competing interests. The paper and the verification programs are licensed under CC BY 4.0. Archive DOI: \href{https://doi.org/10.5281/zenodo.25736461}{\mbox{10.5281/zenodo.25736461}}. Repository: \href{https://github.com/jameskurz-personal/gapped-subtour-rounding}{\texttt{github.com/\allowbreak jameskurz-personal/\allowbreak gapped-subtour-rounding}}.

\paragraph{Use of AI systems.}
The author chose the problem, directed the work, and decided which results to present. Under the author's direction, AI systems developed and drafted most of the mathematical arguments, wrote the programs, and prepared the text. AI systems are not authors, and the author takes full responsibility for the content. The arguments were checked by AI systems from different model families. The paper has not undergone human peer review or proof-assistant verification.

\paragraph{Verification programs.}
The programs check the finite computations cited in the proofs: rational inequalities, interval enclosures, the Hall enumeration, and algebraic identities. They use exact integer and rational arithmetic and never rely on floating point. They do not check the surrounding arguments. They need only Python~3.10 or newer and its standard library, with assertions enabled (no \texttt{-O}). Running \texttt{./verify\_all.sh} replays all three:
\begin{itemize}[leftmargin=2em]
    \item \texttt{verifiers/verify\_atoms.py} (with \texttt{atom\_certificates.json}): certifies all three rows of \Cref{tab:parity-cases}, all $220$ interval triples in \Cref{prop:star-sum}, all scalar inequalities in \Cref{thm:atom-delta1,thm:atom-all-delta}, the $4 \times 4$ matrix obstruction at $n = 41$, and the exact $\Q[r]$ algebraic witnesses in \Cref{tab:prism-witnesses}.
    \item \texttt{verifiers/verify\_exact\_cuts.py}: certifies all scalar inequalities in Sections~\ref{sec:exact-cuts}--\ref{sec:algorithm}, including the $10{,}000$ closed polygon intervals (\Cref{prop:polygon-only}), the $0.011$ matching lemma (\Cref{prop:matching-011}), the general $\delta$-gapped rate $g = 3.05 \times 10^{-10}$ (\Cref{prop:general-budgets}), the thirds rate $g = 0.00199$ (\Cref{prop:thirds-saving}), the $1/144$ center-of-triangle check (\Cref{lem:quarter-144}), the $1{,}220$ quarter Hall multisets (\Cref{prop:quarter-budgets}), the $K_6$ minus matching check, and the precision reserves of Section~\ref{sec:algorithm}.
    \item \texttt{verifiers/verify\_gamma\_half.py}: certifies the $8$-vertex core dual ($= 13$), the exhaustive branch-and-bound proof of $I_3 = 23L - 1$ and $E_4 = 28L - 2$ for all $L \ge 2$ (\Cref{thm:gamma-half}), the explicit $67$-vertex positive integer metric witness at $L = 8$, and the $K_4$ non-metric dual counterexample (\Cref{prop:metric-potentials}).
\end{itemize}